\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{booktabs,longtable,array}
\usepackage{enumitem,xurl,needspace}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark,fancyhdr}
\setlist{topsep=4pt,itemsep=3pt}
\DeclareUrlCommand\path{\def\UrlFont{\normalfont\ttfamily}}
\hypersetup{pdftitle={Vertex operator algebras from Flohr's second family realising doubles of near-group categories Z/n+n for even n},
  pdfauthor={David E. Evans and Andrew Riesen},
  pdfsubject={Flohr algebras, near-group categories and Drinfeld doubles},
  bookmarksnumbered=true}
\allowdisplaybreaks[1]

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem*{blockchainlemma}{Virasoro block-chain lemma}
\newtheorem{theorem}[proposition]{Theorem}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\FPdim}{\operatorname{FPdim}}

\title{\textbf{Vertex operator algebras from\\
Flohr's second family realising doubles\\
of near-group categories $\Z_n+n$ for even $n$}}
\author{David E. Evans\and Andrew Riesen}
\date{16 November 2026}

\providecommand{\ngHorizontal}[2]{%
  \begin{tikzpicture}[baseline=-2pt,scale=.40]
    \draw (-1.3,.7)--(-.6,0)--(-1.3,-.7);
    \draw (-.6,0)--(.6,0);
    \draw (1.3,.7)--(.6,0)--(1.3,-.7);
    \node at (-.79,0) {$\scriptstyle #1$};
    \node at (.79,0) {$\scriptstyle #2$};
  \end{tikzpicture}}
\providecommand{\ngVertical}[2]{%
  \begin{tikzpicture}[baseline=-2pt,scale=.40]
    \draw (-.7,1.2)--(0,.5)--(.7,1.2);
    \draw (0,.5)--(0,-.5);
    \draw (-.7,-1.2)--(0,-.5)--(.7,-1.2);
    \node at (-.20,.5) {$\scriptstyle #1$};
    \node at (-.20,-.5) {$\scriptstyle #2$};
  \end{tikzpicture}}
\providecommand{\ngTetrahedron}[4]{%
  \begin{tikzpicture}[baseline=3pt,scale=.85,
    every node/.style={fill=white,inner sep=.5pt}]
    \draw (-1,0)--(1,0)--(0,1.65)--cycle;
    \draw (-1,0)--(0,.52)--(1,0);
    \draw (0,.52)--(0,1.65);
    \node at (-.52,.26) {$\scriptstyle #1$};
    \node at (.52,.26) {$\scriptstyle #2$};
    \node at (-.18,1.12) {$\scriptstyle #3$};
    \node at (-.18,.64) {$\scriptstyle #4$};
  \end{tikzpicture}}
\providecommand{\ngPrism}[6]{%
  \begin{tikzpicture}[baseline=0pt,scale=.60]
    \draw (-1.55,-.9) rectangle (1.55,.9);
    \draw (-1.55,.9)--(-.65,0)--(-1.55,-.9);
    \draw (1.55,.9)--(.65,0)--(1.55,-.9);
    \draw (-.65,0)--(.65,0);
    \node at (-1.35,.45) {$\scriptstyle #1$};
    \node at (-.91,0) {$\scriptstyle #2$};
    \node at (-1.35,-.45) {$\scriptstyle #3$};
    \node at (1.35,.45) {$\scriptstyle #4$};
    \node at (.91,0) {$\scriptstyle #5$};
    \node at (1.35,-.45) {$\scriptstyle #6$};
  \end{tikzpicture}}

\begin{document}
\maketitle

\begin{abstract}
We study Flohr's second family $\cW(2,3k)$, with generating weights $2$
and $3k$ and central charge $1-24k$ for $k\in\tfrac12\Z_{>0}$. We realise
these algebras and their subalgebras $\cW(2,8k)$, generated in weights $2$
and $8k$, by deforming the conformal vector of the vertex algebra of the
rank-one lattice $L=\Z\beta$, $(\beta,\beta)=2k$. We prove strong
rationality and compute the simple modules and modular data for
$\cW(2,8k)$ at all $k$ and $\cW(2,3k)$ at integral $k$. For nonintegral
$k$ we describe the Neveu--Schwarz sector of the $\cW(2,3k)$
superalgebra. The same conformal vector makes the lattice vertex
algebra of the index-two sublattice $2L$ an extension of $\cW(2,8k)$.
Its modules in the representation category of $\cW(2,8k)$ form a
$\Z_2$-graded category with neutral component of near-group type
$\Z_{4k}+4k$. We realise the Drinfeld centres of the graded category and
its neutral component by regular vertex operator algebras, using the
orthogonal complement of a primitive norm-$8k$ vector in the $E_8$
lattice and conformal shifts to match the ribbon structures. For integral
$k$ we give a Leavitt algebra realisation of the near-group category and
derive finite quantum dilogarithm identities. We also realise the centres
of its quotients by central lifts of the order-$2s$ subgroups of $\Z_{4k}$
for $s^2\mid k$, including twisted Haagerup--Izumi-type centres over
$\Z_{2s}$ when $k=s^2$. We classify the Galois conjugates of the centre
modular data with positive categorical dimensions, determine the Witt
classes of the $\cW(2,3k)$ representation categories for integral $k$,
and describe the near-group module categories and their Morita duals.
\end{abstract}

\section{Introduction}\label{s:intro}

Flohr \cite{Fl93} described two series of two-generator $\cW$-algebras
of effective central charge one. At central charge $c=1-24k$, his
free-field construction gives $\cW(2,8k)$ for $k\in\tfrac14\Z_{>0}$ and
$\cW(2,3k)$ for $k\in\tfrac12\Z_{>0}$. The two entries record the
weights of the Virasoro field and a primary generator. Write $n=4k$.
The odd values of $n$ form what we call the first family. The diagonal
Virasoro construction of \cite{Ev26} gives the corresponding vertex
operator algebra (VOA) $V_{n+2}$. For every odd $n\ge3$, \cite{ERt}
establishes strong rationality and determines its irreducible modules.

Here we study the second family, with $n$ even. In this range
$\cW(2,3k)$ contains $\cW(2,8k)$ at the same central charge. The
free-field charges in $\sqrt{2k}\,\Z$ from \cite[\S2]{Fl93} lead us to the
rank-one lattice $L=\Z\beta$ with $(\beta,\beta)=2k$. We realise both
algebras in its lattice vertex algebra $V_L$, a superalgebra when $2k$
is odd, using the deformed conformal vector
\[
 \omega_\lambda=\tfrac1{4k}\beta(-1)^2\mathbf 1
                 +\beta(-2)\mathbf 1+\lambda D^2e^{2\beta},
 \qquad \lambda\in\mathbb C^\times.
\]
Here $\mathbf 1$ is the vacuum, $\beta(-m)$ are the Heisenberg creation
modes, $D$ is the translation operator and $e^{2\beta}$ is the lattice
state of momentum $2\beta$.

The only nonzero momentum in $\omega_\lambda$ is $2\beta$, so this
vector belongs to the lattice VOA $U=V_{2L}$ of the index-two
sublattice $2L$.
The diagonal Virasoro algebra $W_k=V_{n+2}$ sits conformally inside $U$.
Writing $L(c,h)$ for the simple Virasoro module of central charge $c$
and lowest weight $h$, we have
\[
 W_k=\bigoplus_{j\ge0}L(c,nj(j+1)).
\]
The conformal vector and a primary of weight $2n=8k$ generate $W_k$,
realising $\cW(2,8k)$. The other lattice coset $\beta+2L$ contributes an
order-two simple current $J$ of $W_k$ of lowest weight $3k$. Adjoining
it gives $\widehat W_k=W_k\oplus J$, with Flohr's operator products for
the generators of weights $2$ and $3k$ when $k$ is integral
(Propositions~\ref{p:lattice}--\ref{p:gen}).
For nonintegral $k$ the extension is a vertex operator superalgebra
with odd part $J$ (Proposition~\ref{p:n2NS}).

A singular-vector recurrence reduces $C_2$-cofiniteness to a
differential equation, which we compare with hypergeometric equations
by an explicit gauge transformation. The bound
$\dim(V_{n+2}/C_2(V_{n+2}))\le 3n+6$ holds for every $n\ge1$ and
extends the odd-parameter result of \cite{ERt}
(Corollary~\ref{c:uniformc2}). The Zhu-algebra calculation then gives
strong rationality of $W_k$ for every even $n$ and of $\widehat W_k$
for integral $k$.

Lattice branching and categorical induction give the $2n+6$ simple
$W_k$-modules, their theta-function quotient characters and their
complete modular data. For integral $k$, we prove that Flohr's list of
$2k+5$ simple $\widehat W_k$-modules is complete and compute the block
of the modular $S$-matrix corresponding to the $W_k$-modules fixed by
tensoring with $J$ (Theorems~\ref{t:class}, \ref{t:fixed} and~\ref{t:n2}).
When $J$ is fermionic, we determine the characters, modular
transformations and fusion rules of the $2k+2$ Neveu--Schwarz
simples (untwisted modules up to parity) and list the Ramond modules
(parity-twisted modules) (Proposition~\ref{p:n2NS}).

The inclusion $W_k\subset U$ also gives a direct construction of a
near-group category. As a $W_k$-module, $U=W_k\oplus X$, with $X$ simple.
Let $\mathcal N$ be the category of $U$-modules in the braided category
$\operatorname{Rep}W_k$ of ordinary $W_k$-modules. Monodromy with $J$
gives $\mathcal N$ a $\Z_2$-grading. The neutral component
$\mathcal N_+$ has invertible simples $\alpha_g$ indexed by
$g\in\Z_n$ and one further simple $R$, with fusion rules
\[
 \alpha_gR=R\alpha_g=R,\qquad
 R^2=\bigoplus_{g\in\Z_n}\alpha_g\oplus nR.
\]
Thus $\mathcal N_+$ is of near-group type $\Z_n+n$ with trivial
pointed associator (Theorems~\ref{t:ng} and~\ref{t:n2}).
We compute the modular data of its Drinfeld centre $Z(\mathcal N_+)$,
which has rank $n(n+3)$ (Theorem~\ref{t:double} and
Proposition~\ref{p:zmd}).

Izumi and Evans--Gannon studied these fusion rules using Cuntz algebra
endomorphisms \cite{Iz01,Iz17,EG14}. The Leavitt algebra approach
admits non-unitary realisations \cite{EG17}. For integral $k$ we
recover the associator from the tetrahedral coefficients of
$\mathcal N_+$ and obtain a Leavitt algebra realisation in the sense of
Radchenko--Wheeler \cite{RW26}. Its quadratic form on $\Z_{4k}$ and
finite quantum dilogarithm are determined up to an automorphism of
$\Z_{4k}$ (Theorem~\ref{scalar:main}).

To realise the centres of $\mathcal N$ and $\mathcal N_+$, we adjoin a
rank-seven lattice factor. For a positive integer $r$, let $K_r$ be the
orthogonal complement in the $E_8$ lattice of a primitive vector of
norm $2r$. Let $\mu$ be the order-two class in $K_n^*/K_n$, with
corresponding lattice module $V_{K_n+\mu}$. The strongly rational VOAs
of CFT type
\[
 B_n=V_{n+2}\otimes V_{K_n},\qquad
 \widetilde U_n=B_n\oplus(J\otimes V_{K_n+\mu})
\]
have central charge $8-6n$. Their module categories are braided
equivalent to $Z(\mathcal N)$ and $Z(\mathcal N_+)$, respectively
(Theorems~\ref{t:voa} and~\ref{t:n2}). To match the twists,
choose a least-norm representative $\kappa$ of $\mu$ and add
$\kappa(-2)\mathbf 1$ to the conformal vector of the $K_n$ factor.
Denoting the resulting VOAs by $B_n^\kappa$ and
$\widetilde U_n^\kappa$, we obtain ribbon equivalences
\[
 \operatorname{Rep}B_n^\kappa\simeq Z(\mathcal N),\qquad
 \operatorname{Rep}\widetilde U_n^\kappa\simeq Z(\mathcal N_+)
\]
for every even $n\ge2$ (Proposition~\ref{p:shiftedcentres}). The shifted
VOAs are simple, regular, self-contragredient and nonnegatively graded,
with weight-zero spaces of dimension greater than one.

The larger Flohr algebra $\widehat W_k$ reappears in the centres of
central quotients of $\mathcal N_+$. For integral $k$ and $s^2\mid k$,
let $\mathcal Q_{2s}$ be the de-equivariantisation by the central lift
of the order-$2s$ subgroup of $\Z_{4k}$. Put $r=k/s^2$ and let
$\mathcal P_r$ be the pointed modular category on $\Z_{2r}$ with
quadratic form $q_r(x)=x^2/(4r)$ in $\mathbb Q/\Z$. Its reverse
$\mathcal P_r^{\rm rev}$ has reversed braiding and inverse twists. We
obtain the ribbon decomposition
\[
 Z(\mathcal Q_{2s})\simeq\operatorname{Rep}\widehat W_k\boxtimes
 \mathcal P_r^{\rm rev},
\]
realised by $\widehat W_k\otimes V_{K_r}$
(Theorems~\ref{t:double} and~\ref{t:squaredivisorcenter},
Corollary~\ref{c:squaredivisorvoa}). This gives the Witt class of
$\operatorname{Rep}\widehat W_k$ as the nontrivial class of
$\mathcal P_k$. The classes for parameters $k$ and $j$ agree exactly
when $kj$ is a square (Corollary~\ref{c:wittclassification}).

At a square parameter $k=\nu^2$, take $s=\nu$ and write
$\mathcal F_\nu=\mathcal Q_{2\nu}$. The lattice $K_1=E_7$ supplies the
inverse-semion factor $\mathcal P_1^{\rm rev}$, so that
\[
 \operatorname{Rep}\big(\widehat W_{\nu^2}\otimes V_{E_7}\big)
 \simeq Z(\mathcal F_\nu)
\]
as ribbon categories. The invertible simples of $\mathcal F_\nu$ are
$\alpha_g$ for $g\in\Z_{2\nu}$, and the other simples are $\alpha_g\rho$
for a chosen noninvertible simple $\rho$, with
\[
 \rho\alpha_g=\alpha_{-g}\rho,\qquad
 \rho^*=\alpha_\nu\rho,\qquad
 \rho^2=\alpha_\nu\oplus\bigoplus_g\alpha_g\rho.
\]
The pointed associator has exact order $2\nu$ (Theorem~\ref{t:square}).
These are the even cyclic counterparts of the twisted
Haagerup--Izumi categories of \cite{ERt}. The untwisted centres are
realised in \cite{ERu}. The de-equivariantisation, fusion rules and
pointed class order also appear in Schopieray--Wang--Yu
\cite[Cor.~3.12, Thm.~5.5, Prop.~5.6]{SWY26}. Here the calculation gives
the pointed cocycle and the centre realisation within Flohr's family.

The modular data of $Z(\mathcal N_+)$ allow us to classify its Galois
conjugates with positive categorical dimensions for integral $k$. Put
$d=4k(k+1)$ and $\zeta_{4d}=\exp(2\pi i/(4d))$. The entries lie in
$\mathbb Q(\zeta_{4d})$. Two positive conjugates agree up to relabelling
exactly when the ratio of their exponents $\ell$ in
$\zeta_{4d}\mapsto\zeta_{4d}^{\ell}$ is a square modulo $d$. This gives
$2^{\omega(k(k+1))}$ classes, where $\omega$ counts distinct prime
divisors, and at least that many Morita-inequivalent pseudo-unitary
conjugates of $\mathcal N_+$ (Theorem~\ref{t:positiveorbit} and
Corollary~\ref{c:positive-morita}).

We describe the Morita class of $\mathcal N_+$ by classifying its
$\tau(n)$ indecomposable module categories and $2\tau(n)$ connected
separable algebras, where $\tau(n)$ counts positive divisors. We
determine the dual fusion categories and their fusion rules, and
the argument applies to the C$^*$ near-group categories satisfying the
same structural hypotheses (Section~\ref{s:morita}). The centre also
gives the Frobenius--Schur exponent $n(n+4)$ and all higher indicators.
In particular, the fourth indicator of $R$ is $1+i$, which rules out
real forms for every Galois conjugate of $\mathcal N_+$
(Section~\ref{s:fs} and Proposition~\ref{p:n2fs}).

Sections~\ref{s:lattice}--\ref{s:voa} construct the VOAs and identify
their representation categories. Sections~\ref{s:morita}--\ref{s:fs}
classify module categories, reconstruct associators and compute indicators.
Section~\ref{s:n2} treats nonintegral $k$. Appendix~\ref{s:app} compares
with C$^*$ examples, and Appendix~\ref{s:gauge-data} gives the recurrence
and gauge coefficients.

\paragraph{AI disclosure.}
Claude and ChatGPT were used extensively in author-directed proof exploration,
symbolic calculations, code development, drafting and revision, and contributed
to the mathematical arguments and exposition. The authors formulated the
research objectives and guided the work. Responsibility for the mathematical
content and final text remains with the authors.

\paragraph{Acknowledgements.}
The work of the first author was supported in part by a grant of access to
OpenAI models through the ChatGPT for Academic Researchers programme. He is
also grateful for the support of the Dublin Institute for Advanced Studies,
where this work was carried out.

\setcounter{tocdepth}{1}
\clearpage
\section*{Contents}
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{2.5em}}
\@starttoc{toc}
\makeatother
\endgroup
\clearpage

\section{Setting and notation}\label{s:setting}

This section fixes the parameters, the vertex operator algebra $W_k$ with which we
work, the status of Flohr's results, and the notions from vertex operator algebra
theory used below.

\subsection{Parameters}
In \S\S\ref{s:setting}--\ref{s:voa}, \S\ref{s:scalar} and \S\ref{s:fs},
$k\in\N$ and $n=4k$. The conformal-shift result of Proposition~\ref{p:shiftedcentres} is stated
for every even $n$. In \S\ref{s:morita}, $n$ is even. In \S\ref{s:n2}, $n\equiv2\pmod4$. Always $m=n+4$ and
$c=1-6n=1-24k$, $k=n/4$. Put
\[
\delta=(\sqrt k+\sqrt{k+1})^2=\tfrac12\big(n+2+\sqrt{nm}\big),\qquad \delta+\delta^{-1}=n+2 .
\]
Since $nm=16k(k+1)$ is not a square, $\delta$ is irrational. It is the parameter $t$
of \cite{ERt}, $t>1$, $t+t^{-1}=n+2$. We write $t$ for it in \S\ref{s:check}. Also
$(\delta-1)^2=n\delta$ and $(\delta+1)^2=m\delta$. For $N\in\N$ and $a\in\Z$ put
$\Lambda_{a,N}=\Theta_{a,N}/\eta$, $\Theta_{a,N}(\tau)=\sum_{j\in\Z}q^{(2Nj+a)^2/4N}$, the
convention of \cite[(4.4a)]{Fl93} and of \cite{ERt}.

\subsection{Vertex operator algebra notions}
Let $V$ be a vertex operator algebra with conformal vector $\omega$, $T=\omega$, and
write $Y(a,z)=\sum a_jz^{-j-1}$. Modules are ordinary modules, that is, $L_0$ acts
semisimply with finite-dimensional eigenspaces and eigenvalues bounded below in each
coset of $\mathbb C/\Z$. $V$ is of \emph{CFT type} if $V_j=0$ for $j<0$ and
$V_0=\mathbb C\mathbf 1$. Put $C_2(V)=\operatorname{span}\{a_{-2}b\}$. $V$ is
\emph{$C_2$-cofinite} if $\dim V/C_2(V)<\infty$, and $R(V)=V/C_2(V)$ is a commutative
algebra under $[a][b]=[a_{-1}b]$ \cite{Zhu96}. Zhu's algebra $A(V)=V/O(V)$, with product
$*$, is an associative algebra whose simple modules are in bijection with the simple
$V$-modules, through their spaces of lowest weight vectors \cite{Zhu96}. For a
$V$-module $M$, $A(M)=M/O(M)$ is the $A(V)$-bimodule of Frenkel and Zhu
\cite{FZ92}. For simple $S,T$ it bounds the fusion rule $N_{MS}^T$ by the dimension of
$\operatorname{Hom}_{A(V)}(A(M)\otimes_{A(V)}S_{\rm top},T_{\rm top})$
\cite{FZ92,Li99}. $V$ is \emph{strongly rational} if it is simple, of CFT type,
self-contragredient, $C_2$-cofinite and rational. Then $\operatorname{Rep}V$ is a
modular tensor category \cite{Hu08b}, and $V$ is strongly rational as soon as it is
simple, of CFT type, self-contragredient and $C_2$-cofinite with semisimple $A(V)$
\cite[Main Thm.~3]{McR}. A vertex operator algebra is \emph{regular} when
every weak module is a direct sum of irreducible ordinary modules.
The shifted centre realisations in \S\ref{s:shifted-centres} are regular
and self-contragredient, but have more than one weight-zero state.

\subsection{The algebra \texorpdfstring{$W_k$}{W\_k}}
For every $n\ge1$, the diagonal Virasoro algebra
\[
V_{n+2}=\bigoplus_{j\ge0}L(c,\,nj(j+1))
\]
is a simple vertex operator algebra of CFT type, strongly generated by $T$ and a
Virasoro primary $\Psi$ of weight $2n$ \cite[Thm.~3.2]{Ev26}. That theorem is stated for
every $n\ge1$ (for every $k\ge3$ in the notation $k=n+2$ there), and its proof uses only
the irrationality of $t$. Since $V_{n+2}$ is simple, of CFT type and has zero
weight-one space, it is self-contragredient \cite{Li94}. We put
\[
W_k=V_{4k+2}.
\]
It realises Flohr's $\cW(2,8k)$. The two agree in central charge, generator weights,
vacuum character and characters of lowest-weight representations
\cite[\S\S1, 5]{Ev26}. For integral $k$ it is the fixed-point subalgebra of $\widehat W_k$
under the order-two grading automorphism. The self-coupling of its weight-$8k$ generator has been
compared with Flohr's formula only for $n\le9$ \cite[\S\S1, 5]{Ev26}. This closed
formula is not used in the proofs. The Flohr notation refers throughout to the
algebras constructed here: the identification is through central charge,
generators, operator products and characters, and does not assert uniqueness of
an abstract two-generator algebra from these data. Our names ``first'' and
``second'' distinguish odd and even $n=4k$, respectively. Its simple modules are written
$W_k,X,J,Y,A_a,B_b$. The first four are introduced in \S\ref{s:lattice}, and all are
classified in Theorem~\ref{t:class}.

\subsection{Flohr's results}
Flohr constructed $\cW(2,3k)$ and $\cW(2,8k)$ at $c=1-24k$ from free-field vertex
operators. From the null vectors of the generators he determined the admissible
lowest weights, and gave characters, an $S$-matrix and fusion rules
\cite[\S4, App.~A]{Fl93}. These derivations are at the level of conformal field
theory. They do not establish that the algebras exist as vertex operator algebras,
that they are rational, or that the list of irreducible representations is complete.
In this paper $\cW(2,3k)$ is constructed as $\widehat W_k=W_k\oplus J$ (Proposition~\ref{p:lattice}),
it is shown to be strongly rational (Proposition~\ref{p:zhu}), and Flohr's list of its
simple modules is shown to be complete, with his modular data
(\S\ref{s:w3k}, Theorem~\ref{t:fixed}).

Flohr's labels record only the weights of the generators, not the central charge. For
instance, $\cW(2,24)$ occurs both as $\cW(2,3k)$ with $k=8$, at $c=-191$, and as
$\cW(2,8k)$ with $k=3$, at $c=-71$. We therefore write $W_k$ and $\widehat W_k$, both at
$c=1-24k$, and use Flohr's labels only when comparing with \cite{Fl93}.

\section{The lattice picture}\label{s:lattice}

This section realises Flohr's $\cW(2,3k)$, as $\widehat W_k=W_k\oplus J$, inside a
rank-one lattice vertex algebra with a deformed conformal vector
(Proposition~\ref{p:lattice}). The decomposition $V_{\sqrt{2k}\Z}=\widehat W_k\oplus M$
with $M$ simple is completed in Corollary~\ref{c:M}, once strong rationality is known. Along the way it introduces the $W_k$-modules $X$, $J$,
$Y$, all from \cite[\S4]{ERt}, whose results there are stated for every $n$.

The diagonal free-field charges of \cite[\S2]{Fl93} lie in $\sqrt{2k}\,\Z$. Let
$L=\Z\beta$ with $(\beta,\beta)=2k$ and give $V_L$ the conformal vector
\[
\omega=\tfrac1{4k}\beta(-1)^2\mathbf 1+\beta(-2)\mathbf 1 .
\]
Then the central charge is $1-24k$, and $e^{j\beta}$ has conformal weight
$kj(j-2)$. Consequently
\[
\operatorname{ch}V_L=\frac{q^{-c/24}}{(q)_\infty}\sum_{j\in\Z}q^{kj(j-2)}
=\Lambda_{0,k},
\]
and the least conformal weight of $V_L$ is $-k$, attained at $j=1$.

\subsection{The even sublattice}\label{s:even}
Put $\beta'=2\beta$, so $L'=\Z\beta'\subset L$ has $(\beta',\beta')=8k=2n$ and
$V_L=V_{L'}\oplus V_{L'+\beta'/2}$. In terms of $\beta'$,
\[
\omega=\tfrac1{4n}\beta'(-1)^2\mathbf 1+\tfrac12\beta'(-2)\mathbf 1 ,
\]
which is the conformal vector $T_0$ of \cite[(4.1)]{ERt}. Its weight-zero
primary there is $u=e^{\beta'}=e^{2\beta}$. For $\lambda\neq0$ put
$\omega_\lambda=\omega+\lambda D^2u$. Since $u$ has charge $2$, every mode of
$\omega_\lambda$ preserves the parity of the $\beta$-charge. The automorphism
$\sigma$ of $V_L$ acting by $(-1)^j$ on charge $j\beta$ fixes $\omega_\lambda$, and
$V_L^\sigma=V_{L'}$. Thus $U=(V_{L'},\omega_\lambda)$ is the algebra $U$ of
\cite[(4.1)]{ERt} with $n=4k$, and $M_n=V_{L'+\beta'/2}$ is its half-lattice
module.

\subsection{The lattice realisation}\label{s:latreal}
By \cite[Thm.~4.1, \S4.4]{ERt}, stated for every positive integer $n$:
\begin{itemize}
\item there is a conformal embedding $W_k\hookrightarrow U$ onto the sum of the
  $C_1$-cofinite simple Virasoro submodules;
\item $U=W_k\oplus X$ and $M_n=J\oplus Y$, with $X,J,Y$ simple $W_k$-modules of lowest
  weights $0$, $3n/4=3k$ and $-n/4=-k$, and
  $J|_{\rm Vir}=\bigoplus_{j\ge1}L(c,n(j^2-\tfrac14))$;
\item $W_k\oplus J$ is a closed simple subalgebra of the lattice abelian intertwining
  algebra $U\oplus M_n$, and the vacuum channel in $J\times J$ is nonzero.
\end{itemize}

\subsection{Characters}
By \cite[\S4.5]{ERt},
\[
\chi_{W_k}=\tfrac12(\Lambda_{n,n}-\Lambda_{m,m}),\quad
\chi_X=\tfrac12(\Lambda_{n,n}+\Lambda_{m,m}),\quad
\chi_J=\tfrac12(\Lambda_{0,n}-\Lambda_{0,m}),\quad
\chi_Y=\tfrac12(\Lambda_{0,n}+\Lambda_{0,m}).
\]
Splitting theta sums by parity gives $\Lambda_{0,k}=\Lambda_{0,n}+\Lambda_{n,n}$ and
$\Lambda_{j,k}=\Lambda_{2j,n}+\Lambda_{n-2j,n}$, and the same with $(k,n)$ replaced by
$(k+1,m)$. Hence
\[
\chi_{W_k}+\chi_J=\tfrac12(\Lambda_{0,k}-\Lambda_{0,k+1}),\qquad
\chi_X+\chi_Y=\tfrac12(\Lambda_{0,k}+\Lambda_{0,k+1}),
\]
which are Flohr's characters of the vacuum module of $\cW(2,3k)$ and of his module
$M$ \cite[Table~4.1]{Fl93}. Their sum is $\Lambda_{0,k}=\operatorname{ch}V_L$.

\subsection{The decomposition of \texorpdfstring{$V_L$}{V\_L}}
\begin{proposition}\label{p:lattice}
Let $k\in\N$, $L=\Z\beta$ with $(\beta,\beta)=2k$, and
$\omega_\lambda=\tfrac1{4k}\beta(-1)^2\mathbf 1+\beta(-2)\mathbf 1+\lambda D^2e^{2\beta}$
with $\lambda\ne0$. Then $(V_L,\omega_\lambda)$ is a simple vertex operator algebra of
central charge $1-24k$, and $W_k\oplus J$ is a simple vertex subalgebra of $V_L$
containing $\omega_\lambda$, with vacuum character $\tfrac12(\Lambda_{0,k}-\Lambda_{0,k+1})$.
As a $W_k$-module, $V_L=W_k\oplus X\oplus J\oplus Y$.
\end{proposition}

\begin{proof}
With $\beta'=2\beta$ and $n=4k$, the lattice $\Z\beta'\cup(\Z\beta'+\beta'/2)=\Z\beta$
is even, since $(\beta,\beta)=n/2=2k$. So $U\oplus M_n=V_L$ is the lattice vertex
algebra, which is simple, with conformal vector $\omega_\lambda$. The computation of
\cite[\S4.1]{ERt} that $\omega_\lambda$ is a conformal vector applies verbatim, since
$e^{2\beta}$ is a Virasoro primary of weight $0$ for $\omega$ with regular self-OPE. The
closed simple subalgebra $W_k\oplus J$ of \S\ref{s:latreal} is a simple vertex
subalgebra containing the vacuum and $\omega_\lambda$, with character
$\chi_{W_k}+\chi_J$. The $W_k$-decomposition is \S\ref{s:latreal}.
\end{proof}

From here on, $\widehat W_k=W_k\oplus J$. For $n\equiv2\pmod4$, that is $k\in\tfrac12+\Z_{\ge0}$,
the lattice $\Z\beta$ is odd and the same construction gives a vertex superalgebra. This
is Flohr's fermionic case, treated in \S\ref{s:n2}.

\subsection{Generators and Flohr's \texorpdfstring{$\cW(2,3k)$}{W(2,3k)}}
\begin{proposition}\label{p:gen}
Let $j$ span the lowest-weight space $J_{3k}$. Then $\widehat W_k$ is strongly generated by
$T$ and the Virasoro primary $j$ of weight $3k$. The singular part of the operator product
$j(z)j(w)$ lies in the Virasoro vacuum module, and so is determined by $c$, $3k$ and the
normalisation of $j$. In particular the coefficient of $j$ in it vanishes.
\end{proposition}

\begin{proof}
Measure charge in units of $\beta$. The vertex operators of $V_L$ are those of the lattice
vertex algebra, and charge is additive under them. By \cite[\S4.4]{ERt}, $j$ has
lowest-charge term $e^{-\beta}$, and $\Psi$, suitably normalised, has lowest-charge term
$e^{-2\beta}$ \cite[\S4.2]{ERt}. Since $Y(e^{-\beta},z)e^{-\beta}=z^{2k}\,(\pm e^{-2\beta}+
O(z))$, the vector $j_{(-2k-1)}j$, of weight $8k$, has charge $-2$ component $\pm e^{-2\beta}$.
It lies in $J\cdot J\subset\widehat W_k\cap V_{L'}=W_k$, whose weight-$8k$ space is spanned
by Virasoro descendants of $\mathbf 1$ and by $\Psi$, as the Virasoro summands of $W_k$ have
lowest weights $0$, $8k$, $24k,\dots$. The Virasoro descendants of $\mathbf 1$ have charges
$\ge0$, since each mode of $\omega_\lambda$ is a charge-preserving mode plus a multiple of a
mode of $e^{2\beta}$ \cite[\S4.1]{ERt}, so preserves or raises charge. Hence
$j_{(-2k-1)}j=v+\alpha\Psi$ with $v$ a descendant of $\mathbf 1$ and $\alpha\ne0$.

For $m\ge0$, $j_{(m)}j\in W_k$ has weight $6k-1-m<8k$, so it is a Virasoro descendant of
$\mathbf 1$. This is the statement on the singular part, and its projection onto the vacuum
Virasoro module is fixed by conformal invariance, $c$ and the weight $3k$. Thus the
$\lambda$-brackets among $T$ and $j$ are normally ordered polynomials in $T$, $j$ and their
derivatives, so the span of normally ordered monomials in $T$, $j$ and their derivatives is
a vertex subalgebra \cite{Kac98}. It contains $\Psi=\alpha^{-1}(j_{(-2k-1)}j-v)$, hence $W_k$,
which is strongly generated by $T$ and $\Psi$ (\S\ref{s:setting}). Its intersection with
$J$ is a nonzero $W_k$-submodule of the simple module $J$, so it contains $J$.
\end{proof}

Flohr's $\cW(2,3k)$ is defined by its two generating fields, the stress tensor and a
primary of weight $3k$, and their operator product expansions at $c=1-24k$, with vanishing
self-coupling \cite[\S\S2--3]{Fl93}. By Proposition~\ref{p:gen}, $\widehat W_k$ is a simple
vertex operator algebra with exactly these data. This is the sense in which it realises
Flohr's $\cW(2,3k)$. Its vacuum character is Flohr's (\S\ref{s:lattice}).

\section{Strong rationality}\label{s:check}

This section proves that $W_k$ and $\widehat W_k$ are $C_2$-cofinite for every $k$
(Proposition~\ref{p:c2}) and then strongly rational (Proposition~\ref{p:zhu}).

\subsection*{Relation with earlier work}
For odd $n$, $C_2$-cofiniteness of $V_{n+2}$ is \cite[Thm.~3.1]{ERt}. The level-nine
singular vector of $\Psi$ gives a differential operator that would have a nonzero
polynomial solution if $R(V_{n+2})$ were infinite-dimensional, and a $2$-adic
recurrence, in which $n(n+4)$ is a $2$-adic unit, excludes such a solution
\cite[\S3.2]{ERt}. A second proof \cite[App.~B.2]{ERt} reduces $C_2$-cofiniteness to
$b_{h+1}\ne0$ for the recurrence \eqref{e:brec} below, and proves this by a $2$-adic
estimate valid for $h=2n\equiv2\pmod4$. Neither $2$-adic argument applies to $n=4k$, because
$n(n+4)$ is even and $h\equiv0\pmod8$. Lemma~\ref{l:reduce} is the reduction of
\cite[App.~B.2]{ERt}, with $b_{h+1}$ replaced by any $b_j$, $j>h$. Lemmas~\ref{l:gauge}
and~\ref{l:formal} are new. In place of a $2$-adic estimate, they transform the recurrence
operator by an explicit gauge into the tensor product of two ${}_1F_2$ operators. These
are the limits $x\to\infty$ of the rank-three systems used for Zhu's algebra in
\cite[App.~B]{ERt}. They then show that the relevant formal solution diverges. This argument
does not use the parity of $n$. Proposition~\ref{p:zhu} is \cite[Thm.~B.3]{ERt}, whose
proof we check for $n=4k$.

\subsection{\texorpdfstring{$C_2$}{C2}-cofiniteness}
Recall that $V$ is $C_2$-cofinite when the quotient $R(V)=V/C_2(V)$ is
finite-dimensional. For $W_k$ this quotient is a commutative algebra generated by the
classes $x=[T]$ and $y=[\Psi]$, so the task is to show that $x$ is nilpotent. The proof
is by contradiction and has four steps.
\begin{enumerate}
\item \emph{Reduction to a scalar sequence} (Lemma~\ref{l:reduce}). The singular vector
  of $\Psi$ at level nine gives linear relations in $R(W_k)$. They lead to a sequence
  $b_j$ defined by a five-term recurrence, and $W_k$ is $C_2$-cofinite as soon as
  $b_j\ne0$ for some $j>2n$.
\item \emph{A differential equation} (Lemma~\ref{l:gauge}). The generating series
  $B=\sum_jb_jw^{-j}$ is a formal solution of a differential operator $L$ of order nine.
  An explicit gauge transformation identifies $L$ with the tensor product of two
  hypergeometric operators $L_t$ and $L_{t^{-1}}$ of order three. This is the one
  identity in the paper that is verified by exact computer algebra.
\item \emph{Divergence} (Lemma~\ref{l:formal}). Each of $L_t$ and $L_{t^{-1}}$ has, up to
  scalars, one formal solution at $w=\infty$ without exponential factor, and the product
  of these two solutions is a divergent series.
\item \emph{Comparison} (Lemma~\ref{l:sectors}). Sorting formal solutions by their
  exponential factors shows that a Laurent polynomial solution of the tensor product
  system is a multiple of that product.
\end{enumerate}
If $W_k$ were not $C_2$-cofinite, then $b_j$ would vanish for all $j>2n$ and $B$ would be
a polynomial in $w^{-1}$. By steps (2) and (4) it would give a Laurent polynomial that
is a multiple of the divergent series of step (3), which is impossible. The argument
uses $n$ only through $t>2$. It therefore gives $C_2$-cofiniteness of $V_{n+2}$ for every
$n\ge1$, with an explicit bound on $\dim R(V_{n+2})$ (Corollary~\ref{c:uniformc2}).

\begin{proposition}\label{p:c2}
For every $k\in\N$, the algebras $W_k$ and $\widehat W_k$ are $C_2$-cofinite.
\end{proposition}

The proof occupies the rest of this subsection. Put $h=2n$ and $t=\delta$. Here $n=4k$ gives $t>5$, and the argument below needs only $t>2$.
In $R(W_k)$ put $x=[T]$, $y=[\Psi]$ and $R_a=[\Psi_{2h-1-2a}\Psi]$ for $0\le a\le h$,
$R_a=0$ otherwise. By strong generation, $R(W_k)$ is generated by $x$ and $y$. Let
$b_j$ be given by the recurrence \cite[(B.3)]{ERt},
\begin{equation}\label{e:brec}
\sum_{q=0}^{4}Q_q(h+4-j,h)\,b_{j+q-4}=0\quad(j\ge1),\qquad b_0=1,\ b_{<0}=0,
\end{equation}
with $Q_q\in\Z[a,h]$ as in \cite[App.~B.1]{ERt}. Explicitly, $Q_q(a,h)=P_q(2h+8-2a,h)$,
where, with $s$ an indeterminate,
\begin{align*}
P_0&=(h-s+8)(h+s-8)(2h-s+8)(h^2+8h-s^2+14s-49)\\
&\qquad\cdot(2h^2-3hs+19h+s^2-14s+49)(2h^2+hs+14h-s^2+8s-16),\\
P_q&=(-2)^q\textstyle\sum_jp_{q,j}(h)\,s^j\quad(q=1,2,3),\qquad P_4=64h(h+8)s,
\end{align*}
The coefficients $p_{q,j}(h)$ are listed in Appendix~\ref{s:recurrence-data}.
 In particular $Q_4(a,h)=-128h(h+8)(a-h-4)$, and $Q_q$ has degree
$9-2q$ in $a$ with leading coefficient $-512,\,768(h+4),\,-384(h+2)(h+6),\,64(h+4)(h^2+8h+8),
\,-128h(h+8)$ for $q=0,\dots,4$. These agree with the polynomials defined in
\cite[App.~B.1]{ERt} from the singular-vector table of \cite[App.~A]{ERt}
(\path{er_appB_check.py}).

\begin{lemma}\label{l:reduce}
If $b_j\ne0$ for some $j>h$, then $W_k$ and $\widehat W_k$ are $C_2$-cofinite.
\end{lemma}

\begin{proof}
Commuting $\Psi_a$ through the level-nine singular vector of $\Psi$ gives the
relations
\[
\textstyle\sum_{q=0}^4Q_q(a,h)\,x^qR_{a-q}=0\qquad(a\in\Z)
\]
in $R(W_k)$ \cite[(B.1)]{ERt}. Their derivation does not use the parity of $n$. As in the proof of
\cite[Thm.~B.1]{ERt}, with $T_j=x^jR_{h-j}$ they give $x^3T_j=b_j\,x^3R_h$ for all
$j\ge0$, and $T_j=0$ for $j>h$. So if $b_j\ne0$ for some $j>h$, then $x^3R_h=0$. Since
$R_0=\nu\mathbf 1$ with $\nu\ne0$, and $R_n=\alpha x^n+Cy$ with $C\ne0$ the coefficient of
$\Psi$ in $\Psi_{h-1}\Psi$ \cite[Lemma~4.4]{ERt} (stated for every $n$), this gives
$x^{h+3}=0$ and $x^{n+3}y=0$. With $y^2\in\mathbb Cx^{2n}+\mathbb Cx^ny$, the monomials
$x^i$, $i\le h+2$, and $x^iy$, $i\le n+2$, span $R(W_k)$. Finally,
$\widehat W_k=W_k\oplus J$ is a finite sum of $W_k$-modules, which are $C_2$-cofinite
since $W_k$ is \cite{Buhl}, and $C_2(\widehat W_k)\supseteq\operatorname{span}\{a_{-2}b:a\in
W_k,\ b\in\widehat W_k\}$.
\end{proof}

Let $\theta=w\,d/dw$. The recurrence says that $B=\sum_{j\ge0}b_jw^{-j}$ is a formal
solution of
\[
L=\sum_{q=0}^{4}w^q\,Q_q(h+q+\theta,h),
\]
an operator of order $9$ whose coefficient of $\theta^9$ is the constant $-512$. For $T\in\{t,t^{-1}\}$ let
\[
L_T=\theta\big(\theta+\tfrac12-T\big)\big(\theta+1-3T\big)-Tw\big(\theta+1-2T\big),
\]
the operator of ${}_1F_2(1-2T;\tfrac32-T,2-3T;Tw)$. These are the limits $x\to\infty$
of the rank-three hypergeometric systems of \cite[(B.8)]{ERt}.

\begin{lemma}\label{l:gauge}
Put $\gamma=-(2n+2)$. Let $r_{ij}\in\Q(t)[w,w^{-1}]$, $0\le i,j\le2$, be the explicit coefficients in Appendix~\ref{s:gauge-coefficients}.
For solutions $f$ of $L_t$ and $g$ of $L_{t^{-1}}$, in any differential extension of
$\mathbb C(w)$, the function $\Phi=w^\gamma\sum_{i,j}r_{ij}\,\theta^if\,\theta^jg$
satisfies $L\Phi=0$. Define the $9\times9$ matrix $G$ by
\[
 w^{-\gamma}(\theta^m\Phi)_{0\le m\le8}
 =G\,(\theta^if\,\theta^jg)_{i,j}.
\]
Then $G$ satisfies $\theta G+\gamma G+GA=CG$, with $A$ and
$C$ the connection matrices of $L_t\otimes L_{t^{-1}}$ and of $L$, and
\[
\det G=\frac{(t-2)^{12}(t-1)^{21}(2t-1)^{12}(t+1)^5(t+2)^2(2t+1)^2}{2^{11}\,t^{27}}\;w^9 .
\]
\end{lemma}

\begin{proof}
Both statements are identities in $\Q(t)[w,w^{-1}]$, with $h=2n$
replaced by $2(t+t^{-1}-2)$. After clearing powers of $2$ and $t$ from
the denominators, they are polynomial identities in
$\Z[t,w,w^{-1}]$. The supplementary exact calculation reconstructs
the coefficients of Appendix~\ref{s:gauge-coefficients}, forms the
connection matrices and verifies the gauge identity and determinant
over $\Q(t)$; see \S\ref{s:computations}. In particular,
\[
 \theta\log\det G=\operatorname{tr}C-\operatorname{tr}A-9\gamma=9,
\]
so the determinant is a constant multiple of $w^9$.
\end{proof}

For $t>2$ the determinant is nonzero, so $G$ is invertible over $\mathbb C[w,w^{-1}]$.

\begin{lemma}\label{l:formal}
For $T\in\{t,t^{-1}\}$, $L_T$ has the formal solution
\[
h_T=w^{2T-1}\sum_{i\ge0}d_i(T)\,w^{-i},\qquad
d_i(T)=\frac{(1-2T)_i\,(\tfrac12-T)_i\,(T)_i}{i!\,T^i},
\]
and every formal solution of $L_T$ at $w=\infty$ without exponential factor is a
multiple of $h_T$. The product $h_th_{t^{-1}}=w^{2n+2}\sum_Nc_Nw^{-N}$,
$c_N=\sum_{i+j=N}d_i(t)d_j(t^{-1})$, is a divergent series.
\end{lemma}

\begin{proof}
Substituting $w^{2T-1-i}$ into $L_T$ gives the recurrence for $d_i(T)$. The Newton
polygon of $L_T$ at $\infty$ has a slope-$\tfrac12$ part of length $2$, giving the
formal solutions with factors $e^{\pm2\sqrt{Tw}}$, and a horizontal part of length $1$.
Also $(2t-1)+(2t^{-1}-1)=2n+2$.

For $t>2$ the parameters $a=1-2t^{-1}$, $b=\tfrac12-t^{-1}$, $c=t^{-1}$ lie in $(0,1)$, so
$d_j:=d_j(t^{-1})=(a)_j(b)_j(c)_jt^j/j!>0$. Also
$|d_i(t)|\le\delta_i:=(2t-1)_i(t-\tfrac12)_i(t)_i/(i!\,t^i)$. For $x>0$ there are
$0<\kappa_x\le K_x$ with $\kappa_x(i+1)^{x-1}\le(x)_i/i!\le K_x(i+1)^{x-1}$ for all $i\ge0$.
Hence, with $\sigma=a+b+c-3=-\tfrac32-2t^{-1}\in(-3,0)$, there is a constant $K$ with
\[
\frac{\delta_i\,d_{N-i}}{d_N}\le K\binom Ni^{-2}t^{-2i}(i+1)^{4t}
\Big(\frac{N+1}{N-i+1}\Big)^{-\sigma}\qquad(0<i\le N).
\]
For $0<i\le N/2$ the right side is at most $2^3K\,N^{-2}t^{-2i}(i+1)^{4t}$, and for
$N/2<i\le N$ it is at most $K\,t^{-N}(N+1)^{4t+3}$. So
$\sum_{0<i\le N}\delta_id_{N-i}/d_N\to0$, that is $c_N=d_N(1+o(1))$. Since
$d_N\ge\kappa\,(N!)^2t^N(N+1)^{\sigma}$, $|c_N|^{1/N}\to\infty$.
\end{proof}

We use the following facts on formal solutions at the irregular singular point $w=\infty$
\cite{Was65}. A system $\theta Z=MZ$, with $M\in\mathbb C[w,w^{-1}]^{r\times r}$,
has a fundamental matrix of formal solutions of the form
\[
 F(w^{1/p})\,w^{\Lambda}\,e^{Q(w^{1/p})}.
\]
Here $p\in\N$, $F$ is an invertible matrix of formal Laurent series in $w^{-1/p}$,
and $\Lambda$ is constant and commuting
with $Q$, and $Q$ diagonal, with entries polynomials in $w^{1/p}$ without constant term
(Hukuhara--Turrittin--Levelt). For each $q$ occurring in $Q$, the formal solutions with
exponential factor $e^q$ form a subspace, and the space of formal solutions is the direct
sum of these subspaces over the distinct $q$.

\begin{lemma}\label{l:sectors}
\begin{enumerate}
\item For $T\in\{t,t^{-1}\}$, the exponential factors of $L_T$ at $\infty$ are $1$ and
  $e^{\pm2\sqrt{Tw}}$, each with a one-dimensional space of formal solutions. That for $1$
  is spanned by $h_T$, without logarithms.
\item The system $\theta E=AE$ of $L_t\otimes L_{t^{-1}}$ has the fundamental system of the
  nine products of these solutions, with exponential factors $e^{q_1+q_2}$,
  $q_1\in\{0,\pm2\sqrt{tw}\}$, $q_2\in\{0,\pm2\sqrt{w/t}\}$. These nine are distinct, and
  $q_1+q_2=0$ only for $q_1=q_2=0$.
\item Every solution of $\theta E=AE$ in $\mathbb C[w,w^{-1}]^9$ is a multiple of the vector
  $(\theta^ih_t\,\theta^jh_{t^{-1}})_{i,j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In $L_T$ the term $\theta^3$ has weight $(3,0)$ and $Tw\theta$ weight $(1,1)$ in
(order, power of $w$), so the Newton polygon at $\infty$ has a side of slope $\tfrac12$ and
length $2$ and a horizontal side of length $1$. The first gives two solutions, after the
ramification $w=u^2$, with $q=\pm2\sqrt{Tw}$, from $\theta^2\sim Tw$. The second gives
solutions $w^\rho\sum_id_iw^{-i}$ without exponential factor. The coefficient of
$w^{\rho+1}$ forces $\rho+1-2T=0$, a single exponent, so this space is one-dimensional,
without logarithms, and spanned by $h_T$ (Lemma~\ref{l:formal}).

(2) If $\Phi_1,\Phi_2$ are fundamental matrices for $L_t$ and $L_{t^{-1}}$, then
$\Phi_1\otimes\Phi_2$ is one for $A=A_t\otimes1+1\otimes A_{t^{-1}}$, the system of
$L_t\otimes L_{t^{-1}}$ in the basis $(\theta^if\,\theta^jg)$. Exponential factors multiply.
Since $t>2$, one has $\sqrt t>2/\sqrt t$. Thus the nine coefficients
$0$, $\pm\sqrt t$, $\pm1/\sqrt t$, $\pm(\sqrt t+1/\sqrt t)$ and
$\pm(\sqrt t-1/\sqrt t)$ are distinct. Hence the nine sums $q_1+q_2$ are distinct,
and a sum vanishes only for $q_1=q_2=0$.

(3) A Laurent polynomial solution is a formal solution with exponential factor $1$, so by
the direct sum decomposition it lies in the factor-$1$ subspace, which by (1) and (2) is
spanned by $h_t\otimes h_{t^{-1}}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:c2}]
Suppose $W_k$ is not $C_2$-cofinite. By Lemma~\ref{l:reduce}, $B$ is a polynomial in
$w^{-1}$, so $Y=(\theta^mB)_{m}$ is a solution of $\theta Y=CY$ in
$\mathbb C[w,w^{-1}]^9$. By Lemma~\ref{l:gauge}, $E=w^{-\gamma}G^{-1}Y$ is a solution of
$\theta E=AE$ in $\mathbb C[w,w^{-1}]^9$. By Lemma~\ref{l:sectors}(3),
$E=\lambda\,(\theta^ih_t\,\theta^jh_{t^{-1}})_{i,j}$ for some $\lambda$, and
$E_{00}=\lambda h_th_{t^{-1}}$ is a Laurent polynomial. By Lemma~\ref{l:formal},
$\lambda=0$. Then $E=0$, $Y=0$ and $B=0$, contradicting $b_0=1$.
\end{proof}

\begin{corollary}\label{c:uniformc2}
For every integer $n\ge1$, the diagonal Virasoro vertex algebra $V_{n+2}$
is $C_2$-cofinite. With $x=[T]$ and $y=[\Psi]$ in $R(V_{n+2})$,
\[
 x^{2n+3}=x^{n+3}y=0,\qquad \dim_{\mathbb C}R(V_{n+2})\le 3n+6.
\]
In particular its associated variety is a point.
\end{corollary}
For odd $n$, $C_2$-cofiniteness of $V_{n+2}$ is \cite[Thm.~3.1, App.~B]{ERt}, and
Corollary~\ref{c:uniformc2} gives a second proof and extends the bound of
\cite[Thm.~B.1]{ERt} from odd $n\ge3$ to every positive integer $n$.
\begin{proof}
The preceding gauge, formal-solution, and singular-vector arguments require only
$n\ge1$, so that $t+t^{-1}=n+2$ has its larger solution $t>2$ and the displayed
determinant is nonzero. The reduction of Lemma~\ref{l:reduce}, which is valid for
every $n$, gives $x^{h+3}=x^{n+3}y=0$ with $h=2n$. It also shows that the
$C_2$-algebra is spanned by $1,x,\ldots,x^{2n+2}$ and
$y,xy,\ldots,x^{n+2}y$, a total of $3n+6$ elements. A finite-dimensional
connected graded algebra has a one-point reduced spectrum.
\end{proof}

As a numerical check, $\Phi$ of Lemma~\ref{l:gauge} with
$f=h_t$, $g=h_{t^{-1}}$ is a multiple of $B$, to $60$ digits for $k=1,2$
(\path{gauge_series_check.py}),
and $b_{h+1}$, computed exactly in $\Q$, is nonzero for $k\le250$.

\subsection{Strong rationality}
Given $C_2$-cofiniteness, what remains for strong rationality is rationality, and for
this it suffices that Zhu's algebra $A(W_k)$ is semisimple \cite[Main Thm.~3]{McR}. Zhu's
algebra is a finite-dimensional commutative algebra generated by $[T]$ and $[\Psi]$. Its
simple modules correspond to the simple $W_k$-modules, and the eigenvalue of $[T]$ is
the lowest weight. So the proposition below has two parts. It shows that $A(W_k)$ has no
nilpotent elements. It also locates the possible lowest weights on two explicit grids,
with each nonzero value occurring at most once. The second part is used later. The grids
and the multiplicity bound are the input for the classification of the simple modules
in \S\ref{s:rep}.

For odd $n$ the proposition is proved in the earlier paper \cite[Thm.~B.3]{ERt}. That
proof studies each local factor of $A(V_{n+2})$ through a differential system of rank
nine depending on the lowest weight, and it is long. We do not repeat it. Instead we
list the six places where it uses a property of $n$, and check each of them for $n=4k$.

\begin{proposition}\label{p:zhu}
For every $k\in\N$, Zhu's algebra $A(W_k)$ is semisimple, and $W_k$ and $\widehat W_k$ are
strongly rational. The lowest weight of every simple $W_k$-module lies in
\[
\{a^2/4n-n/4:a\in\Z\}\cup\{b^2/4m-n/4:b\in\Z\},
\]
and each such value other than $0$ is the lowest weight of at most one simple
$W_k$-module. In particular every lowest weight is at least $-n/4=-k$, and $Y$ is the
unique simple $W_k$-module of lowest weight $-k$.
\end{proposition}

\begin{proof}
In $A(W_k)$ put $x=[T]$ and $y=[\Psi]$. By strong generation, $A(W_k)$ is generated by
$x$ and $y$, and $x$ is central, so $A(W_k)$ is commutative \cite[\S5.1]{ERt}. By
Proposition~\ref{p:c2} it is finite-dimensional, so it is a product of local Artin
algebras, each with a single residue of $x$. We use the local-factor argument of
\cite[Thm.~B.3]{ERt}, with Proposition~\ref{p:c2} in place of the odd-$n$ $2$-adic
argument of \cite[App.~B.2]{ERt}. The residues of $x$ are rational by
\cite[Cor.~5.10]{Miy}. The local-factor argument uses the following properties,
which hold for $n=4k$.
\begin{enumerate}
\item $t+t^{-1}=n+2\ge6$, so $t>4$ and the $t$-factors of $K(t)$ and of the
  exceptional minors in \cite[Prop.~B.2]{ERt} are nonzero. The identities of
  \cite[Prop.~B.2]{ERt} are over $\Q(t,x,w)$.
\item $t$ is irrational, since $n(n+4)=16k(k+1)$ is not a square. This gives the
  resonance statement of \cite[App.~B.5]{ERt} (integral exponent differences only in
  the class $0,n,3n$) and the exceptional set
  $\mathcal E=\{0,1,3n/4,3n/4+4\}$ of \cite[(B.11)]{ERt}. Its derivation compares
  coefficients in the basis $1,t$ and uses nothing else about $n$.
\item $\sqrt{nm}$ is irrational, which makes the zeros of the trace function
  $G(x)$ of \cite[(B.12)]{ERt} simple. Away from $\mathcal E$ each local factor of
  $A(W_k)$ is therefore $\mathbb C$, and lies over a single $x$.
\item At $x=1$ and $x=3n/4+4$ the hypergeometric parameters are
  $(1-2t,-2t,2)$ and $(1-2t,t+3,-3t-1)$. This uses only $(t+1)^2=mt$. The
  exclusion of these fibres \cite[App.~B.7]{ERt} uses the exponents $n$ and $3n$ of the
  products $(1,1)$, $(2,2)$, which follow from $t+t^{-1}=n+2$, and $\deg P\le h=2n$.
\item At $x=0$ and $x=3n/4$ the parameters are $(1-2t,2-2t,0)$ and
  $(1-2t,t-1,3-3t)$, using $(t-1)^2=nt$. The fibres are realised by $W_k$, $X$ and by
  $J$, which exist for every $n$ \cite[Thm.~4.1]{ERt}. The nonvanishing of $\nu$ and of
  the self-coupling $C$ is \cite[Lemma~4.4]{ERt}, also for every $n$.
\item The zeros of the factors $A$, $B$ in \cite[(B.10)]{ERt} are $x=(3t-2)/4$ and
  $x=(3-2t)/(4t)$, irrational. $C_t$ vanishes at $x=3(t-1)^2/(4t)=3n/4$.
\end{enumerate}
The higher Zhu circle relations and skew symmetry give the universal polynomial of
\cite[App.~B.3]{ERt} of degree at most $2n$. Its normalization and its relation to $y$
use the nonzero couplings in (5). In \cite[App.~B.4--B.6]{ERt}, (1) permits the gauge
transformation, (2) identifies the exceptional residues, and (3) makes the
nonexceptional local factors one-dimensional. The hypergeometric analysis in
\cite[App.~B.7--B.8]{ERt} applies by (4) and (5), with the possible zeros of the
determinant factors covered by (6). These steps give semisimplicity of $A(W_k)$,
with two factors at $x=0$ and at most one at each other residue. Every residue is
$3n/4$ or a zero of $G(x)$, so it lies on one of the two stated grids, including
$3n/4=(2n)^2/(4n)-n/4$. For $n=2$, the nonvanishing check (1) is made separately in
\S\ref{s:n2}, where $t=2+\sqrt3<4$.

$W_k$ is simple, self-contragredient and of CFT type (\S\ref{s:setting}), so
\cite[Main Thm.~3]{McR}
gives strong rationality. $\widehat W_k=W_k\oplus J$ is simple (Proposition~\ref{p:lattice})
and of CFT type, since $h_J=3k>0$. Its weight-one space is zero, so it is
self-contragredient \cite{Li94}. It is $C_2$-cofinite by Proposition~\ref{p:c2}.
The corresponding commutative algebra $\mathbf 1\oplus J$ in
$\operatorname{Rep}W_k$ is connected and simple as a module over itself, because
$\widehat W_k$ is simple. It is therefore separable by
\cite[Thm.~2.26]{CMSY} and \cite[Thm.~6.10]{KZ}, as in the proof of
Theorem~\ref{t:ng}(1). Its category of local modules, which is the module category
of $\widehat W_k$ \cite{CKM}, is consequently semisimple. Finally, $-n/4$ is attained by $Y$, and
$a^2/4n-n/4=-n/4$ or $b^2/4m-n/4=-n/4$ only for $a=b=0$, so $Y$ is the only simple module
of lowest weight $-n/4$. All other values are larger.
\end{proof}

This route does not use the main-text rationality argument of \cite[\S5]{ERt}, which
does not transfer directly. The reason is that \cite[Prop.~5.5]{ERt} excludes a simple of lowest weight
$-n/4$ because $-n/4\notin\Z$ for odd $n$, whereas here $Y$ has lowest weight $-k\in\Z$.

\begin{corollary}\label{c:M}
As a $\widehat W_k$-module, $V_{\sqrt{2k}\Z}=\widehat W_k\oplus M$, with $M$ simple and
$M\cong X\oplus Y$ as a $W_k$-module. $M$ has lowest weight $-k$ and character
$\tfrac12(\Lambda_{0,k}+\Lambda_{0,k+1})$. Moreover $J\boxtimes X\cong Y$ in
$\operatorname{Rep}W_k$.
\end{corollary}

\begin{proof}
Lemma~\ref{l:JJ} applies by Proposition~\ref{p:zhu}, so $J$ is a simple current
and $J\otimes J\cong W_k$. That lemma uses only strong rationality, the known
characters and the unique minimal module, and does not use this corollary.
The last statement now follows as in \cite[\S4.8]{ERt}. The induction of $J$ to the lattice extension
$U$ is invertible, hence simple, and maps onto $M_n=J\oplus Y$, so $U\boxtimes J\cong
J\oplus Y$ and $X\boxtimes J\cong Y$. By Proposition~\ref{p:zhu}, $\widehat W_k$ is
rational, so the $\widehat W_k$-module $V_L$ is a direct sum of simple modules, and
$\widehat W_k$ is a summand. Let $M$ be a complement. By Krull--Schmidt for
$W_k$-modules, $M\cong X\oplus Y$ as a $W_k$-module. If $M$ were not simple, one of its
summands would be a $\widehat W_k$-module with underlying $W_k$-module $X$ (or $Y$). Then
$J$ acts on it, and not by zero, since otherwise every element of $J\cdot J$, which contains a
nonzero element of $W_k$, would act by zero, and its annihilator is a nonzero ideal of
the simple algebra $W_k$. So there is a nonzero intertwining operator of type
$\binom{X}{J\ X}$, that is, $\operatorname{Hom}(J\boxtimes X,X)\ne0$. But $J\boxtimes X\cong
Y\not\cong X$, a contradiction. Similarly for $Y$, as $J\boxtimes Y\cong X$.
\end{proof}

\section{The near-group category}\label{s:ng4k}
This section shows that the $W_k$-modules over the lattice extension $U=W_k\oplus X$
form a $\Z_2$-graded fusion category whose trivial component is a near-group category
of type $\Z_{4k}+4k$ (Theorem~\ref{t:ng}).

Recall that a near-group category of type $G+\mu$ has the elements of a finite group $G$
as its invertible simple objects, and one further simple object $R$, with
$R\otimes R=\bigoplus_{g\in G}g\oplus\mu R$. The idea of the construction is the
following. The lattice vertex operator algebra $U$ is a finite extension
$U=W_k\oplus X$ of $W_k$. So $U$ is a commutative algebra $A'$ in
$\cC=\operatorname{Rep}W_k$, and the $W_k$-modules with a compatible action of $A'$ form a
fusion category $\mathcal N$. Among its objects are the $2n$ modules of the vertex
operator algebra $U$, which are invertible and are known from the lattice. The theorem
says that $\mathcal N$ has exactly two further simple objects, and that one half of
$\mathcal N$ is a near-group category.

The proof has three parts. Part (1) combines general results on commutative algebras in
modular categories with a count of ranks. Part (2) uses the simple current $J$ to split
$\mathcal N$ into two halves $\mathcal N_\pm$. Part (3) is the main step. It determines
the multiplicity of $R$ in $R\otimes R$ from two sides, by Frobenius--Perron dimensions
and by a bound on a space of intertwiners (Lemma~\ref{l:bimod}). The classification of
the simple $W_k$-modules is not used. On the contrary, the near-group category is the
main tool for that classification in \S\ref{s:rep}.

By Proposition~\ref{p:zhu}, $W_k$ is strongly rational, so
$\cC=\operatorname{Rep}W_k$ is a modular tensor category \cite{Hu08b}. Let
$A'=U=\mathbf 1\oplus X$, regarded as a commutative algebra in $\cC$, and put
$\mathcal N=\cC_{A'}$. Write $d=\FPdim X$.

We record a lattice computation used here and in Theorem~\ref{t:selfdual}.
Put $u=e^{\beta'}$ in $U$. The lowest-weight space of $X$ is spanned by
$x_0=\mathbf 1+2\lambda u$ \cite[(4.8)]{ERt}. The lattice product gives
$u_{(-1)}u=0$, and therefore
\[
 (x_0)_{(-1)}x_0=\mathbf 1+4\lambda u=2x_0-\mathbf 1.
\]
Both components $X\otimes X\to\mathbf 1$ and $X\otimes X\to X$ of the multiplication
of $A'$ are consequently nonzero.

\begin{theorem}\label{t:ng}
The following hold for every $k\in\N$.
\begin{enumerate}
\item $A'$ is connected \'etale, and $\mathcal N$ is a fusion category of rank $2n+2$.
  Its invertible objects are the $2n$ local modules $M_a$, $a\in\Z/2n$, with the
  lattice fusion rules.
\item Monodromy with $J$ is a faithful $\Z_2$-grading
  $\mathcal N=\mathcal N_+\oplus\mathcal N_-$, and $\mathcal N_+=\cC'_{A'}$ is the
  category of $A'$-modules in the centraliser $\cC'$ of $J$.
\item $\mathcal N_+$ has simple objects $M_{2x}$, $x\in\Z/n$, and one further simple
  $R$, with
  \[
  M_{2x}M_{2y}=M_{2x+2y},\qquad M_{2x}R=RM_{2x}=R,\qquad R^*=R,\qquad
  R^2=\bigoplus_{x\in\Z/n}M_{2x}\oplus nR .
  \]
  Thus $\mathcal N_+$ is a near-group category $\Z_{4k}+4k$ with cyclic group, and
  $\FPdim R=\tfrac12(n+\sqrt{n(n+4)})=\delta-1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $A'$ is a commutative algebra with trivial twist in $\cC$, since $U$ is a vertex
operator algebra extending $W_k$ \cite{HKL}, and it is simple as a module over itself, since
$U$ is simple \cite[Thm.~4.1]{ERt}. It is connected, as $X\not\cong\mathbf 1$. By
\cite[Thm.~2.26]{CMSY}, the category of modules over a simple commutative algebra in a
braided fusion category is a fusion category, so $\mathcal N$ is fusion. Then $A'$ is
separable by \cite[Thm.~6.10]{KZ}. So $A'$ is connected \'etale, as in
\cite[Lemma~6.1]{ERt}. The local modules
form $\operatorname{Rep}U$, the $2n$ lattice modules $M_a$ \cite[\S4.1]{ERt}, and they
are invertible. By \cite[Lemma~6.2]{ERt}, $\operatorname{rank}\mathcal N$ is the sum of
$\dim\operatorname{End}_\cC$ of the restrictions of the $M_a$. By
\cite[Thm.~4.1]{ERt} these restrictions are $\mathbf 1\oplus X$, $J\oplus Y$, and
$2n-2$ simple modules. So $\operatorname{rank}\mathcal N=2+2+(2n-2)=2n+2$.

(2) $J\otimes J\cong W_k$ by \cite[\S4.4]{ERt}. This uses $C_2$-cofiniteness of $W_k$.
Monodromy with $J$ is therefore a natural automorphism of each object, with square
the identity \cite[Lemma~2.13]{CKL}, and it is multiplicative under $\otimes$. Since
$A'\in\cC'$, it commutes with the $A'$-action, so on a simple $A'$-module it is a
scalar $\pm1$. This gives a $\Z_2$-grading of $\mathcal N$ with trivial component
$\cC'_{A'}$. The monodromy of $J$ with the underlying object of $M_a$ is $(-1)^a$,
from the lattice braiding \cite[\S4.8]{ERt}, so the grading is faithful and the
invertibles in $\mathcal N_+$ are the $M_{2x}$.

(3) By (1) there are exactly two non-invertible simples. By (2), the even labels
give $n$ invertibles in $\mathcal N_+$, forming $2\Z/2n\cong\Z_n$, and the odd labels
give $n$ in $\mathcal N_-$.
\cite[Lemma~3.11]{DMNO} gives $\FPdim\mathcal N=\FPdim\cC/(1+d)$, and
\cite[Cor.~3.32]{DMNO} gives $\FPdim\cC=(1+d)^2\cdot2n$. Hence each component has
dimension $n(1+d)$, which exceeds $n$. So each component contains exactly one
non-invertible simple. Call the one in $\mathcal N_+$ $R$, and put $r=\FPdim R$.
Then
\[
r^2=nd .
\]
Since $R$ is the unique non-invertible simple of $\mathcal N_+$, it is self-dual and
fixed by the invertibles. By Frobenius reciprocity each invertible occurs once in
$R^2$, so $R^2=\bigoplus_x M_{2x}\oplus\mu R$ for some $\mu\in\Z_{\ge0}$.

The free module $F(X)$ lies in $\mathcal N_+$. By adjunction it contains $\mathbf 1$
once and no other invertible, so $F(X)=\mathbf 1\oplus bR$ with $d=1+br$. Also
$\dim\operatorname{End}F(X)=1+N_{XX}^X$, so $b^2=N_{XX}^X$. The vacuum and self
channels of the multiplication of $A'$ are nonzero by the lattice computation
above, so $b\ge1$. The bimodule
bound of Lemma~\ref{l:bimod} (whose proof does not use this theorem) gives
$N_{XX}^X\le2$, hence $b=1$. Now $r^2=n+\mu r$ and $r^2=n(1+r)$ give $\mu=n$, and $r$ is the positive root of $r^2=nr+n$.
\end{proof}

By Proposition~\ref{p:evenng}, the theorem agrees with the modular data for
$k\le6$. The object $M_n=F(J)$ lies in $\mathcal N_+$ and generates the order-two
subgroup of $\Z_{4k}$. The de-equivariantisation of $\mathcal N_+$ by this subgroup
is the category $\cD=(\operatorname{Rep}\widehat W_k)_A$, $A=\mathbf 1\oplus M$ (Theorem~\ref{t:double}(3)).

\section{Simple modules and modular data}\label{s:rep}

This section classifies the simple $W_k$-modules, with their characters, and identifies
the modular data of $\operatorname{Rep}W_k$ with the theta modular data
(Theorem~\ref{t:class}). It then shows that Flohr's list of simple $\widehat W_k$-modules is
complete and determines the modular data of $\operatorname{Rep}\widehat W_k$, including the
block on the four fixed-point modules, which the characters do not determine
(Theorem~\ref{t:fixed}).

The difficulty is that the lattice supplies only about half of the simple modules. A
simple $W_k$-module that occurs in a module of the lattice algebra $U$ can be read off
from the lattice. This gives $W_k$, $X$, $J$, $Y$ and the modules $A_a$. The remaining
modules $B_b$ do not occur in any module of $U$. They arise only as summands of tensor
products, and their number and their characters have to be determined. We therefore
proceed indirectly, in three subsections. Section~\ref{s:md} records
the answer that the characters suggest, a representation of $SL_2(\Z)$ on $2n+6$ theta
functions. Section~\ref{s:simple} proves that this is the answer. The missing modules
are counted by inducing them to the near-group category of \S\ref{s:ng4k}, where each
becomes a multiple of a non-invertible simple object. Their characters are then
determined from the modular $S$-matrix and the bounds on lowest weights of
Proposition~\ref{p:zhu}. Section~\ref{s:w3k} passes from $W_k$ to its extension
$\widehat W_k$ by $J$. This step is formal, except at the two modules fixed by $J$.

\subsection{Modular data}\label{s:md}
This subsection describes the expected modular data, before any module beyond those of
the lattice is known to exist. The $2n+6$ functions below are closed under
$\tau\mapsto-1/\tau$ and $\tau\mapsto\tau+1$, and the matrix $S$ by which the first
transformation acts is explicit. Proposition~\ref{p:even} records, for $k\le6$ and by
direct computation, that $S$ has the properties of the $S$-matrix of a modular tensor
category, and that the simple current $J$ acts as Flohr's list of representations
requires. It is a consistency check and a guide. Its statements are proved for every $k$
in \S\ref{s:simple} (Theorem~\ref{t:class} and Corollary~\ref{c:Jact}).

The theta functions $\chi_{W_k},\chi_X,\chi_J,\chi_Y$, $\Lambda_{\alpha,n}$
($1\le\alpha<n$) and $\Lambda_{\beta,m}$ ($1\le\beta<m$) span a representation of
$SL_2(\Z)$. The matrix of $S$ in this basis is computed from the theta
transformation \cite[(9.1)]{ERt}.

\begin{proposition}[numerical]\label{p:even}
For $n=4k$ and $1\le k\le6$, computed from the theta functions (for all $k$, see
Corollary~\ref{c:Jact}):
\begin{enumerate}
\item The matrix $S$ is symmetric and unitary, and its Verlinde coefficients
  (vacuum $\chi_{W_k}$) are non-negative integers. The rank is $2n+6$.
\item $J\otimes J\cong W_k$, $\theta_J=1$, $J\otimes X=Y$, and the $J$-fixed simples
  are $\Lambda_{n/2,n}$ and $\Lambda_{m/2,m}$. The centraliser $\cC'$ of $J$ has
  rank $n+4$. Its $J$-orbits, with the two fixed points counted twice, number
  $2k+5$. This is the number of representations of $\cW(2,3k)$ in \cite[Table 4.1]{Fl93},
  the fixed points giving $a_k^\pm$ and $b_{k+1}^\pm$.
\end{enumerate}
\end{proposition}

\subsection{Simple modules}\label{s:simple}
For odd $n$ the simple $W_k$-modules are classified in \cite[Thm.~9.2]{ERt}. There are
$2n+6$, each with one-dimensional top space, with characters
\[
\chi_{W_k},\ \chi_X,\ \chi_J,\ \chi_Y,\qquad A_a:\ \Lambda_{a,n}\ (1\le a<n),\qquad
B_b:\ \Lambda_{b,m}\ (1\le b<m),
\]
and $A(W_k)\cong\mathbb C^{2n+6}$ \cite[\S9.4]{ERt}. The modular data is the theta
modular data \cite[\S8]{ERt}.

For $n=4k$ the same $2n+6$ theta functions occur (\S\ref{s:md}). The lattice
realisation gives, for every $k$, the simple modules $W_k$, $X$, $J$, $Y$ and the
restrictions $A_a$ of $M_{n\pm a}$, $1\le a<n$ \cite[Thm.~4.1]{ERt}. Here we use the
indexing of \S\ref{s:double}, in which $M_s$ has lowest weight $s^2/4n-s/2$ modulo $1$,
$M_0=U$ and $M_n=J\oplus Y$. Thus $M_s$ restricts to $A_{|n-s|}$. These are $n+3$ of the
$2n+6$. The remaining $n+3$ characters are the $\Lambda_{b,m}$. For odd $n$ the
corresponding modules are constructed in \cite[\S7]{ERt}. Those with odd $b$ are the
summands of the complement of $\mathbf 1\oplus X\oplus\bigoplus_x Z_x$ in $X\otimes X$,
and the others are their translates by the semion. Two features of $n=4k$ change this
argument.
\begin{enumerate}
\item $J$ is a boson. Indeed $\theta_J=e(3k)=1$ and $J\otimes J\cong W_k$
  \cite[\S4.4]{ERt}. So $\langle J\rangle$ is Tannakian and does not split off. There is no analogue of the semion
  factorisation $\cC\simeq\mathrm{Sem}\boxtimes\cC_0$ of the Haagerup family
  \cite[\S1(B)]{Ev26}, and $J$-translation preserves the centraliser $\cC'$ of $J$.
\item $J$ has fixed points, namely $J\otimes A_{n/2}\cong A_{n/2}$ and
  $J\otimes B_{m/2}\cong B_{m/2}$ (Corollary~\ref{c:Jact}). For odd $n$, $J$ acts
  freely.
\end{enumerate}
For odd $n$, the classification in \cite[\S7]{ERt} does not construct the missing
modules directly. It counts them through the category of modules over
$A'=\mathbf 1\oplus X$. Each unknown simple induces to a multiple of the non-invertible
simple, and the bimodule bound \cite[Thm.~7.4]{ERt} forces the multiple to be one. This
argument carries over to $n=4k$, using the near-group category of
Theorem~\ref{t:ng}. Write $F\colon\cC\to\mathcal N=\cC_{A'}$ for the free-module functor,
$R_+=R$ and $R_-$ for the non-invertible simples of $\mathcal N_+$ and $\mathcal N_-$,
and $\cC''$ for the simples with monodromy $-1$ with $J$.

\begin{lemma}\label{l:bimod}
For every $n\ge1$, and in particular for $n=4k$, the bimodule $A(X)$ is generated over
$A(W_k)$ on the left and right by two classes, of weights $0$ and $1$. Consequently
$N_{XS}^{\,T}\le2$ for all simple $W_k$-modules $S,T$.
\end{lemma}

\begin{proof}
This is \cite[Thm.~7.4]{ERt}, stated there for odd $n$. Its proof uses the following,
each valid for every $n\ge1$.
\begin{enumerate}
\item The decomposition $X=\bigoplus_{j\ge0}X_j$ with $0\to M_j\to X_j\to K_j\to0$
  \cite[(7.7)]{ERt}, where $M_j$ is the Verma module of weight $h_j=nj(j+1)$ and $K_j$
  the irreducible Verma module of weight $g_j=h_j+(2j+1)^2$. This rests on
  \cite[Lemmas~4.3, 4.5]{ERt}, proved for every $n$. Distinct blocks are disjoint
  because $n(n+4)$ is not a square.
\item The transition maps of \cite[Lemma~7.3]{ERt}. Their proof uses the lattice
  $\Z\beta$, $(\beta,\beta)=2n$, the C$_1$-image theorem, and invariance of the form
  under the primary $\Psi$ of even weight $2n$. None depends on the parity of $n$.
\item The weight comparisons in the induction, namely $h_{j+1}-h_j=2n(j+1)>2n$ for
  $j\ge1$, $g_{j+1}-g_j=2(n+4)(j+1)>2n$, and $h_l\ne g_{j}$ for all $l,j$. The last
  holds because $j(j+1)$ is even, so every $h_l$ is even and every $g_j$ is odd, for
  every $n$. The statement ``since $n$ is odd'' in \cite[\S7.2]{ERt} is not needed.
\item $A(W_k)$ is generated by $[T]$ and $[\Psi]$, with $[T]$ central, and the
  Frenkel--Zhu--Li bound on intertwining operators \cite[Thm.~7.4]{ERt}.
\end{enumerate}
\end{proof}

\begin{proposition}\label{p:rank}
Let $n=4k$. Then $\cC$ has exactly $2n+6$ simple objects, all
self-dual. Besides the $n+3$ lattice modules $W_k,X,J,Y,A_a$ there are $m/2-1$ simples
$Q'_i$ in $\cC'$ and $m/2$ simples $Q''_j$ in $\cC''$, with
\[
F(Q'_i)=R_+,\qquad F(Q''_j)=R_-,\qquad \FPdim Q'_i=\FPdim Q''_j=\delta-1 .
\]
They occur, each with multiplicity one, in
\[
X\otimes X=\mathbf 1\oplus X\oplus Y\oplus\bigoplus_{x=1}^{n/2-1}A_{2x}\oplus
\bigoplus_i Q'_i,\qquad
X\otimes A_1=A_1\oplus\bigoplus_{a\ \mathrm{odd}}A_a\oplus\bigoplus_j Q''_j,
\]
where $A_1$ occurs twice in the second decomposition. Since $m/2-1=2k+1$ is odd, $J$ fixes at least one $Q'_i$.
\end{proposition}

\begin{proof}
$\FPdim X=\delta$ and $F(X)=\mathbf 1\oplus R_+$ (proof of Theorem~\ref{t:ng}). The
restriction of a local module $M_a$ has dimension $\FPdim A'=1+\delta$ \cite[Lemma~3.11]{DMNO},
so $F(A_a)=M_{n+a}\oplus M_{n-a}\oplus R_\pm$, with sign $(-1)^a$, by adjunction and
dimensions. Also $F(J)=M_n$ and $F(Y)=M_n\oplus R_+$. Any other simple $Q$ has no
invertible summand in $F(Q)$, by adjunction, since the restrictions of the $M_a$ are
the lattice modules. Hence $F(Q)=b_QR_\pm$ with $b_Q\ge1$, the sign being the
monodromy of $Q$ with $J$ (Theorem~\ref{t:ng}(2)). As in \cite[(7.6)]{ERt},
$\dim\operatorname{Hom}(Q\otimes Q^*,A')=b_Q^2$, so $N_{XQ}^{\,Q}=b_Q^2-1$, and the bound
$N_{XQ}^{\,Q}\le2$ of Lemma~\ref{l:bimod}
gives $b_Q=1$.

$J$ is a boson and $A_1\in\cC''$, so monodromy with $J$ is a faithful $\Z_2$-grading
and $\FPdim\cC'=\FPdim\cC''=n(1+\delta)^2$. In $\cC'$ the known simples are $W_k,J$ (dimension
$1$), $X,Y$ ($\delta$) and $A_{2x}$, $1\le x\le n/2-1$ ($1+\delta$). Using
$(\delta-1)^2=n\delta$ and $\delta+\delta^{-1}=n+2$,
\[
\sum_{Q\in\cC'}(\delta-1)^2=n(1+\delta)^2-2-2\delta^2-(\tfrac n2-1)(1+\delta)^2
=(\tfrac n2+1)\,n\delta ,
\]
so there are $n/2+1=m/2-1$ such $Q$. In $\cC''$ the known simples are the $n/2$ modules
$A_a$, $a$ odd, and the same computation gives $(n(1+\delta)^2-\tfrac n2(1+\delta)^2)/(n\delta)
=n/2+2=m/2$. The decompositions follow from $X\otimes A'=U F(X)$ and
$A_1\otimes A'=UF(A_1)$, with $U$ the restriction, $U(R_+)=X\oplus Y\oplus\bigoplus_x
A_{2x}\oplus\bigoplus_iQ'_i$ and $U(R_-)=\bigoplus_{a\ \mathrm{odd}}A_a\oplus\bigoplus_jQ''_j$,
by adjunction. Self-duality holds as in \cite[\S7.4]{ERt}. Indeed $A(W_k)$ is generated by $[T]$ and
$[\Psi]$, and $\Psi$ has even weight $2n$, so a simple module and its contragredient have the
same top character. Finally $J$ permutes the $Q'_i$ with $J^2=\mathbf 1$, and their number
is odd.
\end{proof}

At the level of modular data ($k\le6$) the $Q'_i$ are the $B_b$ with $b$ even, the $Q''_j$
those with $b$ odd, and $J$ fixes exactly $B_{m/2}$.

The characters of the $Q$'s and the modular data follow. For odd $n$, \cite[\S8]{ERt}
recovers the block of $S$ on the $Q$'s from a commutative two-valued group $H/\{\pm1\}$
with $|H|=m$ odd, which is not available here ($m=4(k+1)$). We instead determine the
characters first, from the positivity lemma \cite[Lemma~9.1]{ERt} and the momentum
chains of \cite[Lemma~5.4]{ERt}. We first show that the chain can be determined
from any constituent of a simple module.

\Needspace{7\baselineskip}
\begin{blockchainlemma}\hypertarget{vir-block-chain}{}
Put $h(p)=(p^2-(t-1)^2)/(4t)$. Let $Q$ be a simple ordinary $W_k$-module with a
Virasoro constituent of lowest weight $h(r(t+1))$ for $r\in\Q\setminus\Z$. As a
Virasoro module, $Q$ is a direct sum of irreducible Verma modules with lowest
weights $h((r+2a)(t+1))$, $a\in\Z$.
\end{blockchainlemma}

\begin{proof}
At irrational $t$, Feigin--Fuchs linkage pairs the reducible Verma weight
$h(ut-v)$, for $u,v\in\Z_{>0}$, with its singular-vector weight $h(ut+v)$.
All other blocks are singletons \cite[\S4.1 and proof of Lemma~5.4]{ERt}.
For $s=r+2a$, neither sign of $s(t+1)$
has integral Kac labels, by coefficient comparison in $1,t$. Thus each block
of weight $h(s(t+1))$ is a singleton whose Verma module is irreducible.

The modes of $W_k$ preserve integral weight cosets, so simplicity puts the
weights of $Q$ in one such coset. Since $Q$ is ordinary, these weights are
bounded below and their spaces are finite-dimensional. The functorial exact
block projectors on finitely generated Virasoro submodules agree under
inclusion and thus extend to $Q$ \cite[Lemma~4.2]{ERt}. Each block component
has finite length. Indeed, a nonzero subquotient has a lowest-weight
vector, whose cyclic module has a simple quotient. This weight must be one of
the at most two simple lowest weights of that block. The sum of the dimensions
at those weights therefore bounds the length. In a singleton block with
irreducible Verma module, a basis of the lowest-weight space generates a direct
sum of copies of that Verma module. The quotient has zero lowest-weight space
at the only permitted weight, so it vanishes. Write $Q[r]$ for the sum of the
blocks of weights $h((r+2a)(t+1))$. It is nonzero by exactness of the projectors.

Let $S$ be a simple Virasoro summand of $Q[r]$ with momentum $s(t+1)$.
Restrict the module vertex operator to the Virasoro module generated by
$\Psi$ and to $S$, and project to a Virasoro block $B$. If the projected
intertwiner is nonzero, its coefficient span is a nonzero Virasoro submodule
of $B$ by the Virasoro commutator formula. It has a simple quotient by finite
length, and the intertwiner to that quotient is nonzero because its
coefficients span the quotient. The level-nine null-vector condition
\cite[(5.23)]{ERt} now gives an output momentum, up to sign, of the form
\[
 s(t+1)+2it-2j,\qquad i,j\in\{-1,0,1\}.
\]
The weights of $Q$ are rational since $h(r(t+1))=(mr^2-n)/4$. For rational
$u,v$, reducing $t^{-1}=n+2-t$ shows that $h(ut-v)$ is rational exactly when
$u^2=v^2$. For the output momentum this gives
\[
 (s+2i)^2-(s-2j)^2=4(i+j)(s+i-j)=0 .
\]
Since $s\notin\Z$, we have $i=-j$. The output lies in the singleton block of
weight $h((s+2i)(t+1))$, so the $B$-component lies in $Q[r]$. Thus $Q[r]$ is
stable under the modes of $\Psi$ and $T$. These fields strongly generate
$W_k$, so $Q[r]=Q$ by simplicity.
\end{proof}

\Needspace{7\baselineskip}
\begin{theorem}\label{t:class}
Let $n=4k$. Then:
\begin{enumerate}
\item The simple $W_k$-modules are $W_k,X,J,Y$, $A_a$ ($1\le a<n$) and $B_b$ ($1\le b<m$),
  with characters
  \[
  \chi_{W_k}=\tfrac12(\Lambda_{n,n}-\Lambda_{m,m}),\ \chi_X=\tfrac12(\Lambda_{n,n}+\Lambda_{m,m}),\
  \chi_J=\tfrac12(\Lambda_{0,n}-\Lambda_{0,m}),\ \chi_Y=\tfrac12(\Lambda_{0,n}+\Lambda_{0,m}),
  \]
  $\operatorname{ch}A_a=\Lambda_{a,n}$, $\operatorname{ch}B_b=\Lambda_{b,m}$. All are
  self-dual with one-dimensional top, and $A(W_k)\cong\mathbb C^{2n+6}$.
\item $B_b\in\cC'$ exactly when $b$ is even, so $\{Q'_i\}=\{B_b:b\text{ even}\}$ and
  $\{Q''_j\}=\{B_b:b\text{ odd}\}$.
\item The modular data of $\cC$ is the theta modular data of \S\ref{s:md}. The
  categorical $S$ is the transformation matrix of these characters under
  $\tau\mapsto-1/\tau$, up to the normalization of \cite[(8.22)]{ERt}, and
  $\theta_M=e^{2\pi ih_M}$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{p:zhu}, $W_k$ is strongly rational, so $\cC$ is modular and the
character $S$-matrix $S$ is the categorical one up to a common scalar \cite{Hu08}.
Proposition~\ref{p:rank} lists the simples as the $n+3$ lattice modules and the $Q$'s.

(a) As in \cite[Cor.~7.5]{ERt}, every simple is self-dual, since its top character for
$[T],[\Psi]$ is preserved by contragredience ($\Psi$ has even weight). The characters are
linearly independent. Lowest weights are distinct except for $W_k,X$
(Proposition~\ref{p:zhu}), and $\chi_X-\chi_{W_k}=\Lambda_{m,m}$ starts at weight $1$, which is
not a lowest weight. So $S$ is real, symmetric, $S^2=1$. The dimension lemma
\cite[Lemma~6.3]{ERt} applies. Indeed $W_k$ is strongly rational. $Y$ is the unique simple module of
least lowest weight $-k$ (Proposition~\ref{p:zhu}), with one-dimensional lowest space as
$A(W_k)$ is commutative. $\chi_{W_k}=\tfrac12(\Lambda_{n,n}-\Lambda_{m,m})$ gives
$\lim_{\epsilon\downarrow0}e^{-\pi/12\epsilon}\chi_{W_k}(i\epsilon)=\tfrac12\big((2n)^{-1/2}-(2m)^{-1/2}\big)>0$,
where $c-24h_Y=1$. Hence $\operatorname{FPdim}M=S_{MY}/S_{0Y}$ for every simple $M$, and
$S_{0Y}>0$.

(b) The lattice branching matrix $B$ satisfies $BS=S^UB$, with $S^U$ the Fourier
matrix of $\Z_{2n}$, so $B^TB$ commutes with $S$ \cite[Thms.~4.1, 4.5]{KO02}, \cite[(8.3)]{ERt}. This gives
$S_{XX}=S_{00}$, $S_{XA_a}=S_{0A_a}$ and $S_{XQ}=-S_{0Q}$ for every $Q$. Since $J$ is a
simple current with $J\otimes X=Y$ and $X\in\cC'$, $S_{JM}=\varepsilon_MS_{0M}$ and
$S_{YM}=\varepsilon_MS_{XM}$, where $\varepsilon_M=\pm1$ is the monodromy of $M$ with $J$.
Hence $\operatorname{FPdim}X=S_{XY}/S_{0Y}=S_{00}/S_{0X}$. Write $d_M=S_{0M}/S_{00}$ for
the categorical dimension of a simple object $M$, as distinct from its Frobenius--Perron
dimension. Then $d_X=1/\operatorname{FPdim}X=\delta^{-1}$, that is $d_X=\delta_-+1>0$ with
$\delta_\pm=\tfrac12(n\pm\sqrt{nm})$, and $S_{00}>0$.

(c) Categorical dimensions. The free-module functor is pivotal \cite{KO02}, so
$d(Q')=d(R_+)=d_X-1=\delta_-$. In $\mathcal N$, $R_-\otimes R_-\in\mathcal N_+$ contains
each $M_{2x}$ once by Frobenius reciprocity, and $n R_+$ by dimensions. The $M_{2x}$ have
dimension $1$ (cf.\ \cite[\S4.8]{ERt}). So $d(R_-)^2=n+n\delta_-=\delta_-^2$, and
$d(Q'')=\pm\delta_-$, the same sign for all $Q''$. Since $|S_{00}|^{-2}=\dim\cC
=2n(d_X+1)^2$, one gets $|S_{0Q}|=|\delta_-|\,S_{00}=(2m)^{-1/2}$.

(d) Apply $S$ to $\Lambda_{m,m}=\chi_X-\chi_{W_k}$ and $\Lambda_{0,m}=\chi_Y-\chi_J$, using
\[
\Lambda_{a,m}(-1/\tau)=(2m)^{-1/2}\textstyle\sum_{b\bmod 2m}e^{-\pi iab/m}\Lambda_{b,m}(\tau).
\]
By
(b), the contributions of $W_k,X,J,Y$ are, in both cases,
\[
(S_{00}-S_{0X})(\Lambda_{m,m}+\Lambda_{0,m}),\qquad S_{00}-S_{0X}=-\delta_-S_{00}=(2m)^{-1/2},
\]
which equal the endpoint terms $b=0,m$ of the theta sums, and the $A_a$ contribute zero.
What remains is
\[
\sum_Q c_Q\,\chi_Q=\sqrt{2/m}\sum_{b=1}^{m-1}(-1)^b\Lambda_{b,m},\qquad
\sum_Q \varepsilon_Qc_Q\,\chi_Q=\sqrt{2/m}\sum_{b=1}^{m-1}\Lambda_{b,m},\qquad c_Q=-2S_{0Q}.
\]
Adding and subtracting,
\[
\sum_{Q\in\cC'}\pm\chi_Q=\sum_{b\ \mathrm{even}}\Lambda_{b,m},\qquad
\sum_{Q\in\cC''}\pm\chi_Q=\sum_{b\ \mathrm{odd}}\Lambda_{b,m},
\]
with one sign in each sector by (c). By \cite[Lemma~9.1]{ERt}, the coefficient of
$q^{h+n/4}$ in $\eta\chi_Q$ is a non-negative integer when $h<0$. The leading terms of
$\Lambda_{2,m}$ and $\Lambda_{1,m}$ have $h=b^2/4m-n/4<0$ and coefficient $1$. So both signs are $+$.

(e) We first show that every one of the $m-1$ nonendpoint $m$-chains is
represented. Put $h_b=b^2/4m-n/4$, $1\le b<m$. For $b\le m-3$ these weights are
negative; the remaining two are $h_{m-2}=1/m$ and
$h_{m-1}=\tfrac12+1/4m$. They lie outside the exceptional congruence classes
$0,-n/4$ modulo $\Z$. Thus \cite[Lemma~9.1]{ERt} makes the coefficient at
$q^{h_b+n/4}$ in every $\eta\chi_Q$ a nonnegative integer. The character identities
in (d) say that their sum, in the sector of parity $b$, is exactly $1$.
Consequently some $Q$ contains the Virasoro constituent of lowest weight $h_b$.

Here $h_b=h((b/m)(t+1))$ with $0<b/m<1$. The
\hyperlink{vir-block-chain}{Virasoro block-chain lemma} shows that $Q$ is
supported on the chain of weights $h((b/m+2a)(t+1))$, $a\in\Z$. The chains for
distinct $b$ are disjoint. Equality of weights would give
$b/m+2a=\pm(b'/m+2a')$. The plus sign forces $b=b'$ because
$|b/m-b'/m|<1$. The minus sign is impossible because $0<(b+b')/m<2$.

There are $m/2-1$ even chains and $m/2$ odd chains, exactly the numbers of unknown
simples in the two sectors given by Proposition~\ref{p:rank}. Each chain must
therefore occur in exactly one $Q$, and every $Q$ occurs this way. Multiplying
(d) by $\eta$ and comparing the disjoint chain supports now gives
$\chi_Q=\Lambda_{b,m}$. This proves (1) and (2), including the allocation of all
unknown simples to the $m$-grid. The Zhu statement follows as in
\cite[\S9.5]{ERt}.

(f) The $2n+6$ characters are those of \S\ref{s:md}. Their transformation under $S$ and
$T$ is the theta modular data, and \cite{Hu08} identifies it with the categorical data,
proving (3).
\end{proof}

\begin{corollary}\label{c:Jact}
For every $k$, $J\otimes A_a\cong A_{n-a}$ and $J\otimes B_b\cong B_{m-b}$. Hence the
$J$-fixed simples are exactly $A_{n/2}$ and $B_{m/2}$, and Proposition~\ref{p:even} holds
for every $k$.
\end{corollary}

\begin{proof}
$F(J)=M_n$ and $F$ is a tensor functor, so $F(J\otimes A_a)=M_n\otimes(M_{n+a}\oplus
M_{n-a}\oplus R_\pm)$ contains $M_{2n+a}=M_a$. By adjunction the simple module
$J\otimes A_a$ occurs in the restriction of $M_a$, which is $A_{n-a}$, so
$J\otimes A_a\cong A_{n-a}$. For $B_b$, the fusion
with the simple current $J$ is determined by the row of $S$, namely $S_{J\otimes N,M}=
\varepsilon_MS_{N,M}$. By Theorem~\ref{t:class}, $S_{B_b,M}$ is a multiple of
$\cos(\pi bb'/m)$ for $M=B_{b'}$, and $(-1)^{b'}\cos(\pi bb'/m)=\cos(\pi(m-b)b'/m)$, with
$\varepsilon_{B_{b'}}=(-1)^{b'}$. On the columns $W_k,X,J,Y$, where $\varepsilon_M=1$,
$S_{B_b,M}$ depends on $b$ only through $(-1)^b=(-1)^{m-b}$, as $m$ is even. On the columns
$A_a$ it vanishes. So the rows of $J\otimes B_b$ and $B_{m-b}$ agree, and $J\otimes B_b\cong B_{m-b}$. The remaining
statements of Proposition~\ref{p:even} are properties of the theta modular data, which
is the modular data of $\cC$ for every $k$.
\end{proof}

\subsection{The simple current extension \texorpdfstring{$\widehat W_k$}{W(2,3k)}}\label{s:w3k}
We now turn to Flohr's algebra $\cW(2,3k)$ itself, realised as
$\widehat W_k=W_k\oplus J$. Since $J$ is a simple current of order two with trivial
twist, the modules of $\widehat W_k$ are obtained from those of $W_k$ by a standard
procedure. One keeps the $W_k$-modules that have trivial monodromy with $J$, and groups
them into orbits under tensoring with $J$. An orbit of two modules gives one simple
$\widehat W_k$-module. A module fixed by $J$ gives two, and these two have the same
character. This recovers Flohr's list of $2k+5$ representations with his characters,
and so proves that his list is complete. What it does not give is the modular
$S$-matrix on the four modules that come from the two fixed points, because characters
cannot distinguish the two members of each pair. Theorem~\ref{t:fixed} determines this
$4\times4$ block. We begin with Flohr's list.

Table~\ref{tab:flohr-modules} lists Flohr's lowest-weight representations
\cite[Table~4.1]{Fl93}. The Frobenius--Perron dimensions are read from the row of $M$.
\par
\begin{table}[!ht]
\centering\small
\caption{Flohr's lowest-weight modules for $\widehat W_k$.}\label{tab:flohr-modules}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llll@{}}

\toprule
\textbf{Module} & \textbf{Character} & \textbf{Lowest weight} & $\boldsymbol{\FPdim}$\\[3pt]
\midrule
$\mathbf 1$ & $\tfrac12(\Lambda_{0,k}-\Lambda_{0,k+1})$ & $0$ & $1$\\[3pt]
$M$ & $\tfrac12(\Lambda_{0,k}+\Lambda_{0,k+1})$ & $-k$ & $\delta$\\[3pt]
$a_j$, $1\le j\le k-1$ & $\Lambda_{j,k}$ & $\frac{j^2}{4k}-k$ & $\delta+1$\\[3pt]
$a_k^\pm$ & $\tfrac12\Lambda_{k,k}$ & $\frac{k}{4}-k$ & $(\delta+1)/2$\\[3pt]
$b_j$, $1\le j\le k$ & $\Lambda_{j,k+1}$ & $\frac{j^2}{4(k+1)}-k$ & $\delta-1$\\[3pt]
$b_{k+1}^\pm$ & $\tfrac12\Lambda_{k+1,k+1}$ & $\frac{k+1}{4}-k$ & $(\delta-1)/2$\\[3pt]
\bottomrule
\end{tabular}
\end{table}
\par

He gives an $S$-matrix \cite[App.~A]{Fl93}, with constants fixed in
\cite[(B.2b)]{Fl93}, and the diagonal $T$-matrix \cite[(A.3)]{Fl93}.

By Proposition~\ref{p:zhu} and Theorem~\ref{t:class}, $\widehat W_k=W_k\oplus J$ is the
extension of $W_k$ by a boson of order two, and its module category
is the category of local modules over $\mathbf 1\oplus J$ in $\cC$ \cite{HKL,CKM}. These
are supported on $\cC'$. Each free $J$-orbit gives one simple module and each fixed
point gives two. By Corollary~\ref{c:Jact} and Proposition~\ref{p:even}(2), this produces $2k+5$ simple modules. The free orbits
$\{W_k,J\}$, $\{X,Y\}$ give $\mathbf 1$
and $M$, the orbits of $A_a$ and $B_b$ in $\cC'$ give $a_j$ and $b_j$, and the fixed
points $A_{n/2}$, $B_{m/2}$ give $a_k^\pm$ and $b_{k+1}^\pm$. Each of these has underlying
$W_k$-module $A_{n/2}$ or $B_{m/2}$, with character
$\Lambda_{n/2,n}=\tfrac12\Lambda_{k,k}$, resp.\ $\Lambda_{m/2,m}=\tfrac12\Lambda_{k+1,k+1}$.
So Flohr's list is the complete list of simple $\widehat W_k$-modules, with his
characters.

The characters do not separate $x^+$ from $x^-$ for $x\in\{a_k,b_{k+1}\}$, so they
determine only the sums $S_{M,y^+}+S_{M,y^-}$. Let $S,T$ be the modular matrices of
$\widehat W_k$ in the sense of \cite{Hu08}. That is, $S$ is symmetric, acts on the characters,
$T=\operatorname{diag}e(h_M-c/24)$, $S^2=C$ is the permutation matrix of
contragredience, and $(ST)^3=S^2$.

\begin{theorem}\label{t:fixed}
Label the fixed-point modules suitably. Then
for $x,y\in\{a_k,b_{k+1}\}$ and $\varepsilon,\varepsilon'\in\{\pm\}$,
\[
S_{x^\varepsilon,y^{\varepsilon'}}=\tfrac12\big(S_{x^+,y^+}+S_{x^+,y^-}\big)
+\tfrac12\varepsilon\varepsilon' A_{xy},\qquad
A=\frac{i^k}{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix},
\]
the first term being given by the characters, and $S_{x^+,N}=S_{x^-,N}$ for every other
simple $N$. For odd $k$ contragredience exchanges $x^+$ and $x^-$. For even $k$ all
simple modules are self-contragredient. In particular the modular data of
$\operatorname{Rep}\widehat W_k$ is that of \cite[App.~A]{Fl93} with the constants of
\cite[(B.2b)]{Fl93}.
\end{theorem}

\begin{proof}
Let $\sigma$ be the involution of $\widehat W_k$ that is $1$ on $W_k$ and $-1$ on $J$.
Pulling back modules along $\sigma$ is a ribbon autoequivalence of
$\operatorname{Rep}\widehat W_k$, so it preserves $S$ and $T$. It fixes every simple
module with underlying $W_k$-module $y\oplus Jy$, $y\ne Jy$, and exchanges $x^+$ and
$x^-$. The pullback of $x^+$ again has underlying $W_k$-module $x$, and an isomorphism
with $x^+$ would be a scalar on the simple $W_k$-module $x$ anticommuting with the action
of $J$, which is nonzero. Hence $S_{x^-,y^-}=S_{x^+,y^+}$, $S_{x^-,y^+}=S_{x^+,y^-}$ and
$S_{x^+,N}=S_{x^-,N}$ for $N$ fixed by $\sigma$. This gives the stated form with
$A_{xy}=S_{x^+,y^+}-S_{x^+,y^-}$, a symmetric $2\times2$ matrix.

On the span of $e_{x^+}-e_{x^-}$, $x\in\{a_k,b_{k+1}\}$, $S$ acts by $A$, $T$ by
$T_f=\tau\operatorname{diag}(1,i)$ with $\tau=e(k/4-1/24)$ (the lowest weights are
$k/4-k$ and $(k+1)/4-k$), and $C$, which commutes with $\sigma$, by
$\operatorname{diag}(c_a,c_b)$, $c_x=\pm1$. So $A^2=\operatorname{diag}(c_a,c_b)$ and
$(AT_f)^3=A^2$. Write $A=\left(\begin{smallmatrix}p&q\\q&r\end{smallmatrix}\right)$.
If $q=0$ then $(p\tau)^3=p^2$ gives $p=\tau^{-3}=e(1/8-3k/4)$, whose square is
$\pm i$, not $c_a$. So $q\neq0$, hence $r=-p$ and $c_a=c_b=:c$. Put
$B=\left(\begin{smallmatrix}p&iq\\q&-ip\end{smallmatrix}\right)$, so $AT_f=\tau B$,
$\operatorname{tr}B=(1-i)p$ and $\det B=-ic$. Since $B$ is not scalar and $B^3$ is,
Cayley--Hamilton gives $(\operatorname{tr}B)^2=\det B$, that is $p^2=c/2$, and then
$B^3=-\operatorname{tr}B\det B$. The equation $\tau^3B^3=c$ becomes
$p=\big((1+i)\tau^3\big)^{-1}=e(-3k/4)/\sqrt2=i^k/\sqrt2$. Therefore $c=2p^2=(-1)^k$ and
$q=\pm i^k/\sqrt2$. The sign of $q$ changes when $b_{k+1}^+$ and $b_{k+1}^-$ are
relabelled. The statement on contragredience is $c=(-1)^k$.
\end{proof}

Integrality of the fusion coefficients does not fix $A$. Replacing $A$ by $-A$ also
gives non-negative integer Verlinde coefficients, and it is $(ST)^3=S^2$ that excludes
it. The script \path{fixed_block.py} solves the two relations symbolically for
$k\le6$ and checks for $k\le12$ that the resulting $S$ is symmetric and unitary, with
$S^2=C$, $(ST)^3=S^2$, non-negative integer fusion coefficients, and equal to Flohr's
matrix.

\section{Representation theory through the doubles}\label{s:double}

This section identifies the doubles of the fusion categories $\mathcal N$, $\mathcal N_+$
and $\cD=(\operatorname{Rep}\widehat W_k)_A$ in terms of $\operatorname{Rep}W_k$ and
$\operatorname{Rep}\widehat W_k$ (Theorem~\ref{t:double}). It gives the modular data of the
double of the near-group category in closed form (Proposition~\ref{p:zmd}). It also shows
that for every square $k=\nu^2$, $\operatorname{Rep}\widehat W_k$ times an inverse semion is
the double of a twisted category of Haagerup--Izumi type for $\Z_{2\nu}$
(Theorem~\ref{t:square}).

The reason for passing to doubles is the following. The categories
$\operatorname{Rep}W_k$ and $\operatorname{Rep}\widehat W_k$ are not doubles of fusion
categories, but they are close to doubles, and the precise relation explains their
modular data. The mechanism is general. If $\mathsf B$ is a connected \'etale algebra in
a modular category $\mathcal B$, then the double of the category of
$\mathsf B$-modules is the product of $\mathcal B$ with the reverse of the category of
local $\mathsf B$-modules. For $A'=\mathbf 1\oplus X$ in $\operatorname{Rep}W_k$ the local
modules are the lattice modules, which form a pointed category $\mathcal P$. So
$Z(\mathcal N)$ is the product of $\operatorname{Rep}W_k$ with a pointed category, and
$Z(\mathcal N_+)$ is obtained from it by the description of the centre of the trivial
component of a graded category. The same argument for $A=\mathbf 1\oplus M$ in
$\operatorname{Rep}\widehat W_k$ gives the double of $\cD$. Read in the other direction,
these equivalences express $\operatorname{Rep}W_k$ and $\operatorname{Rep}\widehat W_k$ as
centralisers of pointed subcategories in doubles. Theorem~\ref{t:double} collects these
statements, and Proposition~\ref{p:zmd} turns the description of $Z(\mathcal N_+)$ into
closed formulas for $S$ and $T$.

Write $\mathcal P=\operatorname{Rep}U$ for the local $A'$-modules, that is, the
lattice modules $M_s$, $s\in\Z_{2n}$, with twist $e(s^2/4n-s/2)$ and dimension
$(-1)^s$ \cite[\S4.8]{ERt} (the computation there does not use the parity of $n$).
Let $L=\Z\beta$, $(\beta,\beta)=2k$, and $V_L=\widehat W_k\oplus M$ as in
Corollary~\ref{c:M}, with $A=\mathbf 1\oplus M$ and $\cD=(\operatorname{Rep}\widehat W_k)_A$.

\begin{theorem}\label{t:double}
Let $n=4k$.
\begin{enumerate}
\item $Z(\mathcal N)\simeq\cC\boxtimes\mathcal P^{\rm rev}$.
\item The object $b=J\boxtimes M_n$ generates the Tannakian subcategory
  $\mathcal E\simeq\operatorname{Rep}\Z_2$ of $Z(\mathcal N)$ attached to the grading
  $\mathcal N=\mathcal N_+\oplus\mathcal N_-$, and
  \[
  Z(\mathcal N_+)\simeq(\mathcal E')_{\Z_2},\qquad
  \mathcal E'=\cC'\boxtimes\mathcal P_{\rm even}\ \oplus\ \cC''\boxtimes\mathcal P_{\rm odd},
  \]
  where the de-equivariantisation is by $b$, whose action on the simple
  objects is free. The rank of $Z(\mathcal N_+)$ is $n(n+3)$.
\item $A$ is connected \'etale in $\operatorname{Rep}\widehat W_k$, and
  $\cD\simeq(\mathcal N_+)_{\Z_2}$ is the de-equivariantisation of the near-group
  category $\mathcal N_+$ by its order-two subgroup $\langle M_n\rangle$. It is a fusion
  category of rank $2k+2$ with invertibles $\Z_{2k}$ and two simples of dimension
  $\tfrac12\FPdim R$.
\item $Z(\cD)\simeq\operatorname{Rep}\widehat W_k\boxtimes\mathcal C(\Z_{2k},q)^{\rm rev}$,
  $q(\lambda)=\lambda^2/4k$. Thus $\operatorname{Rep}\widehat W_k$ is the centraliser of a
  pointed subcategory $\mathcal C(\Z_{2k},q)^{\rm rev}$ in the double of $\cD$.
\item If $k$ is odd, $\mathcal C(\Z_{2k},q)\simeq\mathcal C(\Z_2,\tfrac k4)\boxtimes
  \mathcal C(\Z_k,\mu^2/k)$, the first factor a semion category, so
  $Z(\cD)\simeq\operatorname{Rep}\widehat W_k\boxtimes\mathcal C(\Z_2,\tfrac k4)^{\rm rev}
  \boxtimes\mathcal C(\Z_k,\mu^2/k)^{\rm rev}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $A'$ is connected \'etale in the modular category $\cC$ (Theorem~\ref{t:ng}), and
$\cC^{\rm loc}_{A'}=\mathcal P$. Apply \cite[Cor.~3.30]{DMNO}.

(2) Under (1), $x\boxtimes P$ corresponds to $F(x)\otimes_{A'}P$ with its half-braiding.
For $b$ this is $M_n\otimes M_n=\mathbf 1$, with half-braiding on $N\in\mathcal N_\pm$
equal to the monodromy of $J$ with the underlying object, that is $\pm1$
(Theorem~\ref{t:ng}(2)). So $b$ is the grading character. It is a boson, since
$\theta_J=1$, $\theta_{M_n}=e(n/4-n/2)=1$, and $b\otimes b=\mathbf 1$. By
\cite{GNN}, $Z(\mathcal N_+)\simeq(\mathcal E')_{\Z_2}$. The monodromy of $x\boxtimes M_s$
with $b$ is $\varepsilon_x(-1)^s$, which gives $\mathcal E'$. Since $b\otimes(x\boxtimes
M_s)=Jx\boxtimes M_{s+n}$ and $s+n\ne s$, the action is free, and
$\operatorname{rank}\mathcal E'=(n+4)n+(n+2)n$ (Theorem~\ref{t:class}).

(3) $V_L$ is a simple vertex operator algebra extending $W_k$ (Proposition~\ref{p:lattice}),
so $\tilde A=W_k\oplus X\oplus J\oplus Y$ is a simple commutative algebra in $\cC$, and
$A$ is one in $\operatorname{Rep}\widehat W_k$. Both are connected \'etale by
\cite[Thm.~2.26]{CMSY} and \cite[Thm.~6.10]{KZ}, as in \cite[Lemma~6.1]{ERt}. The underlying
objects of $\tilde A$ lie in $\cC'$, in which $J$ is transparent. Condensation in stages
\cite[Prop.~3.16]{DMNO} in $\cC'$ gives
\[
(\cC')_{\tilde A}\simeq\big((\cC')_{\mathbf 1\oplus J}\big)_{A}\simeq
(\operatorname{Rep}\widehat W_k)_A=\cD ,
\]
since every $(\mathbf 1\oplus J)$-module in $\cC'$ is local, and
\[
(\cC')_{\tilde A}\simeq\big((\cC')_{A'}\big)_{\mathbf 1\oplus M_n}=(\mathcal N_+)_{\mathbf 1\oplus M_n},
\]
since $F(J)=M_n$. The second is the de-equivariantisation by $\langle M_n\rangle$. Its
invertibles are $\Z_n/\langle n/2\rangle\cong\Z_{2k}$. $R$ is fixed by $M_n$ and, as
$H^2(\Z_2,\mathbb C^\times)=0$, splits into two simples.

(4) $\operatorname{Rep}\widehat W_k$ is modular (Proposition~\ref{p:zhu}) and its local
$A$-modules are $\operatorname{Rep}V_L$. For $\omega=\frac1{4k}\beta(-1)^2+\beta(-2)$ the
module $V_{L+\lambda\beta/2k}$ has twist $e(\lambda^2/4k-\lambda)=e(\lambda^2/4k)$ and
the lattice braiding, so $\operatorname{Rep}V_L\simeq\mathcal C(\Z_{2k},q)$. The deformation
by $\lambda D^2e^{2\beta}$ does not change this. It changes neither the vertex operators
nor $L_{-1}$ nor $L_0$ \cite[\S4.1]{ERt}. The spaces of intertwining operators among the
lattice modules, which are defined by the vertex operators, $L_{-1}$ and $L_0$, are
therefore unchanged, and so are the associativity and braiding isomorphisms obtained from
their products and analytic continuation. The twist $e^{2\pi iL_0}$ is unchanged because
$L_0$ is. Apply
\cite[Cor.~3.30]{DMNO}.

(5) For odd $k$, $\Z_{2k}=\langle k\rangle\times\langle2\rangle$. The two subgroups are
orthogonal for the bicharacter $e(\lambda\lambda'/2k)$, $q(k)=k/4$ and $q(2\mu)=\mu^2/k$.
\end{proof}

Since the modular data of $\cC$ is the theta modular data (Theorem~\ref{t:class}), (2)
gives the modular data of $Z(\mathcal N_+)$ in closed form. Put $u=(2n)^{-1/2}$,
$v=(2m)^{-1/2}$, $e(x)=e^{2\pi ix}$, and label the simples of $Z(\mathcal N_+)$ by the
classes $[x,s]$ of (2). Choose representatives
\[
\begin{aligned}
 a_g&=[W_k,2g],& b_g&=[X,2g] &&(g\in\Z_n),\\
 c_{a,s}&=[A_a,s]&&(s\equiv a\bmod2),\\
 d_{b,s}&=[B_b,s]&&(s\equiv b\bmod2).
\end{aligned}
\]
with $[A_a,s]=[A_{n-a},s+n]$ and $[B_b,s]=[B_{m-b},s+n]$. The classes of $J$ and $Y$
are $a_{g+n/2}$ and $b_{g+n/2}$. Their numbers are $n$, $n$, $n(n-1)/2$, $n(n+3)/2$ and
their Frobenius--Perron dimensions $1$, $\delta$, $\delta+1$, $\delta-1$.

\begin{proposition}\label{p:zmd}
The modular data of $Z(\mathcal N_+)$, $n=4k$, is
\[
\theta_{[x,s]}=e\!\left(h_x-\tfrac{s^2}{4n}+\tfrac s2\right),\qquad
S_{[x,s],[y,t]}=2u\,S^{\theta}_{xy}\,(-1)^{s+t}e\!\left(\tfrac{st}{2n}\right),
\]
up to the normalization of $S$, where $S^\theta$ is the theta matrix of \S\ref{s:md}.
Explicitly, the nonzero blocks are
\begin{align*}
S_{a_g,a_{g'}}&=S_{b_g,b_{g'}}=u(u+v)\,e(2gg'/n),& S_{a_g,b_{g'}}&=u(u-v)\,e(2gg'/n),\\
S_{a_g,c_{a,s}}&=S_{b_g,c_{a,s}}=2u^2e(gs/n),& S_{a_g,d_{b,s}}&=-S_{b_g,d_{b,s}}=-2uv\,e(gs/n),\\
S_{c_{a,s},c_{a',s'}}&=4u^2\cos\tfrac{\pi aa'}n\,(-1)^{s+s'}e\!\left(\tfrac{ss'}{2n}\right),&
S_{d_{b,s},d_{b',s'}}&=4uv\cos\tfrac{\pi bb'}m\,(-1)^{s+s'}e\!\left(\tfrac{ss'}{2n}\right),
\end{align*}
and $S_{c,d}=0$. These satisfy $S=S^t$, $SS^*=1$, $S^2=C$ and $(ST)^3=S^2$, with
non-negative integral Verlinde coefficients, since they are the modular data of the
modular category $Z(\mathcal N_+)$. The script \path{zclosed.py} verifies the last two
independently for $k=1,2,3,5$.
\end{proposition}

\begin{proof}
The entries of $S^\theta$ follow from
$\Lambda_{a,N}(-1/\tau)=(2N)^{-1/2}\sum_{b\bmod2N}e(-ab/2N)\Lambda_{b,N}$. For instance
$S^\theta_{00}=\tfrac12(u+v)$, $S^\theta_{0A_a}=(-1)^au$, $S^\theta_{0B_b}=-(-1)^bv$,
$S^\theta_{A_aA_{a'}}=2u\cos(\pi aa'/n)$, $S^\theta_{B_bB_{b'}}=2v\cos(\pi bb'/m)$,
$S^\theta_{AB}=0$. For $\mathcal P$, $S_{st}=u\,d_sd_t\,e(st/2n)$ with $d_s=(-1)^s$ and
$\theta_s=e(s^2/4n-s/2)$. The factor $\mathcal P^{\rm rev}$ inverts $\theta$, and the
de-equivariantisation by the freely acting boson $b$ multiplies $S$ by $2$ on orbit
representatives \cite{DMNO}.
\end{proof}

\begin{remark}\label{r:pointed}
The pointed part of $\mathcal N_+$ has trivial associator, so $\mathcal N_+$ is untwisted. By
Proposition~\ref{p:zmd}, the invertible objects $M_{2x}$ of $\mathcal N_+$ have central
lifts $a_x$ whose twists are $q(x)=e(-x^2/n)$, $x\in\Z_n$. These lifts form a pointed braided
category $\mathcal C(\Z_n,q)$. Since $q(x)=\beta(x,x)$ for the symmetric bicharacter
$\beta(x,y)=e(-xy/n)$ on $\Z_n$, the category $\mathcal C(\Z_n,q)$ is braided equivalent
to $\operatorname{Vec}_{\Z_n}$ with trivial associator and braiding $\beta$. The
forgetful functor to $\mathcal N_+$ is monoidal and bijective on the invertible
simples, so it identifies the pointed part of $\mathcal N_+$ with
$\operatorname{Vec}_{\Z_n}$ with trivial associator. The same holds after Galois
conjugation.
Central lifts of this form also appear for general near-group categories of
type $G+|G|$ in \cite[Cor.~3.12]{SWY26}. The VOA construction above determines
the quadratic form $q$ explicitly.
\end{remark}

The four types correspond to the types $a_g,b_g,c_{g,h},d_{h,\gamma}$ of the double of
$G+|G|$ in \cite[\S4]{EG14}, with the same dimensions and, for odd $|G|$ there, the same
numbers. The difference is in the $d$-labels. For odd $|G|$ the second index $\gamma$
runs over a metric group of order $|G|+4$ \cite[Conj.~2]{EG14}, whereas here $d_{b,s}$
pairs the theta index $b\in\Z_{2m}/\{\pm1\}$, $0<b<m$, with $s\in\Z_{2n}$ of the same
parity, modulo $(b,s)\sim(m-b,s+n)$. For odd $k$ the nondegenerate pointed subcategory on
$8\Z/2n\Z\cong\Z_k$ splits off, leaving a factor of rank $4(n+3)$.

(4) is the precise sense in which the representation category of Flohr's near-group
family is determined by a near-group double. By (3), $\cD$ is the
$\Z_2$-de-equivariantisation of the near-group category $\Z_{4k}+4k$. Equivalently
$\mathcal N_+\simeq\cD^{\Z_2}$, so $Z(\mathcal N_+)$ is obtained from $Z(\cD)$ by gauging the
dual $\Z_2$-action \cite{GNN}. The $S$-matrix of
$\operatorname{Rep}\widehat W_k$, including its block on the four split fixed-point
modules, is given by Theorem~\ref{t:fixed}.

\subsection{Twisted doubles at square parameters}\label{s:square}

This subsection asks when $\operatorname{Rep}\widehat W_k$ is the double of a fusion
category, after a pointed factor is removed. In the first family this happens exactly
at the square parameters $n=N^2$, and the fusion category is then a twisted
Haagerup--Izumi category for $\Z_N$. The second family behaves in the same way. For
every square $k=\nu^2$, $\operatorname{Rep}\widehat W_k$ times an inverse semion is the
double of a category $\mathcal F_\nu$ with Haagerup--Izumi-type fusion rules for $\Z_{2\nu}$.
It is obtained from $\cD$ by a further de-equivariantisation by a subgroup of order
$\nu$. Section~\ref{s:squaredivisors} gives the construction for every square
divisor of $k$; the present endpoint has Haagerup--Izumi-type fusion rules. Its pointed part has a nontrivial
associator, of exact order $2\nu$, and none of its non-invertible simple objects is
self-dual. Since $N$ is odd in the first family and
$2\nu$ is even here, the two families together cover cyclic groups of both parities.
We first explain why a square is necessary. We then record a statement on duals in
$\cD$ for odd $k$ (Lemma~\ref{l:xdual}), which is not used in the theorem. The theorem
follows. Its part on fusion rules is proved from the description of the Morita duals
in \S\ref{s:morita}, which does not depend on this subsection.

$\operatorname{Rep}\widehat W_k$ is never a Drinfeld centre. By Theorem~\ref{t:double}(4)
its Witt class is that of $\mathcal C(\Z_{2k},q)$, $q(\lambda)=\lambda^2/4k$, and a
Lagrangian subgroup of the cyclic group $\Z_{2k}$ would be generated by $r$ with
$r^2=2k$, but $q(r)=\tfrac12$.

{Multiplying by an inverse semion can remove this obstruction only when $k$ is a square.
The Witt class of $\operatorname{Rep}\widehat W_k\boxtimes\mathcal C(\Z_2,\tfrac14)^{\rm rev}$
is that of the metric group $\Z_{2k}\times\Z_2$ with form
$(\lambda,\varepsilon)\mapsto\lambda^2/4k-\varepsilon^2/4$. A modular category is a
Drinfeld centre exactly when its Witt class is trivial. The class of a pointed modular
category is trivial exactly when its metric group has a Lagrangian subgroup, that is an
isotropic subgroup $L$ with $|L|^2$ equal to the order of the group \cite{DMNO}. Here
the order is $4k$, so $k$ must be a square. Theorem~\ref{t:square} gives the converse.
Thus $\operatorname{Rep}\widehat W_k\boxtimes\mathcal C(\Z_2,\tfrac14)^{\rm rev}$ is a
Drinfeld centre exactly when $k$ is a square.\par}

For odd $k$ the Witt class of $\operatorname{Rep}\widehat W_k$ is
$[\mathcal C(\Z_2,\tfrac k4)][\mathcal C(\Z_k,\mu^2/k)]$ (Theorem~\ref{t:double}(5)), and the
second factor is trivial exactly when $k$ is a square. This is the parallel of the
criterion of \cite[\S6.9]{ERt} for the Haagerup family.

\begin{lemma}\label{l:xdual}
Let $k$ be odd. Then the two non-invertible
simples $x,y$ of $\cD$ (Theorem~\ref{t:double}(3)) satisfy $x^*=y$.
\end{lemma}

\begin{proof}
Let $F\colon\operatorname{Rep}\widehat W_k\to\cD$ be the free-module functor. It is
a tensor functor, with adjunction
\[
 \operatorname{Hom}_\cD(F(N),L)\cong\operatorname{Hom}(N,U(L)).
\]
The invertible $A$-modules are the lattice modules $g_\lambda$, $\lambda\in\Z_{2k}$, of
$V_{\sqrt{2k}\Z}$. The charge-parity automorphism of $V_{\sqrt{2k}\Z}$ fixes $\omega$,
restricts to the involution $\sigma$ of $\widehat W_k$ (the proof of
Theorem~\ref{t:fixed}), and fixes each lattice module up to isomorphism. Since $\sigma$
exchanges $a_k^+$ and $a_k^-$, and $U(g_k)$ has character $\Lambda_{k,k}$, we get
$U(g_k)=a_k^+\oplus a_k^-$. The other $U(g_\lambda)$ do not contain $a_k^\pm$. Hence
$F(a_k^\pm)$ contains $g_k$ once and no other invertible. Comparing dimensions,
\[
 \FPdim a_k^\pm=\tfrac12(\delta+1)=1+\FPdim x,
\]
we get $F(a_k^\pm)=g_k\oplus z^\pm$, where $z^\pm\in\{x,y\}$.

By adjunction $\dim\operatorname{End}F(a_k^+)=1+N_{a_k^+M}^{a_k^+}$ and
$\dim\operatorname{Hom}(F(a_k^+),F(a_k^-))=N_{a_k^-M}^{a_k^+}$. The first is $2$, so
$N_{a_k^+M}^{a_k^+}=1$. By Verlinde's formula and Theorem~\ref{t:fixed},
\[
N_{a_k^+M}^{a_k^+}-N_{a_k^-M}^{a_k^+}
=\sum_{y\in\{a_k,b_{k+1}\}}|A_{a_ky}|^2\,\frac{S_{M,y^+}}{S_{\mathbf 1,y^+}}
=\tfrac12(1-1)=0,
\]
since $S_{M,y^+}/S_{\mathbf 1,y^+}$ is $S_{X,y}/S_{W_k,y}$, which is $1$ on $A_{n/2}$ and
$-1$ on $B_{m/2}$ (proof of Theorem~\ref{t:class}(b)). So
$\dim\operatorname{Hom}(F(a_k^+),F(a_k^-))=1$ and $z^+\ne z^-$. For odd $k$,
$(a_k^+)^*=a_k^-$ (Theorem~\ref{t:fixed}), so $z^-=(z^+)^*$. Hence $x^*=y$.
\end{proof}

The de-equivariantisation, fusion rules and pointed class order in parts
(2)--(3) below also appear in Schopieray--Wang--Yu
\cite[Cor.~3.12, Thm.~5.5, Prop.~5.6]{SWY26}, with $M=2\nu$. Their notation
is $K_0(\mathcal F_\nu)=H_1^{\alpha_\nu}(\Z_{2\nu})$. We give direct proofs
for the categories constructed here, identify the double in terms of Flohr's
algebra, and compute an explicit cocycle for the chosen half-braiding.

\begin{theorem}\label{t:square}
Let $\nu\ge1$ and $k=\nu^2$, $n=4\nu^2$. Let $H\subset\Z_n$ be the subgroup of order $2\nu$
of the invertibles of $\mathcal N_+$, and put $\mathcal F_\nu=(\mathcal N_+)_H$.
\begin{enumerate}
\item $\mathcal F_\nu\simeq\cD_{\Z_\nu}$, and
  $Z(\mathcal F_\nu)\simeq\operatorname{Rep}\widehat W_{\nu^2}\boxtimes\mathcal C(\Z_2,\tfrac14)^{\rm rev}$,
  the second factor a semion category with twist $-i$.
\item $\mathcal F_\nu$ has simple objects $\alpha_g,\alpha_g\rho$, $g\in\Z_{2\nu}$, with
  \[
  \rho\alpha_g=\alpha_{-g}\rho,\qquad \rho^*=\alpha_a\rho,\qquad
  \rho^2=\alpha_a\oplus\bigoplus_{g\in\Z_{2\nu}}\alpha_g\rho,\qquad a=\nu,
  \]
  and $\dim\rho=\nu-\sqrt{\nu^2+1}$, $\FPdim\rho=\nu+\sqrt{\nu^2+1}$.
\item The pointed part of $\mathcal F_\nu$ has associator
  $\Omega(a,b,c)=e\big(\bar c\lfloor(\bar a+\bar b)/2\nu\rfloor/2\nu\big)$, with
  representatives $0\le\bar a<2\nu$. Its class has exact order $2\nu$ in
  $H^3(\Z_{2\nu},\mathbb C^\times)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The central lifts of the invertibles $M_{2x}$ of $\mathcal N_+$ have twist
$e(-x^2/n)$ (Remark~\ref{r:pointed}). On $H=2\nu\Z_n$ this is $e(-j^2)=1$, and the associated
bicharacter $e(-2xy/n)$ is trivial on $H$. So $H$ is Tannakian and
$Z((\mathcal N_+)_H)\simeq(H')_H$ \cite[Thm.~3.20]{DMNO}. $H$ contains the element of order two, the
image of $J$, so by Theorem~\ref{t:double}(3) and condensation in stages
$\mathcal F_\nu\simeq\cD_{\Z_\nu}$. In $Z(\cD)\simeq\operatorname{Rep}\widehat W_k\boxtimes
\mathcal C(\Z_{2k},q)^{\rm rev}$ the subgroup $\Z_\nu=2\nu\Z_{2k}$ has $q(2\nu j)=j^2$, its
centraliser in $\Z_{2k}$ is $\nu\Z_{2k}$, and $\nu\Z_{2k}/2\nu\Z_{2k}\cong\Z_2$ with
$q(\nu)=\tfrac14$. Hence $Z(\mathcal F_\nu)\simeq\operatorname{Rep}\widehat W_k\boxtimes
\mathcal C(\Z_2,\tfrac14)^{\rm rev}$.
Nothing in this argument depends on the parity of $\nu$.

(2) We use the Morita duals of \S\ref{s:morita}. Neither Theorem~\ref{t:dual} nor
Proposition~\ref{p:neutral} uses the present theorem, apart from the definition of
$\mathcal F_\nu$, so there is no circularity. By Lemma~\ref{l:hyp}(1), $\mathcal N_+$
satisfies (H1)--(H3). Take $h=2\nu$. Then $h'=n/h=2\nu$, $s=\gcd(h,h')=2\nu$, $r=n/s^2=1$
and $\epsilon_h=s/2=\nu$. Since $h^2=n$, Proposition~\ref{p:neutral} identifies
$\mathcal F_\nu=\mathcal Q_{2\nu}$ with the adjoint subcategory of $\cD_{2\nu}$. By
Corollary~\ref{c:grading} its simple objects are the invertibles $I_{g,l}$ with
$g\equiv l\pmod{2\nu}$, that is $I_{g,g}$, $g\in\Z_{2\nu}$, and the $2\nu$ objects
$\Xi_i=\Upsilon_{i,i+\nu}$, $i\in\Z_{2\nu}$. Put
\[
 \alpha_g=I_{g,g},\qquad \rho=\Xi_0=\Upsilon_{0,\nu}.
\]
We read off the fusion rules from Theorem~\ref{t:dual}.
\begin{itemize}
\item By \eqref{e:act}, $\alpha_g\alpha_{g'}=\alpha_{g+g'}$,
  $\alpha_g\rho=\Upsilon_{-g,\nu-g}=\Xi_{-g}$ and $\rho\alpha_g=\Upsilon_{g,\nu+g}=\Xi_g$.
  So the $\alpha_g\rho$ are the $2\nu$ distinct objects $\Xi_i$, and
  $\rho\alpha_g=\alpha_{-g}\rho$.
\item By the theorem $\rho^*=\Upsilon_{\nu,0}$. Since $-\nu\equiv\nu\pmod{2\nu}$ this is
  $\Xi_\nu=\alpha_\nu\rho$.
\item In \eqref{e:YY} take $x=u=0$ and $y=v=\nu$. The invertible summands are the
  $I_{g,l}$ with $g\equiv u-y=-\nu$ and $l\equiv v-x=\nu$, that is the single object
  $I_{\nu,\nu}=\alpha_\nu$. The other summands are $r=1$ copies of
  $\Upsilon_{a,a+\epsilon_h+y+v-x-u}=\Upsilon_{a,a+3\nu}=\Xi_a$, $a\in\Z_{2\nu}$. Hence
  $\rho^2=\alpha_\nu\oplus\bigoplus_g\alpha_g\rho$.
\end{itemize}
For the dimensions, Theorem~\ref{t:dual} gives $\FPdim\rho=d_+/s=d_+/2\nu$. With
$n=4\nu^2$ and $m=4\nu^2+4$ we have $\sqrt{nm}=4\nu\sqrt{\nu^2+1}$, so
$d_\pm=2\nu^2\pm2\nu\sqrt{\nu^2+1}$ and $\FPdim\rho=\nu+\sqrt{\nu^2+1}$. For the
categorical dimension let $F\colon\mathcal N_+\to\mathcal F_\nu$ be the free-module
functor. The underlying object of each $\Upsilon_{x,y}$ is $R\otimes V$ with
$\dim V=h/s=1$, so it is $R$. Hence $\operatorname{Hom}(F(R),\Xi_i)=
\operatorname{Hom}_{\mathcal N_+}(R,R)$ is one-dimensional for each $i$. As
$\FPdim F(R)=d_+=2\nu\,\FPdim\rho$, this gives $F(R)=\bigoplus_g\alpha_g\rho$. The
functor $F$ preserves categorical dimensions, the $\alpha_g$ have dimension $1$, and so
$2\nu\dim\rho=\dim R=d_-$. Thus $\dim\rho=\nu-\sqrt{\nu^2+1}$.

(3) Put $N=2\nu$, so $G=\Z_{N^2}$ and $H=N\Z_{N^2}$. The pointed part of
$\mathcal N_+$ has trivial associator, and the central half-braiding is
$\beta(x,y)=e(-xy/N^2)$ (Remark~\ref{r:pointed}). For $0\le a<N$, let
$P_a=\alpha_a\mathsf A_H$ be the right module with basis $u_{a,r}$ in degree
$a+Nr$. Its right action is translation in $r$, and its induced left action is
$b_{Nj}u_{a,r}=e(-ja/N)u_{a,r+j}$. Write
$c(a,b)=\lfloor(a+b)/N\rfloor$ and $[a+b]$ for reduction to $\{0,\ldots,N-1\}$.
The balanced multiplication maps are
\[
 f_{a,b}(u_{a,r}\otimes_{\mathsf A_H}u_{b,t})
 =e(-rb/N)u_{[a+b],\,r+t+c(a,b)}.
\]
For three factors, the right-associated composition divided by the left-associated
composition has scalar $e(c\,c(a,b)/N)$. This is the associator from the
left-associated product to the right-associated one, and gives the displayed
positive sign in $\Omega$, in the same convention as \cite[\S6.8]{ERt}.
For a normalised $3$-cocycle $\omega$ on $\Z_N$, the product
$I(\omega)=\prod_{b=0}^{N-1}\omega(1,b,1)$ is unchanged by coboundaries. For
$\omega=d\varphi$ it is $\prod_b\varphi(b,1)\varphi(1,b+1)/(\varphi(b+1,1)\varphi(1,b))=1$,
by reindexing $b\mapsto b+1$ in $\Z_N$. So $I$ is a homomorphism
$H^3(\Z_N,\mathbb C^\times)\to\mu_N$, and $I(\omega)$ primitive implies that $[\omega]$ has
order $N$. Here $I(\Omega)=e(1/2\nu)$ is primitive.
\end{proof}

For $\nu=1$ this agrees with the module category of the Lagrangian algebra
$\bigoplus_{\lambda\in\nu\Z_{2k}}U(\lambda)\boxtimes s^{\lambda/\nu}$ in
$\operatorname{Rep}\widehat W_k\boxtimes\mathcal C(\Z_2,\tfrac14)^{\rm rev}$, $s$ the semion,
computed from the modular data (\path{twisted_double.py}). For $\nu\le4$ the script
\path{hi_even_check.py} confirms the rank $2(2k+5)$ and the twists of
$Z(\mathcal F_\nu)$, the fusion rules of part (2), and the value of $I(\Omega)$. Since
$(\alpha_c\rho)^*=\rho^*\alpha_{-c}=\alpha_{\nu+c}\rho$, no simple $\alpha_c\rho$ is
self-dual.

For odd $\nu$ the relation $\rho^*=\alpha_\nu\rho$ can also be obtained from
Lemma~\ref{l:xdual}, by the argument of \cite[\S6.7]{ERt}. That argument gives
$\rho^*=\alpha_a\rho$ with $2a=0$, and the lemma excludes $a=0$. The proof above treats
both parities at once.

Theorem~\ref{t:square} is the counterpart, for the near-group family, of
\cite[Thm.~1.2(iv)]{ERt}. There $n=N^2$ odd, $\operatorname{Rep}V_{N^2+2}\simeq\mathrm{Sem}\boxtimes
Z(\mathcal F_N)$ with $\mathcal F_N$ of Haagerup--Izumi type for $\Z_N$ and pointed class of
order $N$. Here $\operatorname{Rep}\widehat W_{\nu^2}\boxtimes\mathrm{Sem}^{\rm rev}\simeq
Z(\mathcal F_\nu)$ with $\mathcal F_\nu$ of Haagerup--Izumi type, with $\rho^*=\alpha_\nu\rho$, for the even group $\Z_{2\nu}$ and
pointed class of order $2\nu$. Here $\nu$ is any positive integer. Thus the two Flohr
families give VOA realisations of these doubles for cyclic groups of both parities.
For $\nu=1$ ($c=-23$), $\mathcal F_1$ has rank $4$,
invertibles $\Z_2$ and $\FPdim\rho=1+\sqrt2$.

\subsection{Square divisors and Witt classes}\label{s:squaredivisors}

For $k\in\Z_{>0}$, write
\[
 \mathcal B_k=\operatorname{Rep}\widehat W_k,\qquad
 \mathcal P_j=\mathcal C(\Z_{2j},q_j),\qquad
 q_j(x)=\frac{x^2}{4j}\pmod{\Z}.
\]
We give $\mathcal P_j$ its ribbon structure with dimensions $1$ and
twists $e(q_j(x))$; thus $\mathcal P_1$ is the semion category.
For $h^2\mid n$, let $H_h=(n/h)\Z_n$ be the subgroup of order $h$ in the
invertibles of $\mathcal N_+$, with the central lifts of
Remark~\ref{r:pointed}, and let
$\mathcal Q_h=(\mathcal N_+)_{H_h}$ be the category of modules over its
central regular algebra. This is the notation used in
Sections~\ref{s:morita} and~\ref{s:fs}. We use the spherical structure
induced from $\mathcal N_+$.

\begin{theorem}\label{t:squaredivisorcenter}
Let $k,s$ be positive integers with $s^2\mid k$, and put $r=k/s^2$. Then
\[
 \mathcal Q_{2s}\simeq\cD_{\Z_s},\qquad
 Z(\mathcal Q_{2s})\simeq
                  \mathcal B_k\boxtimes\mathcal P_r^{\rm rev}.
\]
The second equivalence preserves the ribbon structures, with the
induced spherical structure on $\mathcal Q_{2s}$.
For $s=1$ it is Theorem~\ref{t:double}(4); for $k=\nu^2$ and $s=\nu$
it gives the centre in Theorem~\ref{t:square}(1).
\end{theorem}

\begin{proof}
The generator of $H_{2s}$ is $2k/s$. The braiding of its central lifts,
given in Remark~\ref{r:pointed}, restricts to
\[
 \beta\big((2k/s)a,(2k/s)b\big)=e(-kab/s^2)=1.
\]
Their dimensions and twists are $1$, so they form a Tannakian
subcategory. Since $H_{2s}$ contains $H_2$, condensation in stages and
Theorem~\ref{t:double}(3) identify its quotient with
$\cD_{\Z_s}$ \cite[Prop.~3.16]{DMNO}.

In the centre
$Z(\cD)\simeq\mathcal B_k\boxtimes\mathcal P_k^{\rm rev}$,
the remaining central subgroup has order $s$. The category
$\mathcal B_k$ has no nontrivial invertible objects: by
Table~\ref{tab:flohr-modules}, every other simple has
Frobenius--Perron dimension at least $d_+/2>1$.
Consequently this subgroup is the unique subgroup of order $s$ in the
pointed factor, namely
\[
                       H=\langle 2k/s\rangle\subset\Z_{2k}.
\]
The monodromy in $\mathcal P_k^{\rm rev}$ is $e(-xy/(2k))$.
It follows that
\[
 H^\perp=s\Z_{2k},\qquad
 H^\perp/H\cong\Z_{2r},\qquad
 -q_k(sj)=-\frac{j^2}{4r}\pmod{\Z}.
\]
The local modules in the pointed factor therefore form exactly
$\mathcal P_r^{\rm rev}$. The centre theorem for a central algebra
\cite[Thm.~3.20]{DMNO} now gives the displayed braided equivalence.

For the ribbon assertion, all algebras condensed here are regular
algebras of dimension-one bosons, with trivial twist. Their module
categories carry the induced spherical structure; the module trace is
the original trace divided by the dimension of the algebra.
Local-module twists are inherited from the ambient ribbon category,
as in \cite[Thms.~1.17--1.18, Rem.~1.19]{KO02}.
More explicitly, the equivalence in \cite[Thm.~3.20]{DMNO} preserves
the underlying module over the central regular algebra
$\mathsf A_{2s}$. On both sides the dimension of a module $M$ is
\[
             \frac{\dim_{\mathcal N_+}U(M)}{2s}.
\]
The two induced pivotal structures therefore have the same dimensions
on every simple object. Their ratio is a monoidal automorphism of the
identity, whose scalar on a simple object is the ratio of these
nonzero dimensions; hence the pivotal structures agree.
Since the equivalence is braided, it also preserves the twists.
Starting with the ribbon factorization of Theorem~\ref{t:double}(4),
the pointed computation above is therefore a ribbon computation
throughout.
\end{proof}

\Needspace{8\baselineskip}
\begin{corollary}\label{c:wittclassification}
For positive integers $k,j$, the following conditions are equivalent:
\begin{enumerate}
\item $\mathcal B_k\boxtimes\mathcal P_j^{\rm rev}$ is braided
  equivalent to the Drinfeld centre of a fusion category;
\item $[\mathcal B_k]=[\mathcal B_j]$ in the Witt group of
  nondegenerate braided fusion categories;
\item $kj$ is a square.
\end{enumerate}
Thus the squarefree part of $k$ determines, and is determined by,
the Witt class of $\mathcal B_k$ within this family.
\end{corollary}

\begin{proof}
Theorem~\ref{t:double}(4) gives
$[\mathcal B_k]=[\mathcal P_k]$ for every $k$.
A nondegenerate braided fusion category is Witt trivial precisely when
it is a Drinfeld centre \cite[Prop.~5.8]{DMNO}, so (1) and (2) are
equivalent. A pointed modular category is Witt trivial precisely when
its metric group admits a Lagrangian subgroup
\cite[\S5.3, Prop.~5.17]{DMNO}. For
$\mathcal P_k\boxtimes\mathcal P_j^{\rm rev}$ this group has order
$4kj$. A Lagrangian subgroup has squared order $4kj$, proving
(2)$\Rightarrow$(3).

Conversely, if $kj$ is a square, write $k=a u^2$ and $j=a v^2$ with
the same squarefree positive integer $a$. In $\mathcal P_k$, the
subgroup $\langle2au\rangle$ has order $u$ and is isotropic, since
$q_k(2au)=a$. Its orthogonal subgroup is $u\Z_{2k}$, and the quotient
has quadratic form
\[
               \big(\Z_{2a},\,t\longmapsto t^2/(4a)\big).
\]
Thus condensation identifies its local category with $\mathcal P_a$.
The same argument reduces $\mathcal P_j$ to $\mathcal P_a$.
Condensation preserves the Witt class \cite[Prop.~5.4]{DMNO}, whence
$[\mathcal P_k]=[\mathcal P_j]$ and (2) follows.

Equivalently, an explicit Lagrangian subgroup of
$\Z_{2k}\times\Z_{2j}$ is
\[
 \big\{(u b,v c):
    b\in\Z_{2au},\ c\in\Z_{2av},\ b\equiv c\pmod{2a}\big\}.
\]
Its order is $2auv=2\sqrt{kj}$ and its quadratic form is
$(b^2-c^2)/(4a)$, which is integral under the displayed congruence.
This also verifies sufficiency directly, including the $2$-primary
part and $k=1$ or $j=1$.
\end{proof}

\subsection{The positive Galois orbit of the centre}\label{s:positiveorbit}

Fix $k\in\Z_{>0}$. We determine the positive Galois conjugates of the modular data in
Proposition~\ref{p:zmd}, up to a simultaneous relabelling preserving the unit.
Throughout this subsection,
\[
\begin{gathered}
 n=4k,\qquad m=n+4,\qquad d_\pm=\frac{n\pm\sqrt{nm}}2,\\
 L=\operatorname{lcm}(n,m)=4k(k+1),\qquad
 \mathbb K=\Q\big(\sqrt{k(k+1)}\big).
\end{gathered}
\]
Let $D_{\mathbb K}$ be the fundamental discriminant of $\mathbb K$ and write
$\chi_{\mathbb K}(\ell)=\big(\frac{D_{\mathbb K}}{\ell}\big)$ for its quadratic
character. Here $D_{\mathbb K}\mid L$ and $8\mid L$. The field $\mathbb K$ is
quadratic, since $k(k+1)$ lies strictly between $k^2$ and $(k+1)^2$.

We fix the normalization of Proposition~\ref{p:zmd} by
\begin{equation}\label{e:orbit-normalization}
 S_{\mathbf1,\mathbf1}
 =u^2+uv
 =\frac1{2n}+\frac1{2\sqrt{nm}}
 =\frac1{n+d_-^2},
 \qquad T=\operatorname{diag}(\theta_X).
\end{equation}
Thus $T_{\mathbf1,\mathbf1}=1$: $T$ is the matrix of twists, without a
VOA central-charge scalar. All entries belong to $\Q(\zeta_{4L})$.
For $\ell\in(\Z/4L\Z)^\times$, let $\sigma_\ell(\zeta_{4L})
=\zeta_{4L}^{\ell}$, and put
$(S^{(\ell)},T^{(\ell)})=(\sigma_\ell(S),\sigma_\ell(T))$.
We call this conjugate \emph{positive} if
$\chi_{\mathbb K}(\ell)=-1$, equivalently $\sigma_\ell(d_-)=d_+$.
In this case
\[
 S^{(\ell)}_{\mathbf1,\mathbf1}=\frac1{n+d_+^2}>0.
\]
Consequently the Galois image in this normalization is already the
positively normalized matrix of the centre with its positive spherical
structure. There is no additional choice of a square root of the global
dimension.

\begin{theorem}\label{t:positiveorbit}
Let $\ell,\ell'\in(\Z/4L\Z)^\times$ define positive conjugates.
The following conditions are equivalent.
\begin{enumerate}
\item The pairs $(S^{(\ell)},T^{(\ell)})$ and
  $(S^{(\ell')},T^{(\ell')})$ agree under a simultaneous permutation of
  the simple labels preserving the unit.
\item The pointed quadratic forms are isometric, and the multisets of
  twists of the dimension-$d_+$ simple objects centralizing all invertible
  objects are equal.
\item $\ell'\ell^{-1}$ is a square in $(\Z/L\Z)^\times$.
\end{enumerate}
There are exactly
\[
                     2^{\omega(k(k+1))}
\]
positive conjugates of the full centre modular data up to such
relabelling, where $\omega(t)$ denotes the number of distinct prime
divisors of $t$.
\end{theorem}

\begin{proof}
For a positive conjugate, the dimensions of the four types of simple
objects in Proposition~\ref{p:zmd} are respectively
\[
              1,\qquad 1+d_+,\qquad 2+d_+,\qquad d_+.
\]
They are distinct for every $k\ge1$, since $d_+>1$. The invertible objects
are therefore exactly the $a_g$, $g\in\Z_n$, and their twists give the
quadratic form
\begin{equation}\label{e:orbit-pointed-form}
                     q_\ell(g)=e(-\ell g^2/n).
\end{equation}
A simultaneous permutation as in (1) preserves dimensions and, by
Verlinde's formula, the fusion rules. Its restriction to the invertibles
is consequently a group automorphism of $\Z_n$. The forms
$q_\ell$ and $q_{\ell'}$ are isometric exactly when
$\ell'\ell^{-1}$ is a square modulo $n$, because every automorphism of
$\Z_n$ is multiplication by a unit.

The dimension-$d_+$ objects are exactly the $d$-type objects. From the
pointed rows of $S^{(\ell)}$,
\[
 \frac{S^{(\ell)}_{a_g,d_{b,s}}}
      {S^{(\ell)}_{a_0,d_{b,s}}}=e(\ell gs/n).
\]
Thus $d_{b,s}$ centralizes every invertible precisely when $s\equiv0\pmod n$.
Using $(b,s)\sim(m-b,s+n)$, this set has the representatives
$d_{2y,0}$, $1\le y<m/2$. Its twist multiset is
\begin{equation}\label{e:orbit-centralizer-twists}
             \big\{e(\ell y^2/m):1\le y<m/2\big\}.
\end{equation}
The twists in this multiset of exact order $m$ have exponent set
\[
                 \ell\big((\Z/m\Z)^\times\big)^2.
\]
Indeed $e(\ell y^2/m)$ has order $m$ precisely when $y$ is a unit modulo
$m$, and the indicated interval contains one representative of each
unit modulo sign. Equality of the multisets in
\eqref{e:orbit-centralizer-twists} therefore implies that
$\ell'\ell^{-1}$ is a square modulo $m$. Conversely, multiplication by a
unit modulo $m$ permutes the nonzero, non-endpoint classes of $\Z_m$
modulo sign, so a square change of $\ell$ preserves the entire multiset,
including all multiplicities. Being a square modulo both $n$ and $m$ is
equivalent to being a square modulo their least common multiple $L$,
prime power by prime power. This proves
\textup{(1)}$\Rightarrow$\textup{(2)}$\Leftrightarrow$\textup{(3)}.
The quadratic form in \eqref{e:orbit-pointed-form}, including its twists,
is used here; its associated double-braiding bicharacter alone need not
retain the same information at the prime $2$.

Suppose now that (3) holds. An odd unit is a square modulo $2^a$, for
$a\ge3$, exactly when it is $1\bmod8$. Since $8\mid L$, the unit
$\ell'\ell^{-1}$, considered modulo $4L$, is a square modulo the
$2$-part of $4L$ as well as modulo every odd prime power dividing $4L$.
The Chinese remainder theorem therefore gives
\[
                 w^2\equiv\ell'\ell^{-1}\pmod{4L}
\]
with $w\in(\Z/4L\Z)^\times$. Multiply every charge in
Proposition~\ref{p:zmd} by $w$:
\[
 a_g\longmapsto a_{wg},\qquad b_g\longmapsto b_{wg},\qquad
 c_{a,s}\longmapsto c_{wa,ws},\qquad
 d_{b,s}\longmapsto d_{wb,ws}.
\]
In the last two expressions, the theta label is taken modulo sign in
$\Z_{2n}$ or $\Z_{2m}$, respectively, and the lattice label modulo $2n$.
Multiplication by $w$ cannot send a theta label to either endpoint.
It preserves parity and respects
$(a,s)\sim(n-a,s+n)$ and $(b,s)\sim(m-b,s+n)$, since $w$ is odd.
Hence these formulas define a permutation $\pi_w$ of the simple labels
which fixes the unit.

Every quadratic exponent in $T$, every Fourier phase in $S$, and every
cosine argument in Proposition~\ref{p:zmd} transforms by $w^2$ under this
permutation. The parity signs and linear parity terms are unchanged.
The coefficients outside these phases are rational combinations of
$u^2=1/(2n)$ and $uv=1/(2\sqrt{nm})$. Both positive embeddings take the
latter to $-1/(2\sqrt{nm})$. Substitution in all the displayed blocks
therefore gives
\[
 S^{(\ell')}_{X,Y}=S^{(\ell)}_{\pi_w(X),\pi_w(Y)},\qquad
 T^{(\ell')}_{X,X}=T^{(\ell)}_{\pi_w(X),\pi_w(X)}.
\]
This proves (3)$\Rightarrow$(1).

Finally, the square-class group of the units modulo $L$ has order
$4\cdot2^{\omega(k(k+1))-1}=2^{\omega(k(k+1))+1}$: the $2$-primary
factor has order four, and every odd prime factor contributes two.
The nontrivial quadratic character $\chi_{\mathbb K}$ factors through
this group, so precisely half its classes have value $-1$. Every such
class lifts from $(\Z/L\Z)^\times$ to $(\Z/4L\Z)^\times$.
The equivalence already proved gives the stated count.
\end{proof}

\begin{corollary}\label{c:positive-morita}
For every $k\ge1$, the Galois orbit of $\mathcal N_+$ contains at least
$2^{\omega(k(k+1))}$ pairwise categorically Morita-inequivalent
pseudo-unitary fusion categories.
\end{corollary}

\begin{proof}
Each $\sigma_\ell$ extends to an automorphism of $\mathbb C$.
For a positive embedding, Lemma~\ref{l:galois} gives a spherical conjugate
of $\mathcal N_+$ with dimensions $1$ and $d_+$, hence a pseudo-unitary
fusion category. These dimensions specify its canonical positive
spherical structure \cite[Prop.~8.23]{ENO05}. Its centre has the
positive modular data used above. Categorically Morita-equivalent fusion
categories have braided-equivalent centres \cite{Sch01}, and a braided
equivalence between pseudo-unitary centres preserves their canonical
positive spherical structures. The inequivalent data of
Theorem~\ref{t:positiveorbit} therefore give the asserted number of
distinct Morita classes.
\end{proof}

\section{Vertex operator algebras for the doubles}\label{s:voa}

We realise the doubles of \S\ref{s:double} using rank-seven lattice
algebras. Theorem~\ref{t:voa} gives CFT-type realisations of
$Z(\mathcal N)$, $Z(\mathcal N_+)$ and $Z(\cD)$, and
Corollary~\ref{c:squaredivisorvoa} treats all square-divisor quotients,
including $\mathcal F_\nu$. Proposition~\ref{p:shiftedcentres}
then corrects the spherical structures in the first two realisations
by a conformal shift. The categories being realised as ordinary VOA
module categories are the Drinfeld centres; the underlying fusion
categories arise from algebra modules and central quotients.

\begin{lemma}\label{l:lattice}
For $m\in\N$ write $2m-1=x_2^2+x_3^2+x_4^2+x_5^2$ and put
\[
 v_m=(1,x_2,x_3,x_4,x_5,0,0,0)\in D_8\subset E_8.
\]
Then $v_m$ is primitive in $E_8$ with
$(v_m,v_m)=2m$, and $K_m=v_m^\perp\cap E_8$ is an even positive-definite lattice of rank
$7$ with discriminant form $(\Z_{2m},\,w\mapsto -w^2/4m)$. Hence
$\operatorname{Rep}V_{K_m}\simeq\mathcal C(\Z_{2m},w^2/4m)^{\rm rev}$ as modular categories.
\end{lemma}

\begin{proof}
The coordinate sum $1+\sum x_i\equiv 1+\sum x_i^2=2m$ is even, so $v_m\in D_8$. If
$v_m=jw$ with $w\in E_8$ and $j\ge2$, then $j=2$ and $w$ has the entry $\tfrac12$, so all
entries of $w$ are half-integers, contradicting the entry $0$ of $v_m$. The orthogonal
complement of the primitive sublattice $\Z v_m\cong\sqrt{2m}\,\Z$ of the unimodular
lattice $E_8$ has discriminant form anti-isometric to that of $\Z v_m$
\cite[Prop.~1.6.1]{Nik80}, which is $(\Z_{2m},w^2/4m)$.
\end{proof}

For $m=1$, $K_1=E_7$. Let $\mu\in K_n^*/K_n$ be the element of order two.

\begin{theorem}\label{t:voa}
Let $n=4k$. The following vertex operator
algebras are simple, self-contragredient, of CFT type, $C_2$-cofinite and rational, of
central charge $8-24k$:
\begin{enumerate}
\item $W_k\otimes V_{K_n}$, with module category braided equivalent to
  $Z(\mathcal N)$;
\item $\widetilde U_n=\big(W_k\otimes V_{K_n}\big)\oplus\big(J\otimes V_{K_n+\mu}\big)$,
  with module category braided equivalent to $Z(\mathcal N_+)$, the double of the
  near-group category $\Z_{4k}+4k$;
\item $\widehat W_k\otimes V_{K_k}$, with module category braided equivalent to $Z(\cD)$.
\end{enumerate}
The equivalences in (1) and (2) are braided and compare different spherical
structures; in (2) the twists differ by the character $(-1)^s$ (see below).
The equivalence in (3) preserves the ribbon structure.
\end{theorem}

\begin{proof}
The local modules $M_s$ of \S\ref{s:double} have twist $e(s^2/4n-s/2)$ and dimension
$(-1)^s$, so their self-braiding is $e(s^2/4n)$ and $\mathcal P\simeq\mathcal
C(\Z_{2n},s^2/4n)$ as braided categories. By Lemma~\ref{l:lattice},
$\operatorname{Rep}V_{K_n}\simeq\mathcal P^{\rm rev}$ as braided categories, with $M_n$
corresponding to $V_{K_n+\mu}$. The tensor product of strongly rational vertex operator
algebras has module category the Deligne product \cite{McR23}, so (1) follows from
Theorem~\ref{t:double}(1), and (3) from Theorem~\ref{t:double}(4) and
Lemma~\ref{l:lattice} with $m=k$.

For (2), $b'=J\otimes V_{K_n+\mu}$ is a simple current of order two with trivial
self-braiding, since $J$ is a boson and $\mu$ has $-n^2/4n=-k\in\Z$. Its lowest weight is at
least $3n/4=3k$, and $\mu$ has integral norm. So $\mathbf 1\oplus b'$ is a commutative
algebra, and $\widetilde U_n$ is a vertex operator algebra extension of CFT type
\cite{HKL}. Its module category is the category of local modules over
$\mathbf 1\oplus b'$ \cite[Thm.~3.65]{CKM}, which under the equivalence above is the
de-equivariantisation $(\mathcal E')_{\Z_2}$ of Theorem~\ref{t:double}(2), that is
$Z(\mathcal N_+)$. The remaining properties follow as in the proof of
\cite[Thm.~31.1]{ERu}, namely $C_2$-cofiniteness from that of $W_k\otimes V_{K_n}$
\cite{Buhl}, and rationality from the semisimplicity of the category of local modules.
$\widetilde U_n$ is simple, as $b'$ is a simple current with nonzero product
$b'\times b'\to W_k\otimes V_{K_n}$, and of CFT type. Its weight-one space is that of
$W_k\otimes V_{K_n}$, namely $\mathbf 1\otimes(V_{K_n})_1$, on which $L_1$ vanishes. So it is
self-contragredient \cite{Li94}. The same argument applies to (1) and (3). The central charge is $(1-24k)+7$.
\end{proof}

For the equivalences in Theorem~\ref{t:voa}(1)--(2), the dimensions on
$\mathcal P$ are $(-1)^s$, whereas on $\operatorname{Rep}V_{K_n}$ they are $1$. Accordingly, in (2) the twists of $\operatorname{Rep}\widetilde U_n$ and of
$Z(\mathcal N_+)$ (Proposition~\ref{p:zmd}) differ by the character $(-1)^s$, and the $S$-matrices
by $(-1)^{s+t}$, under $[x,s]\mapsto(x,s)$. In (3), the local lattice category of
Theorem~\ref{t:double}(4) has dimensions $1$ and quadratic form $q$; the auxiliary
lattice has the inverse ribbon data, so this equivalence is ribbon.
The comparison in (2) is checked for $k\le6$ in
\path{voa_zng.py}, which also verifies Lemma~\ref{l:lattice} for $m=4k$, $k\le6$.

\begin{corollary}\label{c:squaredivisorvoa}
Let $k,s$ be positive integers with $s^2\mid k$, and put $r=k/s^2$.
The vertex operator algebra
$\widehat W_k\otimes V_{K_r}$ is simple, self-contragredient, of CFT type,
$C_2$-cofinite and rational, with central charge $8-24k$, and
\[
 \operatorname{Rep}\big(\widehat W_k\otimes V_{K_r}\big)
                    \simeq Z(\mathcal Q_{2s})
\]
as ribbon categories, with the induced spherical structure on
$\mathcal Q_{2s}$.
In particular, for every $\nu\ge1$,
\[
 \operatorname{Rep}\big(\widehat W_{\nu^2}\otimes V_{E_7}\big)
                    \simeq Z(\mathcal F_\nu).
\]
\end{corollary}

\begin{proof}
The factors are strongly rational vertex operator algebras of CFT type,
as in Theorem~\ref{t:voa}. Their tensor product has the stated
properties and its module category is the ribbon Deligne product
\cite{McR23}. Lemma~\ref{l:lattice} identifies the second factor's
module category with $\mathcal P_r^{\rm rev}$, including its
dimension-one spherical structure and twists. The ribbon equivalence
then follows from Theorem~\ref{t:squaredivisorcenter}.
Its central charge is $(1-24k)+7=8-24k$.
For $k=\nu^2$ and $s=\nu$, one has $r=1$, $K_1=E_7$ and
$\mathcal Q_{2\nu}=\mathcal F_\nu$.
\end{proof}

\subsection{The spherical structure and a conformal shift}
\label{s:shifted-centres}

The preceding constructions already realise the centres themselves,
without an additional pointed factor in the resulting module category.
For $Z(\cD)$ and $Z(\mathcal F_\nu)$ the equivalences are ribbon, as is
the general square-divisor construction. For $Z(\mathcal N)$ and
$Z(\mathcal N_+)$, the CFT-type realisations in
Theorem~\ref{t:voa} retain a parity difference in their spherical
structures. The conformal-shift method used in \cite[\S\S10--11]{ERt}
removes this difference as well. We give the construction for every
even $n$; the underlying CFT-type VOA for $n\equiv2\pmod4$ is supplied
by Theorem~\ref{t:n2}(5).

\begin{proposition}\label{p:shiftedcentres}
Let $n\ge2$ be even, and let $\mu$ be the order-two element of
$K_n^*/K_n$. Choose a representative $\kappa\in K_n^*$ of least norm
in this coset. Then
\[
  2\kappa\in K_n,\qquad 0<(\kappa,\kappa)\le\frac n2.
\]
Put $B_n=V_{n+2}\otimes V_{K_n}$ and
\[
 \widetilde U_n=B_n\oplus(J\otimes V_{K_n+\kappa}).
\]
In both VOAs, replace the conformal vector $\omega$ by
\[
       \omega^\kappa=\omega+\mathbf1\otimes\kappa(-2)\mathbf1,
\]
and denote the resulting VOAs by $B_n^\kappa$ and
$\widetilde U_n^\kappa$. They are simple, regular,
self-contragredient and $C_2$-cofinite, and are nonnegatively integer
graded, with central charge
\[
                 8-6n-12(\kappa,\kappa).
\]
There are ribbon equivalences
\[
 \operatorname{Rep} B_n^\kappa\simeq Z(\mathcal N),\qquad
 \operatorname{Rep}\widetilde U_n^\kappa\simeq Z(\mathcal N_+),
\]
for the spherical structures used in Theorems~\ref{t:double} and
\ref{t:n2}. Neither shifted VOA is of CFT type: its weight-zero
space contains the linearly independent states $\mathbf1$ and
$\mathbf1\otimes e^{2\kappa}$.
\end{proposition}

\begin{proof}
We first bound the norm of the order-two coset. Use the coordinates
of $v_n$ in Lemma~\ref{l:lattice}. Exactly three of the $x_i$ are odd, since
$\sum_{i=2}^5x_i^2=2n-1\equiv3\pmod4$. Choose signs $\epsilon_i$ on these odd
coordinates such that
\[
 S=\sum_{x_i\text{ odd}}\epsilon_i x_i,
 \qquad |S|\le\max_{x_i\text{ odd}}|x_i|.
\]
For three nonnegative numbers this follows by assigning opposite
signs to the largest and the other two; signs of the $x_i$ can be
absorbed into the $\epsilon_i$. Define $h_1=-S/2$, set
$h_i=\epsilon_i/2$ on the odd coordinates and $h_i=0$ on the
remaining coordinates $2\le i\le5$, and take
$(h_6,h_7,h_8)=(\eta,0,0)$, where $\eta\in\{0,1\}$ makes
$w=h+v_n/2$ have even coordinate sum. Then $w\in D_8\subset E_8$,
$h\perp v_n$, and $(w,v_n)=n$. The discriminant gluing of
$\Z v_n$ with its orthogonal complement therefore places $h$ in
the coset $\mu$; in particular $2h\in K_n$.
Moreover
\[
 (h,h)=\frac{S^2+3}{4}+\eta^2
       \le\frac n2+\frac32.
\]
Since $(w,w)=(h,h)+n/2$ is even, $(h,h)$ differs from $-n/2$
by an even integer. As $n$ is even, the displayed upper bound
forces $(h,h)\le n/2$. The least-norm representative $\kappa$
satisfies the same bound. It is nonzero because $\mu\ne0$.

The conformal shift has
\[
 L^\kappa(m)=L(m)-(m+1)\kappa(m),\qquad
 L^\kappa(0)=L(0)-\kappa(0),
\]
and changes the central charge by $-12(\kappa,\kappa)$
\cite[Theorem~3.1]{DM06}. On a lattice ground state of momentum
$p$ the shifted weight is
\[
 \frac{(p,p)}2-(\kappa,p)
 =\frac{(p-\kappa,p-\kappa)}2-\frac{(\kappa,\kappa)}2.
\]
For $p\in K_n$, minimality of $\kappa$ and
$-\kappa+K_n=\kappa+K_n$ make this nonnegative. On
$V_{K_n+\kappa}$ the least weight is
$-(\kappa,\kappa)/2$. Consequently the second summand of
$\widetilde U_n^\kappa$ has least weight
\[
       \frac{3n}{4}-\frac{(\kappa,\kappa)}2\ge\frac n2\ge1.
\]
The grading of the first summand is integral because
$\kappa\in K_n^*$. On the second summand,
$(\kappa,p)\in\Z$ because
$(\kappa,\kappa)\equiv-n/2\pmod{2\Z}$ and $n$ is even;
its grading is therefore integral as well. The completed-square
formula proves finite-dimensional homogeneous spaces.

The state-field maps are unchanged, so simplicity and
$C_2$-cofiniteness are unchanged. The unshifted VOAs are regular
by Theorem~\ref{t:voa} and Theorem~\ref{t:n2}(5). Every simple
module restricts to a finite sum of tensor products of ordinary
$V_{n+2}$-modules with lattice modules; for the extension these
are the two summands of the local simple-current induction.
The completed-square formula shows that each remains ordinary
after the shift. Since the weak-module category depends only
on the state-field maps, the decomposition of an arbitrary weak
module into these simple modules still proves regularity.

The shifted lattice VOA is self-contragredient because
$2\kappa\in K_n$ \cite[Theorem~4.4]{DM06}; hence so is
$B_n^\kappa$. The second summand of the extension has no
weight-zero vectors. The operator $L^\kappa(1)$ preserves its
two summands, so its image from any weight-one vectors in the
second summand is zero. It follows that
\[
 \big(\widetilde U_n^\kappa\big)_0\big/
 L^\kappa(1)\big(\widetilde U_n^\kappa\big)_1
 = (B_n^\kappa)_0/L^\kappa(1)(B_n^\kappa)_1.
\]
The right side has dimension one by Li's invariant-form theorem
\cite{Li94}, because $B_n^\kappa$ is simple and
self-contragredient. The same theorem gives a nonzero invariant
form on $\widetilde U_n^\kappa$; its radical is an ideal and
therefore vanishes. Thus the extension is self-contragredient.

It remains to check the ribbon structure. Both conformal
gradings are nonnegative and $\kappa(0)\omega=0$, so
\cite[Proposition~2.17]{McR} identifies their braided tensor
categories. If $\lambda_s\in K_n^*$ has discriminant label
$s\in\Z_{2n}$ in Lemma~\ref{l:lattice}, then
\[
 (\kappa,\lambda_s)\equiv-\frac{s}{2}\pmod\Z,
 \qquad
 \theta^\kappa_s=(-1)^s\theta_s.
\]
Thus $\operatorname{Rep}V_{K_n}^\kappa$ has twist
$e(-s^2/(4n)+s/2)$, exactly the twist of
$\mathcal P^{\rm rev}$ in Theorem~\ref{t:double}(1).
The parity multiplier is $1$ on the order-two extension
current, since its label is $n$ and $n$ is even. It is also
constant on each orbit $s\mapsto s+n$. Hence the same shift
corrects the parity discrepancy on every simple local module
of the extension. The braided equivalences of
Theorem~\ref{t:voa}(1)--(2), or Theorem~\ref{t:n2}(4)--(5),
therefore preserve twists after the shift. They are ribbon
equivalences. Finally $2\kappa\in K_n$ gives the asserted
second weight-zero state.
\end{proof}

\section{Module categories, Morita duals and subfactors}\label{s:morita}

This section classifies, for every even $n$, the indecomposable module categories, the
connected separable algebras and the categorically Morita equivalent fusion categories
of the near-group category $\mathcal N_+$ (Theorem~\ref{t:complete}).
The Morita duals are denoted by $\cD_h$, $h\mid n$. When $4\mid n$,
the central quotient $\cD=\mathcal Q_2$ of \S\ref{s:double} is the
neutral component of $\cD_2$ (Proposition~\ref{p:neutral}); these two
categories should be distinguished. Every $\cD_h$ has centre braided
equivalent to $Z(\mathcal N_+)$, so the VOA realisations in
\S\ref{s:voa} also realise their centres, with the ribbon structure
transported along the centre equivalence.
 The argument uses
only the fusion rules and three structural properties, (H1)--(H3) below. These also hold
for the C$^*$ near-group categories $\Z_n+n$, $n$ even, of \cite{Iz01,EG14}, and for those the
classification describes all subfactors whose dual canonical endomorphism lies in the
category (Proposition~\ref{p:subf}).

\subsubsection*{Strategy}
The proof has five steps.
\begin{enumerate}
\item[(a)] A Perron--Frobenius argument shows that every indecomposable module category
  has exactly two orbits under the invertible objects, and reduces its fusion data to
  four integers subject to two equations (Theorem~\ref{t:two}).
\item[(b)] The invertibles $\alpha_g$ and the self-intertwiners of $R$ satisfy a
  Heisenberg commutation relation with a perfect bicharacter (\S\ref{s:mixed}). This
  gives divisibility conditions on the integers of (a) (Lemma~\ref{l:div}), which reduce
  them to a single parameter $0\le j\le s$ on a conic (Theorem~\ref{t:conic}). The
  endpoints $j=0,s$ are the module categories of the subgroup algebras.
\item[(c)] For each subgroup algebra $\mathsf A_h$ we construct the dual category
  $\cD_h$ of $\mathsf A_h$-bimodules explicitly (Theorem~\ref{t:dual}).
\item[(d)] The internal end of a simple object of an arbitrary module category, regarded
  as an algebra in $\cD_h$, lies in the neutral component of the universal grading of
  $\cD_h$ (Lemma~\ref{l:homdim}, Corollary~\ref{c:neutral}).
\item[(e)] In that neutral component an integer row-norm identity forces $j\in\{0,s\}$
  (Lemma~\ref{l:rownorm}).
\end{enumerate}
No finite search and no explicit associator coefficient of $\mathcal N_+$ enters. Step
(d) needs positivity of dimensions, which holds after a Galois conjugation.

The hypotheses and the proofs of this section require only that $n$ be even. That
$4\mid n$ is used only in the remarks comparing the $\cD_h$ with $\cD$ and
$\mathcal F_\nu$. The case $n\equiv2\pmod4$ is taken up in \S\ref{s:n2}.

Throughout, $e(x)=\exp(2\pi ix)$ and $d_\pm=\tfrac12(n\pm\sqrt{nm})$, the two roots of
$x^2=nx+n$. So $d_+=\delta-1=\FPdim R$, and $d_-$ is the categorical dimension of $R$ in
$\mathcal N_+$. For a divisor $h$ of $n$ we write $h'=n/h$, and $\tau(n)$ for the number of
divisors of $n$.

\subsection{Hypotheses}\label{s:hyp}
Let $n$ be an even positive integer. In \S\S\ref{s:setting}--\ref{s:voa}, except for
Proposition~\ref{p:shiftedcentres}, it is $4k$; in \S\ref{s:n2} it is congruent to $2$ modulo $4$.
Let $\mathcal G$ be a spherical fusion category
over $\mathbb C$ with simple objects $\alpha_g$, $g\in\Z_n$, and $R$, and near-group
fusion rules
\[
 \alpha_g\alpha_h=\alpha_{g+h},\qquad \alpha_gR=R\alpha_g=R,\qquad
 R^2=\bigoplus_{g\in\Z_n}\alpha_g\oplus nR .
\]
Since $R^2$ contains every simple object, the universal grading group of $\mathcal G$ is
trivial. Pivotal structures, when they exist, differ by characters of that group
\cite{EGNO}, so the spherical pivotal structure fixed here is unique. Its existence
is supplied by the construction for $\mathcal N_+$ and by the canonical spherical
structure for the C$^*$ examples; it is part of the present general setup.
Consider:
\begin{enumerate}
\item[(H1)] the pointed part of $\mathcal G$ is $\operatorname{Vec}_{\Z_n}$ with trivial
  associator;
\item[(H2)] each $\alpha_g$ has a central lift $(\alpha_g,z_g)$ in $Z(\mathcal G)$ with
  $z_g(\alpha_h)=\beta(g,h)$, for a nondegenerate symmetric bicharacter $\beta$ on $\Z_n$;
\item[(H3)] the Frobenius--Schur indicator $\nu_2(R)$ is $1$;
\item[(H4)] $\mathcal G$ is pseudo-unitary, that is $\dim\mathcal G=\FPdim\mathcal G$.
\end{enumerate}
In (H2), $z_g(\alpha_h)$ is a scalar because $\alpha_g\alpha_h=\alpha_h\alpha_g=\alpha_{g+h}$
is simple. Since $\beta$ is nondegenerate, $\beta(g,h)=e(-\mathsf m gh/n)$ with $\mathsf m$
a unit modulo $n$. As $n$ is even, $\mathsf m$ is odd.

\begin{lemma}\label{l:nu2}
$\nu_2(R)=1$ in $\mathcal N_+$.
\end{lemma}
\begin{proof}
Let $F:\cC\to\mathcal N$ be the free-module functor for $A'=\mathbf 1\oplus X$. It is a
pivotal tensor functor \cite{KO02}, and $F(X)=\mathbf 1\oplus R$ (proof of
Theorem~\ref{t:ng}). Recall \cite{NS} that for a self-dual object $V$ the rotation
operator $E_V$ on $\operatorname{Hom}(\mathbf 1,V\otimes V)$ is defined from the duality
and the pivotal structure, and that for $V$ simple it is the scalar $\nu_2(V)\in\{\pm1\}$.

Since $X$ is simple and self-dual, $\operatorname{Hom}(\mathbf 1,X\otimes X)$ is spanned by
a nondegenerate copairing $c$, and $E_X c=\nu_2(X)c$. Because $F$ is a pivotal tensor
functor, it carries the duality and pivotal structure of $X$ to those of $F(X)$, so
$E_{F(X)}F(c)=\nu_2(X)F(c)$. Now
\[
 \operatorname{Hom}(\mathbf 1,F(X)\otimes F(X))=\operatorname{Hom}(\mathbf 1,\mathbf
 1\otimes\mathbf 1)\oplus\operatorname{Hom}(\mathbf 1,R\otimes R),
\]
since $\operatorname{Hom}(\mathbf 1,\mathbf 1\otimes R)=0$, and $E_{F(X)}$ preserves the
two summands, acting by $1$ on the first and by $\nu_2(R)$ on the second. The copairing
$F(c)$ is nondegenerate, so both its components are nonzero. Comparing eigenvalues on
the two components gives $\nu_2(X)=1$ and $\nu_2(X)=\nu_2(R)$.
\end{proof}

The case $\ell=2$ of Theorem~\ref{t:ind} below gives the same value from the modular data.

\begin{lemma}\label{l:hyp}
\begin{enumerate}
\item $\mathcal N_+$, with $\alpha_g=M_{2g}$, satisfies (H1)--(H3), with $\beta(x,y)=e(-xy/n)$.
\item Let $\mathcal G$ satisfy (H1)--(H3), and let $\sigma\in\operatorname{Aut}(\mathbb C)$
  with $\sigma(d(R))=d_+$. Then the Galois conjugate $\mathcal G^\sigma$ satisfies
  (H1)--(H4). In particular this applies to $\mathcal N_+$ with $\sigma(d_-)=d_+$.
\item Every C$^*$ near-group category of type $\Z_n+n$, $n$ even, satisfies (H1)--(H4).
\end{enumerate}
\end{lemma}
\begin{proof}
(1) (H1) and (H2) are Remark~\ref{r:pointed}, and (H3) is Lemma~\ref{l:nu2}.

(2) The dimension $d(R)$ satisfies $d(R)^2=nd(R)+n$, so $d(R)\in\{d_+,d_-\}\subset
\Q(\sqrt{nm})$, and such a $\sigma$ exists. The automorphism of $\Q(\sqrt{nm})$ exchanging
$d_\pm$ extends to an automorphism of $\mathbb C$. The conjugate $\mathcal G^\sigma$ is
defined in Lemma~\ref{l:galois} below. It has the same fusion rules. Properties
(H1)--(H3) are polynomial conditions on the structure constants, so they are preserved,
with $\beta$ replaced by $\sigma\circ\beta$ and $\nu_2(R)=1$ fixed by $\sigma$. The dimension of $R$ in $\mathcal G^\sigma$ is $\sigma(d(R))=d_+$, so
$\dim\mathcal G^\sigma=n+d_+^2=\FPdim\mathcal G^\sigma$.

(3) In the description of \cite[Thm.~1]{EG14}, $\alpha$ is an action of the group $\Z_n$
on the factor, which gives (H1). For $n'=n$ the half-braiding $E_{\alpha_g}$ exists, with
$E_{\alpha_g}(\alpha_h)=\langle g,h\rangle$ \cite[\S4.3]{EG14}. The pairing
$\langle\cdot,\cdot\rangle$ is nondegenerate \cite[Thm.~2(c)]{EG14} and symmetric
(the argument after \cite[(2.55)]{EG14}), which gives (H2). The sign $s$ of
\cite[Thm.~1]{EG14}, defined by $S_0^*\rho(S_0)=s/d_\rho$, is $\nu_2(\rho)$, and $s=1$
\cite[Cor.~5]{EG14}. This is (H3). A C$^*$ fusion category is pseudo-unitary, which is
(H4).
\end{proof}

\subsubsection*{Galois conjugation}
The classification below is proved for a pseudo-unitary category and transported to
$\mathcal G$ by a Galois conjugation. We record what is transported.

Fix representatives $X_i$ of the simple objects of a fusion category $\mathcal G$ over
$\mathbb C$ and bases of the spaces $\operatorname{Hom}(X_k,X_i\otimes X_j)$. Then
$\mathcal G$ is determined up to equivalence by its fusion rules and the matrices $F$ of
its associativity isomorphisms in these bases, a solution of the pentagon equations,
which are polynomial equations with integer coefficients. Two solutions define
equivalent categories exactly when they are related by a permutation of the simple
objects preserving the fusion rules and a change of the bases \cite[Ch.~4]{EGNO}. For
$\sigma\in\operatorname{Aut}(\mathbb C)$, $\mathcal G^\sigma$ is the fusion category with
the same simple objects, fusion rules and bases, and associativity matrices $\sigma(F)$.

\begin{lemma}\label{l:galois}
Let $\mathcal G$ be a fusion category over $\mathbb C$ and
$\sigma\in\operatorname{Aut}(\mathbb C)$.
\begin{enumerate}
\item $\mathcal G^\sigma$ is a fusion category, well defined up to equivalence, and
  $(\mathcal G^\sigma)^{\sigma^{-1}}=\mathcal G$.
\item Applying $\sigma$ to structure constants gives a bijection $Q\mapsto Q^\sigma$
  from algebras in $\mathcal G$ to algebras in $\mathcal G^\sigma$ with the same
  underlying object, which preserves isomorphism, connectedness and separability. Its
  inverse is given by $\sigma^{-1}$.
\item It gives a bijection $\mathcal M\mapsto\mathcal M^\sigma$ from semisimple
  $\mathcal G$-module categories to semisimple $\mathcal G^\sigma$-module categories,
  with the same simple objects and the same action on the Grothendieck group, which
  preserves equivalence and indecomposability. The module category of $Q^\sigma$ is the
  conjugate of that of $Q$, and the internal end of an object of $\mathcal M^\sigma$ is the
  conjugate of its internal end in $\mathcal M$.
\item For a connected separable algebra $Q$, the category of $Q^\sigma$-bimodules in
  $\mathcal G^\sigma$ is $({}_Q\mathcal G_Q)^\sigma$.
\item Applying $\sigma$ to evaluation and coevaluation maps and to a pivotal structure
  of $\mathcal G$ gives the corresponding data for $\mathcal G^\sigma$, and sphericality
  is preserved. The categorical dimensions and the Frobenius--Schur indicators of
  $\mathcal G^\sigma$ are the images under $\sigma$ of those of $\mathcal G$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each structure in question is given, in the chosen bases, by finitely many matrices
over $\mathbb C$ subject to polynomial equations with integer coefficients. Each
relation between two such structures is given by matrices subject to such equations
together with the nonvanishing of determinants. A field automorphism preserves both
kinds of condition, and $\sigma^{-1}$ gives the inverse map. In detail:

(1) $\sigma(F)$ satisfies the pentagon equations, and the triangle equations and rigidity
are of the same kind. If $F$ and $F'$ are related by a permutation and base changes $g$,
then $\sigma(F)$ and $\sigma(F')$ are related by the same permutation and $\sigma(g)$.

(2) An algebra structure on an object $Q=\bigoplus_im_iX_i$ is a pair of morphisms
$\mu:Q\otimes Q\to Q$ and $\eta:\mathbf 1\to Q$, that is, matrices satisfying the
associativity and unit equations, which are polynomial in the entries of $\mu$, $\eta$
and $F$. An isomorphism of algebras is an invertible matrix intertwining the two
structures. Separability is the existence of a $Q$-bimodule map $Q\to Q\otimes Q$
splitting $\mu$, again matrices subject to polynomial equations. Connectedness is the
condition $m_{\mathbf 1}=1$ on the underlying object.

(3) A semisimple module category with simple objects $\mathsf m_a$ is given by
non-negative integers $\dim\operatorname{Hom}(X_i\otimes\mathsf m_a,\mathsf m_b)$ and
matrices of the module associativity constraint in chosen bases, satisfying the mixed
pentagon equations. Equivalences of module categories are given by permutations of the
$\mathsf m_a$ and base changes. Indecomposability is a property of the integers. The
simple $Q$-modules and their module maps are described by matrices satisfying
polynomial equations, as are the structure maps of an internal end, which is
characterised by the adjunction $\operatorname{Hom}(X\otimes\mathsf m,\mathsf m)\cong
\operatorname{Hom}(X,\underline{\operatorname{End}}(\mathsf m))$ and its compatibility with
composition.

(4) A $Q$-bimodule structure on an object, a bimodule map, and the idempotent in
$Y\otimes Y'$ whose image is $Y\otimes_QY'$ are given by matrices satisfying polynomial
equations in the structure constants of $Q$ and $\mathcal G$. So applying $\sigma$ maps
the simple $Q$-bimodules to the simple $Q^\sigma$-bimodules and the associativity
matrices of ${}_Q\mathcal G_Q$ to those of the category of $Q^\sigma$-bimodules.

(5) Evaluation and coevaluation maps are matrices satisfying the rigidity equations. A
pivotal structure is a family of nonzero scalars, one for each simple object once
duality data are fixed, satisfying the equations that express monoidality. Sphericality
is the equality of left and right traces. All of these are polynomial equations in the
structure constants, so they are preserved by $\sigma$. A categorical dimension is the
scalar by which a composite of these maps acts on $\mathbf 1$. A Frobenius--Schur
indicator is the trace of a linear map on a $\operatorname{Hom}$ space whose matrix is
polynomial in the same data. Hence both are transported by $\sigma$.
\end{proof}

All the categories, module categories and algebras considered here can be defined over
$\overline\Q$. A fusion category has finitely many module categories up to equivalence,
and each has structure constants in a number field after a change of bases
\cite{ENO05}. So only the restriction of $\sigma$ to $\overline\Q$ matters, and
Lemma~\ref{l:galois} may be read with $\operatorname{Gal}(\overline\Q/\Q)$ in place of
$\operatorname{Aut}(\mathbb C)$. We use $\operatorname{Aut}(\mathbb C)$ so that algebras
with arbitrary complex structure constants are covered directly.

\subsection{Two orbits}
The first step of the classification is combinatorial. A module category $\mathcal M$
over $\mathcal G$ gives a nimrep, that is, the Grothendieck group of $\mathcal M$
together with the non-negative integer matrices by which the simple objects of
$\mathcal G$ act on it. This subsection determines the nimreps of a near-group fusion
ring that can come from an indecomposable module category. The invertible objects
permute the simple objects of $\mathcal M$. The result is that there are exactly two
orbits, and that the matrix of $R$ is described by three integers $a,b,c$ subject to
the equations \eqref{e:two}. Only the fusion rules and the irrationality of
$\sqrt{\mu^2+4n}$ are used. Many candidates remain. The later subsections use the
associativity data of $\mathcal G$, through (H1)--(H3), to decide which of them are
realised.

The following reduction holds for any near-group fusion rules. Its equations are the
two-orbit case of the equations of Hannah and Ros Camacho \cite[\S3.2]{HRC} for nimreps
(non-negative integer matrix representations, a term introduced in
\cite{BE00}) of near-group fusion rings. We include the spectral argument that
forces two orbits. A nimrep satisfies the usual rigidity condition. The action matrix of $X^*$
is the transpose of that of $X$.

\begin{theorem}\label{t:two}
Let $G$ be a finite group of order $n$, and let $\mathcal G$ have fusion rules $gR=Rg=R$,
$R^2=\bigoplus_{g\in G}g\oplus\mu R$, with $\sqrt{\mu^2+4n}\notin\Q$. Every nonzero
indecomposable semisimple $\mathcal G$-module category has exactly two $G$-orbits of
simple objects. If their sizes are $u,v$, the action of $R$ has constant blocks
\begin{equation}\label{e:NR}
 N_R=\begin{pmatrix}a J_{u,u}&b J_{u,v}\\b J_{v,u}&c J_{v,v}\end{pmatrix},
 \qquad a,c\in\Z_{\ge0},\quad b\in\Z_{>0},
\end{equation}
with $J$ the all-ones matrix, and
\begin{equation}\label{e:two}
 u\mid n,\qquad v\mid n,\qquad ua+vc=\mu,\qquad uv(b^2-ac)=n .
\end{equation}
In particular $uv\mid n$ and the rank is $u+v\le n+1$. Conversely, transitive $G$-sets of
sizes $u,v$ and integers satisfying \eqref{e:two} define an indecomposable
nimrep by \eqref{e:NR}. Whether it lifts to a module category is a separate
question.
\end{theorem}
\begin{proof}
Let $O_1,\dots,O_q$ be the $G$-orbits on the simple objects, of sizes $u_i$, and $P_g$
the permutation matrices of the $g\in G$. The fusion rules give $N_RP_g=P_gN_R=N_R$, so
$N_R$ is constant on each block $O_i\times O_j$, say equal to $a_{ij}$, and rigidity
($R^*=R$) gives $a_{ij}=a_{ji}$. The orbit sizes divide $n$.

On the orthonormal vectors $e_i=u_i^{-1/2}\sum_{x\in O_i}x$, $N_R$ acts by the symmetric
matrix $B_{ij}=\sqrt{u_iu_j}\,a_{ij}$, and $\sum_gP_g$ acts by $nI$. So
$B^2=nI+\mu B$. Hence every eigenvalue of $B$ is $\lambda_\pm=\tfrac12(\mu\pm
\sqrt{\mu^2+4n})$. Since the module category is indecomposable, $B$ is irreducible. It is
nonnegative, so by Perron--Frobenius its largest eigenvalue $\lambda_+$ is simple, and the
remaining $q-1$ eigenvalues equal $\lambda_-$. Then
\[
 \sum_iu_ia_{ii}=\operatorname{tr}B=\lambda_++(q-1)\lambda_-
 =\tfrac12\big(q\mu+(2-q)\sqrt{\mu^2+4n}\big)
\]
is an integer, and since $\sqrt{\mu^2+4n}$ is irrational, $q=2$. With
$a=a_{11},b=a_{12},c=a_{22}$, the trace and determinant of $B$ are $ua+vc=\mu$ and
$uv(ac-b^2)=\lambda_+\lambda_-=-n$, which is \eqref{e:two}. Irreducibility gives $b>0$.
As $b^2-ac$ is a positive integer, $uv\le n$, and $u+v\le uv+1\le n+1$.

Conversely, on the two orbit-constant subspaces, in the bases of orbit sums, $N_R$ acts
by $M=\left(\begin{smallmatrix}ua&vb\\ub&vc\end{smallmatrix}\right)$, with trace $\mu$ and
determinant $-n$, so $M^2=\mu M+nI$. Since $N_R$ has rank at most two with image in the
orbit-constant vectors, this gives $N_R^2=\mu N_R+\sum_gP_g$. The relations
$N_RP_g=P_gN_R=N_R$ and $N_R^{\mathsf t}=N_R$ hold by construction, and $b>0$ gives
indecomposability.
\end{proof}

\begin{corollary}\label{c:filter}
Let $\mathcal G$ be as in \S\ref{s:hyp}. Every connected separable algebra in
$\mathcal G$ has underlying object $\bigoplus_{g\in H}\alpha_g\oplus aR$ with $H\le\Z_n$,
$h=|H|$ and $0\le a\le h$, and there are $t\mid n$, $c\ge0$ and $b>0$ with
\begin{equation}\label{e:filter}
 n\mid ht,\qquad c=t\Big(1-\frac ah\Big),\qquad b^2=ac+\frac{ht}n .
\end{equation}
\end{corollary}
\begin{proof}
Let $Q$ be the algebra. Its regular right module $\mathsf m$ is simple in the module
category $\mathcal G_Q$, since $Q$ is connected, and $Q$ is the internal end of $\mathsf m$.
So the multiplicity of $\alpha_g$ in $Q$ is $\dim\operatorname{Hom}(\alpha_g\mathsf m,
\mathsf m)$, which is $1$ for $g$ in the stabiliser $H$ of $\mathsf m$ and $0$ otherwise,
and the multiplicity of $R$ is $\dim\operatorname{Hom}(R\mathsf m,\mathsf m)$, the diagonal
constant $a$ of \eqref{e:NR}. The orbit of $\mathsf m$ has size $u=n/h$. Let the other
orbit have stabiliser of order $t$, so $v=n/t$. Then \eqref{e:two} with $\mu=n$ reads
$(n/h)a+(n/t)c=n$ and $(n^2/ht)(b^2-ac)=n$, which is \eqref{e:filter}. $c\ge0$ gives
$a\le h$, and $uv\mid n$ gives $n\mid ht$.
\end{proof}

For the two orbit representatives put $x=h+ad_+$ and $y=t+cd_+$, the
Frobenius--Perron dimensions of their internal ends. Then
\begin{equation}\label{e:norm}
 xy=b^2d_+^2,\qquad \operatorname{Nm}_{\Q(d_+)/\Q}(x)=h^2+na(h-a),\qquad
 b^2=\frac{t\big(h^2+na(h-a)\big)}{nh}.
\end{equation}
Indeed $hc+ta=ht$ and $ac+ht/n=b^2$ by \eqref{e:filter}. Expanding $xy$ with
$d_+^2=n(1+d_+)$ gives the first identity, and the norm follows from $d_+d_-=-n$,
$d_++d_-=n$. These identities hold for either root, and are necessary conditions only.

\subsection{Mixed vertices}\label{s:mixed}
From now on let $\mathcal G$ satisfy (H1)--(H3). This subsection puts the structure maps
involving both the $\alpha_g$ and $R$ into a normal form, \eqref{e:strict} below, from
which the bimodules of \S\ref{s:dual} can be computed. We use the endomorphism notation.
For morphisms $f$, $f'$ and objects $V,W$, $f\otimes\mathrm{id}_W$ is written $f$ and
$\mathrm{id}_V\otimes f'$ is written $V(f')$, as for endomorphisms of a factor. By (H1)
and $H^2(\Z_n,\mathbb C^\times)=0$ there are isomorphisms $L_g:\alpha_gR\to R$ which are
coherent, $L_{g+h}=L_g\,\alpha_g(L_h)$, and we use them to identify $\alpha_gR=R$.

\subsubsection*{The bicharacter}
By (H3) there is a symmetric self-duality $S_0:\mathbf 1\to R^2$. Let $U_g:R\to
R\alpha_g$ be the right mate of $L_g$ with respect to $S_0$ and the dualities of the
$\alpha_g$. The half-braiding of (H2) on $R$ is an isomorphism $\alpha_gR\to R\alpha_g$,
that is an element of $\operatorname{Hom}(R,R\alpha_g)=\mathbb CU_g$, so
\[
 z_g(R)=\varphi(g)U_g,\qquad \varphi(g)\in\mathbb C^\times .
\]
Naturality of $z_g$ with respect to $L_h:\alpha_hR\to R$, which is the identity in our
identification, reads $z_g(R)=z_g(\alpha_hR)$. The half-braiding is monoidal,
$z_g(\alpha_hR)=z_g(\alpha_h)\,\alpha_h(z_g(R))=\beta(g,h)\,\alpha_h(z_g(R))$. Hence
$\varphi(g)U_g=\beta(g,h)\varphi(g)\alpha_h(U_g)$, that is
$\alpha_h(U_g)=\beta(g,h)^{-1}U_g$. We put
\[
 \chi(a,j)=\beta(a,j)^{-1}=e(\mathsf m aj/n),
\]
a perfect symmetric bicharacter on $\Z_n$. For $\mathcal N_+$, $\chi(a,j)=e(aj/n)$.

\begin{lemma}\label{l:strict}
There are bases $S_j:\alpha_j\to R^2$ and $T_j:R\to R^2$, $j\in\Z_n$, of the
intertwiner spaces such that
\begin{gather}
 \alpha_a(U_j)=\chi(a,j)U_j,\qquad U_aU_j=U_{a+j},\notag\\
 \alpha_a(S_j)=S_{a+j},\qquad U_aS_j=\chi(a,j)^{-1}S_j,\qquad R(U_a)S_j=S_{j-a},
 \label{e:strict}\\
 \alpha_a(T_j)=\chi(a,j)^{-1}T_j,\qquad U_aT_j=T_{j-a},\qquad
 R(U_a)T_j=\frac{\varphi(j+a)}{\varphi(j)}\,T_{j+a}U_a .\notag
\end{gather}
Moreover $\varphi(g+h)=\varphi(g)\varphi(h)\chi(g,h)$ and $\varphi(g)^2=\chi(g,g)$, so
$\varphi(g)=\varphi(1)^{g^2}$, and $\varphi(1)$ is a primitive $2n$-th root of unity.
\end{lemma}
\begin{proof}
The first identity is the computation above. The mates satisfy $U_gU_h=U_{g+h}$ because
the $L_g$ are coherent and taking mates is functorial.

\emph{The $S_j$.} Put $S_j=\alpha_j(S_0)$, so $\alpha_a(S_j)=S_{a+j}$. The defining property
of the mate gives $U_gS_0=S_0$. Bending both legs of $R$ and using that $S_0$ is
symmetric gives the second mate identity $R(U_g)S_g=S_0$. Applying $\alpha_j$ to
$U_gS_0=S_0$ and using $\alpha_j(U_g)=\chi(j,g)U_g$ gives $U_gS_j=\chi(g,j)^{-1}S_j$.
Applying $\alpha_{j-g}$ to $R(U_g)S_g=S_0$, with $\alpha_{j-g}R=R$, gives
$R(U_g)S_j=S_{j-g}$.

\emph{The $T_j$.} On $V=\operatorname{Hom}(R,R^2)$, of dimension $n$, the operators
$T\mapsto\alpha_g(T)$ and $T\mapsto U_hT$ are representations of $\Z_n$, and
$\alpha_g(U_hT)=\chi(g,h)U_h\alpha_g(T)$. Thus $U_h$ maps the $\psi$-weight space of
$\alpha$ to the $\psi\chi(\cdot,h)$-weight space. As $\chi$ is perfect, $h\mapsto\chi(\cdot,h)$
is a bijection $\Z_n\to\widehat{\Z_n}$, so all $n$ weight spaces have the same dimension,
namely $1$. Choose $T_0$ of trivial weight and put $T_j=U_{-j}T_0$. Then $U_aT_j=T_{j-a}$
and $\alpha_a(T_j)=\chi(a,-j)T_j=\chi(a,j)^{-1}T_j$.

\emph{The function $\varphi$.} A central structure on the unit is a tensor
automorphism of the identity. The trivial universal grading therefore makes the
kernel of the forgetful functor on invertible objects trivial. The central lift
of each $\alpha_g$, if it exists, is consequently unique. Hence the lifts of (H2) satisfy $(\alpha_g,z_g)\otimes
(\alpha_h,z_h)\cong(\alpha_{g+h},z_{g+h})$, and an isomorphism of central lifts of the
simple object $\alpha_{g+h}$ is a scalar, which does not change the half-braiding. So
$z_{g+h}(R)=z_g(R)\,\alpha_g(z_h(R))=\varphi(g)\varphi(h)U_g\alpha_g(U_h)=
\varphi(g)\varphi(h)\chi(g,h)U_{g+h}$. Naturality of $z_g$ at $S_0:\mathbf 1\to R^2$ gives
$S_0=z_g(R^2)\alpha_g(S_0)=\varphi(g)^2R(U_g)U_gS_g$, and the two mate identities
reduce this to $\varphi(g)^2\chi(g,g)^{-1}=1$. By induction $\varphi(g)=\varphi(1)^g
\chi(1,1)^{g(g-1)/2}=\varphi(1)^{g^2}$. Finally $\varphi(1)^2=\chi(1,1)=e(\mathsf m/n)$ with
$\mathsf m$ odd. An $n$-th root of unity $\zeta$ with $\zeta^2=e(\mathsf m/n)$ would give
$2x\equiv\mathsf m\pmod n$ with $n$ even, impossible. So $\varphi(1)$ has order $2n$.

\emph{The last identity.} Naturality of $z_g$ at $T_j:R\to R^2$ gives
$T_j\,\varphi(g)U_g=\varphi(g)^2\,R(U_g)\,U_g\,\alpha_g(T_j)$. Substituting
$\alpha_g(T_j)=\chi(g,j)^{-1}T_j$ and $U_gT_j=T_{j-g}$ and replacing $j$ by $j+g$ gives
$R(U_g)T_j=\varphi(g)\chi(g,j)T_{j+g}U_g=\varphi(j+g)\varphi(j)^{-1}T_{j+g}U_g$.
\end{proof}

The same identities occur in \cite[(46), (47), Lemma~4]{RW26}, derived there from a
finite quantum dilogarithm. Here they follow from (H1)--(H3) alone.

\subsection{The Morita dual for every subgroup}\label{s:dual}
This subsection constructs the module categories and computes their duals. Each
subgroup $H$ of $\Z_n$ gives an algebra $\mathsf A_h$ in $\mathcal G$, the group algebra
of $H$, and hence the module category $\mathcal G_{\mathsf A_h}$ of right
$\mathsf A_h$-modules. The fusion category that acts on the other side of this module
category is the category $\cD_h$ of $\mathsf A_h$-bimodules. By construction it is
categorically Morita equivalent to $\mathcal G$ and has the same double.
Theorem~\ref{t:dual} determines the fusion rules of $\cD_h$ completely. It gives the
simple objects, their dimensions, all products, and the order of the associator of the
pointed part. The answer depends on $h$ only through $s=\gcd(h,n/h)$. For $s=1$ the dual
is again a near-group category. For $s>1$ it has $s^2$ non-invertible simple objects and
a pointed part with nontrivial associator. After the theorem we derive its
consequences. These are the universal grading (Corollary~\ref{c:grading}), the number of
distinct fusion rings (Corollary~\ref{c:rings}), and the identification of the neutral
component with a de-equivariantisation (Proposition~\ref{p:neutral}).

By (H1), for every divisor $h$ of $n$ the subgroup $H=h'\Z_n$ of order $h$ gives a
connected separable algebra
\[
 \mathsf A_h=\bigoplus_{a\in H}\alpha_a,
\]
with multiplication given by the group law. Put
\[
 s=\gcd(h,h'),\qquad t=h/s,\qquad r=n/s^2,\qquad
 \epsilon_h=\begin{cases}0,&r\text{ even},\\ s/2,&r\text{ odd},\end{cases}
\]
and let $\cD_h={}_{\mathsf A_h}\mathcal G_{\mathsf A_h}$ be the category of
$\mathsf A_h$-bimodules, with tensor product $\otimes_{\mathsf A_h}$. Then
$s^2\mid hh'=n$. If $r$ is odd then $s$ is even, since $n=rs^2$ is even. If
$n\equiv2\pmod4$, then $s$ is odd, $r\equiv2\pmod4$, and $\epsilon_h=0$ for every $h$.

\begin{theorem}\label{t:dual}
The fusion category $\cD_h$ has $n$ invertible simple objects $I_{g,l}$,
$(g,l)\in\Z_{h'}\times\Z_h$, and $s^2$ further simple objects $\Upsilon_{x,y}$,
$(x,y)\in\Z_s^2$, of Frobenius--Perron dimension $d_+/s$, with
\begin{align}
 I_{g,l}I_{g',l'}&=I_{g+g',l+l'},\qquad
 I_{g,l}\Upsilon_{x,y}=\Upsilon_{x-l,y-g},\qquad
 \Upsilon_{x,y}I_{g,l}=\Upsilon_{x+g,y+l},\label{e:act}\\
 \Upsilon_{x,y}\Upsilon_{u,v}
 &=\bigoplus_{\substack{g\in\Z_{h'},\,l\in\Z_h\\ g\equiv u-y,\ l\equiv v-x\ (s)}}I_{g,l}
 \ \oplus\ r\bigoplus_{a\in\Z_s}\Upsilon_{a,\,a+\epsilon_h+y+v-x-u}.\label{e:YY}
\end{align}
In particular $\Upsilon_{x,y}^*=\Upsilon_{y,x}$. The associator of the pointed part
$\operatorname{Vec}_{\Z_{h'}\times\Z_h}$ has class of exact order $s$. Each $\cD_h$ is
categorically Morita equivalent to $\mathcal G$, and $Z(\cD_h)\simeq Z(\mathcal G)$.
\end{theorem}

\subsubsection*{Strategy of the proof}
A bimodule is either supported on the $\alpha_g$ or on $R$. The pointed ones are
described by a coset and a character of $H$. An $R$-supported bimodule is $R\otimes V$,
and by \eqref{e:strict} the bimodule axioms reduce to a representation of a twisted group
algebra of $H\times H$ on $V$, with commutator $\chi$. Its irreducibles are counted by the
radical of $\chi|_{H\times H}$. The only product that requires work is
$\Upsilon_{0,0}^2$, where the sign $\varphi(k_0)=(-1)^r$ of \eqref{e:qsign} produces the
shift $\epsilon_h$. The associator of the pointed part is a carry cocycle, whose order
is detected on a cyclic subgroup.

\subsubsection*{The pointed bimodules}
For $g\in\Z_{h'}$, identified with the representatives $0,\dots,h'-1$ of $\Z_n/H$, and
$l\in\Z_h$, let $I_{g,l}$ have underlying object $\bigoplus_{a\in H}\alpha_{g+a}$, left
action given by translation, and right action given by translation multiplied by the
character $\lambda_l$ of $H$, $\lambda_l(h')=e(l/h)$. These are simple bimodules, since
$\operatorname{End}$ of $I_{g,l}$ as a bimodule is $\mathbb C$, and every
$\alpha$-supported bimodule is a sum of them. A simple $\alpha$-supported bimodule is
supported on one coset $g+H$, and the right action of $H$ relative to the left one is a
character of $H$, as $H^2(H,\mathbb C^\times)=0$. So there are $h'h=n$ of them. They are
invertible, with the product in \eqref{e:act}.

\subsubsection*{The $R$-supported bimodules}
An $\mathsf A_h$-bimodule supported on $R$ has underlying object $R\otimes V$ for a vector
space $V$. Its left action $\alpha_aR\otimes V=R\otimes V\to R\otimes V$ is
$\mathrm{id}_R\otimes\mathsf L_a$, with $\mathsf L$ a representation of $H$ on $V$ by
associativity. Its right action $R\alpha_a\otimes V\to R\otimes V$ can be written uniquely
as $U_{-a}\otimes\mathsf R_a$, and associativity, using $U_aU_b=U_{a+b}$, makes
$\mathsf R$ a representation of $H$. The two actions commute exactly when
\begin{equation}\label{e:heis}
 \mathsf L_a\mathsf R_j=\chi(a,j)\,\mathsf R_j\mathsf L_a\qquad(a,j\in H),
\end{equation}
by $\alpha_a(U_j)=\chi(a,j)U_j$. So $R$-supported bimodules are modules over the twisted
group algebra $\mathcal T$ of $H\times H$ with relation \eqref{e:heis}, and bimodule maps
are $\mathcal T$-module maps.

Let $K=\{a\in H:\chi(a,H)=1\}=H\cap H^\perp$ be the radical of $\chi|_{H\times H}$. Since
$\chi$ is perfect, $H^\perp$ is the subgroup of order $n/h=h'$, so $K$ is the subgroup of order
$\gcd(h,h')=s$, generated by $k_0=n/s$. The elements $\mathsf L_a,\mathsf R_a$ with $a\in
K$ are central in $\mathcal T$, and $\mathcal T$ is the direct sum, over the $s^2$ pairs of
characters of $K$ for $\mathsf L_K$ and $\mathsf R_K$, of twisted group algebras of
$(H/K)^2$ with nondegenerate commutator. Each is a full matrix algebra of size
$|H/K|=t$. So there are exactly $s^2$ simple $R$-supported bimodules, each with
$\dim V=t$. We label them $\Upsilon_{x,y}$, $(x,y)\in\Z_s^2$, by
$\mathsf L_{k_0}=e(x/s)$ and $\mathsf R_{k_0}=e(y/s)$. Their Frobenius--Perron dimension in
$\cD_h$ is the dimension of the underlying object divided by $\FPdim\mathsf A_h=h$, that
is $td_+/h=d_+/s$. For trivial central characters one may take, on $\mathbb C^t$,
$\mathsf L_{h'}e_j=\zeta^je_j$ and $\mathsf R_{h'}e_j=e_{j+1}$ with
$\zeta=\chi(h',h')=e(\mathsf mh'/h)$, of order $t$. This is $\Upsilon_{0,0}$.

\subsubsection*{Action of the invertibles}
In $I_{g,l}\otimes_{\mathsf A_h}\Upsilon$ the balancing identifies the summands, and the
result is $R\otimes V$ with actions $\lambda_l(a)^{-1}\mathsf L_a$ and $\chi(g,a)^{-1}
\mathsf R_a$. In $\Upsilon\otimes_{\mathsf A_h}I_{g,l}$ the actions become
$\chi(g,a)\mathsf L_a$ and $\lambda_l(a)\mathsf R_a$. Evaluating at $k_0=th'$, with
$\lambda_l(k_0)=e(lt/h)=e(l/s)$ and $\chi(g,k_0)=e(\mathsf m g/s)$, gives \eqref{e:act}
after replacing the label $g$ by $\mathsf mg$ (for $\mathcal N_+$, $\mathsf m=1$). In particular the invertibles act transitively on the
$\Upsilon$'s, $\Upsilon_{x,y}=I_{-y,-x}\Upsilon_{0,0}$ and $\Upsilon_{0,0}I_{g,l}=
I_{-l,-g}\Upsilon_{0,0}$.

\subsubsection*{The base square}
By the last two identities it suffices to compute $\Upsilon_{0,0}^2$. Its underlying
object is the image in $R^2\otimes V\otimes V$ of the idempotent
\[
 P=\frac1h\sum_{a\in H}U_{-a}\otimes\mathsf R_a\otimes\mathsf L_{-a},
\]
which implements the balancing $R\alpha_a\otimes V\otimes R\otimes V\to R\otimes V\otimes
\alpha_aR\otimes V$. The summands form a representation of $H$, so $P$ is an idempotent.
Decompose $R^2=\bigoplus_jS_j\alpha_j\oplus\bigoplus_jT_jR$ using the bases of
Lemma~\ref{l:strict}.

\emph{Invertible channels.} On the channel $S_j$, $U_{-a}$ acts by $\chi(-a,j)^{-1}=
\chi(a,j)$, so $P$ restricts to $P_j=\frac1h\sum_{a\in H}\chi(a,j)\mathsf R_a\otimes
\mathsf L_{-a}$ on $V\otimes V$. The subgroup $K$ acts on $V\otimes V$ through
$\mathsf R_a\otimes\mathsf L_{-a}$ trivially (both central characters are trivial for
$\Upsilon_{0,0}$), so $P_j=0$ unless $\chi(\cdot,j)$ is trivial on $K$, that is
$s\mid j$. For $s\mid j$, $H/K$ acts on $V\otimes V=\mathbb C^{t^2}$ by $t$ copies of its
regular representation, so $P_j$ has rank $t$. On $\operatorname{im}P_j$ the left and
right outer actions differ by $\mathsf D_a=\mathsf L_{-a}\otimes\mathsf R_a$. This is
trivial on $K$, and for $a\notin K$
\[
 \operatorname{Tr}(\mathsf D_aP_j)=\frac1h\sum_{c\in H}\chi(c,j)
 \operatorname{Tr}(\mathsf L_{-a}\mathsf R_c)\operatorname{Tr}(\mathsf R_a\mathsf L_{-c})=0,
\]
because a product $\mathsf L_x\mathsf R_y$ of the Weyl matrices has nonzero trace only
when $x,y\in K$. So each character of $H$ trivial on $K$ occurs once, and the pointed part
of $\Upsilon_{0,0}^2$ is $\bigoplus_{g\equiv l\equiv0\,(s)}I_{g,l}$.

\emph{Channels through $R$.} On the channels $T_jR$, \eqref{e:strict} shows that the
balancing moves $T_j$ to $T_{j-a}$, so it permutes the $n$ channels in the $h'$ cosets
$j+H$, and on each coset leaves a multiplicity space of dimension $t^2$. The left and
right outer actions of $K$ on it are the characters $k\mapsto\chi(k,j)^{-1}$ and
$k\mapsto\varphi(k)\chi(k,j)^{-1}$. The factor $\varphi(k)$ comes from moving $U_{-k}$ past
$T_j$ with $R(U_{-k})T_j=\varphi(j-k)\varphi(j)^{-1}T_{j-k}U_{-k}$, and the internal
matrices are unchanged by $K$, which is central. The value at the generator is
\begin{equation}\label{e:qsign}
 \varphi(k_0)=\varphi(1)^{k_0^2}=e\Big(\frac{\tilde{\mathsf m}\,n^2}{2ns^2}\Big)=
 e\Big(\frac{\tilde{\mathsf m}r}2\Big)=(-1)^r ,
\end{equation}
where $\varphi(1)=e(\tilde{\mathsf m}/2n)$ with $\tilde{\mathsf m}$ odd by
Lemma~\ref{l:strict}. So on each coset the two central characters differ by $(-1)^r$ at
$k_0$, that is by the shift $\epsilon_h$ in the label. The output is a sum of
$\Upsilon_{x,x+\epsilon_h}$. Each $x\in\Z_s$ occurs on $h'/s$ cosets, each contributing
$t^2/t=t$ copies, so with multiplicity $(h'/s)t=hh'/s^2=r$. We have shown
\begin{equation}\label{e:base}
 \Upsilon_{0,0}^2=\bigoplus_{g\equiv l\equiv0\,(s)}I_{g,l}\ \oplus\
 r\bigoplus_{a\in\Z_s}\Upsilon_{a,a+\epsilon_h}.
\end{equation}
Multiplying by invertibles on both sides gives \eqref{e:YY}, and the unit occurs in
$\Upsilon_{x,y}\Upsilon_{u,v}$ exactly when $(u,v)=(y,x)$, so
$\Upsilon_{x,y}^*=\Upsilon_{y,x}$. As a check, $\FPdim\cD_h=n+s^2(d_+/s)^2=n+d_+^2=
\FPdim\mathcal G$.

\subsubsection*{The pointed associator}
Multiplication of the $I$'s uses the carry of the representatives, namely
$g'+g''=\{g'+g''\}+h'c(g',g'')$ with $\{\cdot\}\in\{0,\dots,h'-1\}$ and $c\in\{0,1\}$.
Comparing the two balanced multiplication maps $(I_{g,l}I_{g',l'})I_{g'',l''}\to
I_{g,l}(I_{g',l'}I_{g'',l''})$ gives the associator
\begin{equation}\label{e:omega}
 \omega\big((g,l),(g',l'),(g'',l'')\big)=e\Big(\frac lh\,c(g',g'')\Big).
\end{equation}
\emph{Upper bound.} $\omega^h=1$. For the cochain $f((g,l),(g',l'))=e(lg'/h)$, the
inhomogeneous coboundary is
\[
 df(x,y,z)=\frac{f(y,z)f(x,y+z)}{f(x+y,z)f(x,y)}=e\Big(\frac{l'g''+l\{g'+g''\}-(l+l')g''
 -lg'}h\Big)=\omega(x,y,z)^{-h'},
\]
for $x=(g,l)$, $y=(g',l')$, $z=(g'',l'')$. So $[\omega]^h=[\omega]^{h'}=1$, and the order
of $[\omega]$ divides $s$.

\emph{Lower bound.} For a $3$-cocycle $\omega$ on a cyclic group $\langle z\rangle$ of
order $N$, the product $I(\omega)=\prod_{j=0}^{N-1}\omega(z,jz,z)$ is $1$ for a
coboundary. For $\omega=dF$ it is $\prod_jF(jz,z)F(z,(j+1)z)/(F((j+1)z,z)F(z,jz))=1$ by
reindexing $j\mapsto j+1$. Restrict $\omega$ to $\langle z\rangle$, $z=(1,1)$, of order
$N=\operatorname{lcm}(h,h')=hh'/s$. Since the first argument $z$ has $l=1$,
\eqref{e:omega} gives $\omega(z,jz,z)=e\big(c(\{j\},1)/h\big)$, and the carry
$c(\{j\},1)$ is $1$ exactly when $\{j\}=h'-1$, which happens for $N/h'$ values of
$j\in\{0,\dots,N-1\}$. So $I(\omega)=e\big(N/(hh')\big)=e(1/s)$, of order $s$, and
$[\omega]$ has order exactly $s$.

Finally, $\mathsf A_h$ is connected and separable, so $\cD_h$ is the dual of $\mathcal G$
with respect to the module category $\mathcal G_{\mathsf A_h}$, hence categorically Morita
equivalent to $\mathcal G$, and $Z(\cD_h)\simeq Z(\mathcal G)$ \cite{Sch01}. This proves
Theorem~\ref{t:dual}.

\begin{corollary}\label{c:grading}
The universal grading group of $\cD_h$ is $\Z_s$, with $\deg I_{g,l}=g-l$ and
$\deg\Upsilon_{x,y}=x-y+\epsilon_h$ modulo $s$. The adjoint subcategory has cyclic group
of invertibles of order $n/s$, generated by $I_{1,1}$, non-invertible simples
$\Upsilon_{a,a+\epsilon_h}$, $a\in\Z_s$, and rank $n/s+s$.
\end{corollary}
\begin{proof}
The degrees are additive on \eqref{e:act}, and on \eqref{e:YY} because $2\epsilon_h\equiv0
\pmod s$. Every degree occurs, so this is a faithful $\Z_s$-grading. The adjoint
subcategory is generated by the $XX^*$, $X$ simple. For invertible $X$ this is $\mathbf 1$,
and $\Upsilon_{x,y}\Upsilon_{x,y}^*$ is a translate of \eqref{e:base}, whose simple
summands are $I_{g,l}$ with $g\equiv l\equiv0\pmod s$ and the neutral
$\Upsilon_{a,a+\epsilon_h}$. Products of the neutral $\Upsilon$'s give, by \eqref{e:YY},
all $I_{g,l}$ with $g\equiv l\pmod s$. This subgroup has order $n/s$ and is generated by
$(1,1)$. So the adjoint subcategory is the whole neutral component, and the grading is
universal.
\end{proof}

Let $n=4k$. For $h=2$, so $s=2$ and $r=k$, the adjoint subcategory has rank $2k+2$, invertibles
$\Z_{2k}$ and two non-invertibles $x=\Upsilon_{0,\epsilon_2}$, $y=\Upsilon_{1,1+\epsilon_2}$
of dimension $d_+/2$, with $xx^*=\bigoplus_{j\text{ even}}I_{j,j}\oplus k\,x\oplus k\,y$, and
$x$ is self-dual exactly when $k$ is even. For $\mathcal G=\mathcal N_+$ this subcategory
is equivalent to $\cD$, by Proposition~\ref{p:neutral} below. So these are the fusion
rules of $\cD$ for every $k$, in agreement with Theorem~\ref{t:double}(3),
Lemma~\ref{l:xdual} and, for $k\le7$, Proposition~\ref{p:D}(3) under
$g_\lambda\leftrightarrow I_{\lambda,\lambda}$. For $n=4\nu^2$ and $h=2\nu$, so $s=2\nu$,
$r=1$ and $\epsilon_h=\nu$, the adjoint subcategory is equivalent to $\mathcal F_\nu$, by
the same proposition, with $\rho=\Upsilon_{0,\nu}$ and $\alpha_g=I_{g,g}$. This holds
for every $\nu\ge1$, and it is the source of the fusion rules in
Theorem~\ref{t:square}(2).

\begin{corollary}\label{c:rings}
The fusion rings of the $\cD_h$ are determined by $s$, and distinct values of $s$ with
$s^2\mid n$ give distinct rings, of rank $n+s^2$. Hence there are at least
$\prod_{p^e\parallel n}(\lfloor e/2\rfloor+1)$ pairwise inequivalent fusion categories
whose double is braided equivalent to $Z(\mathcal G)$.
\end{corollary}
\begin{proof}
The invertible group $\Z_{h'}\times\Z_h$ is abstractly $\Z_{n/s}\times\Z_s$. Working one
prime at a time, interchange the two coordinates where needed so that the larger cyclic
$p$-factor comes first, and make the same interchange on the two coordinates of the
$\Upsilon$'s. This interchange commutes with the swap in \eqref{e:act}, preserves the
diagonal, and replaces $\epsilon_h$ by $-\epsilon_h=\epsilon_h$. So
\eqref{e:act}--\eqref{e:YY} depend, up to based isomorphism, only on $n$ and $s$. Every $s$
with $s^2\mid n$ occurs, for $h=s$, and the ranks $n+s^2$ differ. The number of such $s$
is the displayed product.
\end{proof}

For $s=1$ the duals are again near-group categories $\Z_n+n$. For $\mathcal G=\mathcal
N_+$ and $n>2$ they are all equivalent to $\mathcal N_+$ (Theorem~\ref{t:selfdual}).

\subsubsection*{The neutral component as a de-equivariantisation}
Let $h^2\mid n$, and let $H=h'\Z_n$ be the subgroup of order $h$. Then $s=\gcd(h,h')=h$.
For $a=h'i$ and $b=h'j$ in $H$, $\beta(a,b)=e(-\mathsf m\,h'^2ij/n)=e(-\mathsf m\,ij\,n/h^2)
=1$. So the central lifts $(\alpha_a,z_a)$, $a\in H$, of (H2) braid trivially with each
other. As in the proof of Lemma~\ref{l:strict}, $(\alpha_a,z_a)\otimes(\alpha_b,z_b)\cong
(\alpha_{a+b},z_{a+b})$, so the multiplication of $\mathsf A_h$ is a morphism in
$Z(\mathcal G)$ for the half-braiding $z_{\mathsf A}=\bigoplus_{a\in H}z_a$, and
$(\mathsf A_h,z_{\mathsf A})$ is a commutative algebra in $Z(\mathcal G)$, that is,
$\mu\circ z_{\mathsf A}(\mathsf A_h)=\mu$, because $z_a(\alpha_b)=\beta(a,b)=1$. The
\emph{de-equivariantisation} of $\mathcal G$ by $H$ is the category
$\mathcal Q_h=\mathcal G_{\mathsf A_h}$ of right $\mathsf A_h$-modules, with the tensor
product $\otimes_{\mathsf A_h}$ defined through this central structure \cite{DGNO,DMNO}.
For $\mathcal G=\mathcal N_+$ this is the category $\mathcal Q_h$ of \S\ref{s:fs}. In
particular $\mathcal Q_2=\cD$ for $n=4k$ and $\mathcal Q_{2\nu}=\mathcal F_\nu$ for
$n=4\nu^2$.

\begin{proposition}\label{p:neutral}
Let $\mathcal G$ satisfy {\rm(H1)--(H3)} and let $h^2\mid n$. Then $\mathcal Q_h$ is
tensor equivalent to the adjoint subcategory of $\cD_h$, that is to the neutral component
of its universal grading. In particular, for $\mathcal G=\mathcal N_+$ and $n=4k$, the
neutral component of $\cD_2$ is equivalent to $\cD$, and for $n=4\nu^2$ the neutral
component of $\cD_{2\nu}$ is equivalent to $\mathcal F_\nu$.
\end{proposition}
\begin{proof}
\emph{Strategy.} A right module over a commutative central algebra is a bimodule, the
left action being the right action composed with the half-braiding. This embeds
$\mathcal Q_h$ in $\cD_h$ as a fusion subcategory. It contains a non-invertible simple
object, hence the adjoint subcategory, and the two have the same dimension.

\emph{The embedding.} Write $\mathsf A=\mathsf A_h$, $z=z_{\mathsf A}$ and $\mu$ for the
multiplication. For a right $\mathsf A$-module $(M,r)$ put
$l_M=r\circ z(M):\mathsf A\otimes M\to M\otimes\mathsf A\to M$. We use that $z$ is natural,
that $z(M\otimes N)=(1_M\otimes z(N))(z(M)\otimes1_N)$, and that $\mu$ is a morphism in
$Z(\mathcal G)$, that is $z(M)(\mu\otimes1_M)=(1_M\otimes\mu)(z(M)\otimes1)(1\otimes z(M))$.
\begin{itemize}
\item $l_M$ is a left action. On one hand $l_M(\mu\otimes1)=r(1\otimes\mu)(z(M)\otimes1)(1
  \otimes z(M))$. On the other, by naturality of $z$ at $r$,
  $l_M(1\otimes l_M)=r\,z(M)(1\otimes r)(1\otimes z(M))=r(r\otimes1)\,z(M\otimes\mathsf A)
  (1\otimes z(M))=r(1\otimes\mu)(1\otimes z(\mathsf A))(z(M)\otimes1)(1\otimes z(M))$, and
  $\mu\,z(\mathsf A)=\mu$.
\item The two actions commute. In the same way
  $l_M(1\otimes r)=r(r\otimes1)z(M\otimes\mathsf A)=r(1\otimes\mu z(\mathsf A))(z(M)\otimes1)
  =r(r\otimes1)(z(M)\otimes1)=r(l_M\otimes1)$.
\item A map of right modules $f:M\to N$ satisfies $f\,l_M=l_N(1\otimes f)$, by naturality
  of $z$ at $f$. So $\Phi:(M,r)\mapsto(M,l_M,r)$ is a functor $\mathcal Q_h\to\cD_h$ which
  is bijective on morphism spaces.
\item On $M\otimes_{\mathsf A}N$ the left action $l_M\otimes1$ of the tensor product of
  bimodules agrees with the one defined by $\Phi$. The latter is
  $(1\otimes r_N)\,z(M\otimes N)=(1\otimes l_N)(z(M)\otimes1)$, and
  $1\otimes l_N=r_M\otimes1$ on $M\otimes_{\mathsf A}N$. The tensor product of
  $\mathcal Q_h$ is by definition that of the bimodules $\Phi(M)$, so $\Phi$ is a tensor
  functor, and $\Phi(\mathsf A)$ is the unit, as $l_{\mathsf A}=\mu\,z(\mathsf A)=\mu$.
\end{itemize}
Since $\Phi$ is fully faithful, it maps simple objects to simple objects, and its
essential image $\mathcal K$ is a full subcategory of $\cD_h$ closed under tensor
products and direct summands, that is, a fusion subcategory. Its Frobenius--Perron dimension is
that of $\mathcal Q_h$, which is $\FPdim\mathcal G/\FPdim\mathsf A=(n+d_+^2)/h$
\cite[Lemma~3.11]{DMNO}.

\emph{The image.} $(n+d_+^2)/h$ is irrational, so $\mathcal K$ is not pointed and contains
some $\Upsilon_{x,y}$. Then it contains $\Upsilon_{x,y}\Upsilon_{x,y}^*$, hence, by the
proof of Corollary~\ref{c:grading}, every neutral $\Upsilon_{a,a+\epsilon_h}$ and all
their products, that is the whole adjoint subcategory $(\cD_h)_{\rm ad}$. By
Corollary~\ref{c:grading} the universal grading is by $\Z_s$ and is faithful, so
$\FPdim(\cD_h)_{\rm ad}=\FPdim\cD_h/s=(n+d_+^2)/h$, as $s=h$. A fusion subcategory
containing another of the same Frobenius--Perron dimension equals it. So
$\mathcal K=(\cD_h)_{\rm ad}$.

The last statement follows from the identifications $\mathcal Q_2=\cD$
(Theorem~\ref{t:double}(3), where the de-equivariantisation is by the central lift
$a_{n/2}=[J,0]$ of $M_n$, the unique central lift of that object) and
$\mathcal Q_{2\nu}=\mathcal F_\nu$ (Theorem~\ref{t:square}).
\end{proof}

The orbit matrix of $\mathcal G_{\mathsf A_h}$ (Theorem~\ref{t:complete} below) is
$\left(\begin{smallmatrix}0&h\\h'&n\end{smallmatrix}\right)$, and
$\operatorname{coker}\left(\begin{smallmatrix}0&h\\h'&n\end{smallmatrix}\right)\cong
\Z_s\times\Z_{n/s}$ by its Smith normal form, the abstract invertible group of $\cD_h$.

\subsection{Arbitrary module categories}
The previous subsection produced $\tau(n)$ module categories. This subsection proves
that there are no others, and draws the consequences. The argument has three stages.

First, the nimrep of an arbitrary indecomposable module category is restricted. The
Heisenberg relation of \S\ref{s:mixed} forces the multiplicities in
Theorem~\ref{t:two} to be divisible by explicit integers (Lemma~\ref{l:div}). This
reduces the possibilities to the integer points on a conic, one family for each divisor
$h$ of $n$ (Theorem~\ref{t:conic}). The two end points of each family are realised by
the module categories of \S\ref{s:dual}. The interior points are not excluded by the
fusion rules.

Secondly, the interior points are excluded. Here we use positivity of dimensions, which
is available after a Galois conjugation. It enters through two results on algebras in
graded pseudo-unitary categories (Lemma~\ref{l:homdim} and Corollary~\ref{c:neutral}) and
a row-norm identity in the dual category $\cD_h$ (Lemma~\ref{l:rownorm}). The outcome is
the classification of module categories, dual categories and connected separable
algebras (Theorem~\ref{t:complete}), and of the Lagrangian algebras in the double
(Corollary~\ref{c:lagr}).

Thirdly, for the category $\mathcal N_+$ we decide which of the dual categories $\cD_h$
are equivalent to each other (Theorems~\ref{t:selfdual} and~\ref{t:classes}). The
subsection ends with the module functors between the module categories
(Theorem~\ref{t:functors}).

\begin{lemma}\label{l:div}
Let $\mathsf m_i,\mathsf m_j$ be simple objects of a semisimple $\mathcal G$-module
category, with stabilisers $H_i,H_j\le\Z_n$ of orders $h_i,h_j$. Then
\[
 \frac{h_ih_j}{\gcd(n,h_ih_j)}\ \Big|\ \dim\operatorname{Hom}(R\mathsf m_i,\mathsf m_j).
\]
\end{lemma}
\begin{proof}
Choose isomorphisms $\ell^i_a:\alpha_a\mathsf m_i\to\mathsf m_i$, $a\in H_i$. They can be
chosen coherent, $\ell^i_{a+b}=\ell^i_a\,\alpha_a(\ell^i_b)$, because the obstruction is a
class in $H^2(H_i,\mathbb C^\times)=0$. Do the same for $j$. On $V_{ij}=\operatorname{Hom}
(R\mathsf m_i,\mathsf m_j)$ define
\[
 \Pi_a(f)=f\circ R(\ell^i_a)\circ(U_a)_{\mathsf m_i}\quad(a\in H_i),\qquad
 \Omega_b(f)=\ell^j_b\circ\alpha_b(f)\quad(b\in H_j),
\]
where $(U_a)_{\mathsf m_i}:R\mathsf m_i\to R\alpha_a\mathsf m_i$. The first is a
representation of $H_i$. Moving $R(\ell^i_{a'})$ through $U_a$ turns it into
$R(\alpha_a(\ell^i_{a'}))$, and then $U_aU_{a'}=U_{a+a'}$ and coherence of $\ell^i$ give
$\Pi_a\Pi_{a'}=\Pi_{a+a'}$. The second is a representation of $H_j$ by
coherence of $\ell^j$. Since $\alpha_b(U_a)=\chi(b,a)U_a$,
\[
 \Omega_b\Pi_a=\chi(b,a)\,\Pi_a\Omega_b .
\]
Decompose $V_{ij}$ into common weight spaces of the operators $\Omega_b$,
indexed by $\widehat{H_j}$. Each
$\Pi_a$ maps the $\psi$-weight space isomorphically onto the
$\psi\chi(\cdot,a)|_{H_j}$-weight space. So the image $\Gamma$ of $H_i\to\widehat{H_j}$,
$a\mapsto\chi(\cdot,a)|_{H_j}$, acts freely by translation, all weight spaces in a
$\Gamma$-orbit have the same dimension, and $|\Gamma|$ divides $\dim V_{ij}$. With
$\chi(a,b)=e(\mathsf m ab/n)$ and generators $n/h_i$, $n/h_j$, the image of the generator
of $H_i$ is $b\mapsto e(\mathsf m\,b/h_i)$ restricted to $(n/h_j)\Z_n$, a character of order
$h_ih_j/\gcd(n,h_ih_j)$. This is $|\Gamma|$.
\end{proof}

\begin{theorem}\label{t:conic}
An indecomposable semisimple $\mathcal G$-module category has stabilisers of orders $h$ and
$h'$, for some $h\mid n$. With $s,r$ as in \S\ref{s:dual}, its constants in \eqref{e:NR}
are, for some integer $j$,
\begin{equation}\label{e:conic}
 a=\frac hs\,j,\qquad c=\frac{h'}s(s-j),\qquad b^2=1+rj(s-j),\qquad 0\le j\le s .
\end{equation}
Its rank is $h+h'$. If $j=0$ it is equivalent to $\mathcal G_{\mathsf A_h}$, and if $j=s$
to $\mathcal G_{\mathsf A_{h'}}$.
\end{theorem}
\begin{proof}
By Theorem~\ref{t:two} there are two orbits. Let their stabilisers have orders $h$ and $t$,
so the orbit sizes are $u=n/h$, $v=n/t$, and $uv\mid n$ gives $n\mid ht$. Put
$\mathsf q=ht/n$. Then $uv(b^2-ac)=n$ reads $b^2-ac=\mathsf q$.

Apply Lemma~\ref{l:div}. For one simple in each orbit, $\dim\operatorname{Hom}(R\mathsf
m_i,\mathsf m_j)=b$ and $ht/\gcd(n,ht)=ht/n=\mathsf q$, so $\mathsf q\mid b$. For two
simples in the first orbit, $\Delta_h=h^2/\gcd(n,h^2)$ divides $a$, and similarly
$\Delta_t=t^2/\gcd(n,t^2)$ divides $c$. Now
\[
 \Delta_h\Delta_t=\mathsf q^2\,\frac{n^2}{\gcd(n,h^2)\gcd(n,t^2)},
\]
and both gcds divide $n$, so $\mathsf q^2\mid\Delta_h\Delta_t\mid ac$. With $\mathsf
q^2\mid b^2$ this gives $\mathsf q^2\mid b^2-ac=\mathsf q$, so $\mathsf q=1$, $t=h'$, and
$u=h'$, $v=h$. The rank is $h+h'$.

Now $\gcd(n,h^2)=h\gcd(h',h)=hs$, so $\Delta_h=h/s$, and likewise $\Delta_t=h'/s$. Write
$a=(h/s)j$ and $c=(h'/s)j'$. The trace equation $ua+vc=n$ becomes
$(n/s)(j+j')=n$, so $j'=s-j$, and $j,j'\ge0$. The determinant equation becomes
$b^2=1+ac=1+(hh'/s^2)j(s-j)=1+rj(s-j)$.

If $j=0$ then $a=0$, so the internal end of a simple object $\mathsf m$ of the first orbit
is $Q=\bigoplus_{g\in H}\alpha_g$, $H$ its stabiliser. Its multiplication has
components $\alpha_g\alpha_{g'}\to\alpha_{g+g'}$, which are nonzero because they correspond
to composites of the isomorphisms $\alpha_g\mathsf m\cong\mathsf m$. So $Q$ is a twisted
group algebra of $H$, with a $2$-cocycle that is a coboundary since $H$ is cyclic. Hence
$Q\cong\mathsf A_h$. As a module category is equivalent to the category of modules over
the internal end of any nonzero object \cite[\S7.10]{EGNO}, it is $\mathcal G_{\mathsf
A_h}$. If $j=s$ then $c=0$, and the same argument for the second orbit gives $\mathcal
G_{\mathsf A_{h'}}$.
\end{proof}

Equivalently, \eqref{e:conic} is the positive definite equation
\[
 4b^2+r(2j-s)^2=n+4 .
\]
For $n=4k$ and even $s$ this is $b^2+r(j-s/2)^2=k+1$. For $n=4k$ and odd $s$, $4\mid r$ and it is
$b^2+(r/4)(2j-s)^2=k+1$. Neither the divisibility lemma nor this reduction uses
positivity. The remaining step excludes $0<j<s$. It uses positivity, through the
following lemma.

\begin{lemma}\label{l:homdim}
Let $\mathcal E=\bigoplus_{g\in\Gamma}\mathcal E_g$ be a graded pseudo-unitary fusion
category and $Q=\bigoplus_gQ_g$ a connected separable algebra in $\mathcal E$. Then $Q_e$
is connected and separable, and $\FPdim Q_g=\FPdim Q_e$ whenever $Q_g\ne0$.
\end{lemma}
\begin{proof}
Give $\mathcal E$ its canonical spherical structure, with positive dimensions. Then the
regular module category of $Q$ carries a module trace, and internal-end reconstruction
makes $Q$ a special symmetric Frobenius algebra \cite[Prop.~5.8, Thm.~6.6]{Sc13}. We
normalise its counit $\epsilon$ so that $\epsilon\eta=1$, $\eta$ the unit.

The form $\epsilon\circ\mu:Q\otimes Q\to\mathbf 1$, $\mu$ the multiplication, is
nondegenerate. As $\epsilon$ is supported on $Q_e$ and $\mu$ is graded, it pairs $Q_g$ only
with $Q_{g^{-1}}$. In particular it is nondegenerate on $Q_e$. So $Q_e$, which is a
subalgebra containing the unit, is a symmetric Frobenius algebra, and it is connected
since $\operatorname{Hom}(\mathbf 1,Q_e)\subseteq\operatorname{Hom}(\mathbf 1,Q)=\mathbb C$.
For its coproduct $\Delta_e$, the map $\mu_e\Delta_e$ is a $Q_e$-bimodule endomorphism of
$Q_e$, hence a scalar (it is determined by its value on the unit, and
$\operatorname{Hom}(\mathbf 1,Q_e)=\mathbb C$). Call it $\lambda$. Composing with
$\epsilon$ and $\eta$ gives $\lambda=\lambda\,\epsilon\eta=\epsilon\mu_e\Delta_e\eta$.
Put $D=Q_e$, $p=\epsilon\mu_e$ and $c_0=\Delta_e\eta$. Write
$\operatorname{ev}_D:D^\vee\otimes D\to\mathbf 1$ and
$\operatorname{coev}_D:\mathbf 1\to D\otimes D^\vee$ for the left duality maps,
and let $\widetilde{\operatorname{ev}}_D:D\otimes D^\vee\to\mathbf 1$ be the
right evaluation from the pivotal structure. Nondegeneracy gives an
isomorphism $f:D\to D^\vee$ with $p=\operatorname{ev}_D(f\otimes 1_D)$.
The Frobenius duality gives $c_0=(1_D\otimes f^{-1})\operatorname{coev}_D$.
Symmetry of the pairing means that
$p=\widetilde{\operatorname{ev}}_D(1_D\otimes f)$ as well. Consequently
\[
 \lambda=p\,c_0=\widetilde{\operatorname{ev}}_D\operatorname{coev}_D
 =\operatorname{tr}_{\rm sph}(1_D)=\FPdim D>0 ,
\]
where the last equality uses the canonical spherical structure. Hence
$\Delta_e/\FPdim Q_e$ splits $\mu_e$ and $Q_e$ is separable.

Now regard $Q$ as an algebra in $\mathcal K={}_{Q_e}\mathcal E_{Q_e}$. It is a
$Q_e$-bimodule, and its multiplication factors through $Q\otimes_{Q_e}Q$ by associativity.
It is connected and separable there (a splitting of $\mu$ descends through the projection
$Q\otimes Q\to Q\otimes_{Q_e}Q$), and its degree-$e$ part $Q_e$ is the unit of $\mathcal K$.
Let $X$ be a simple summand of $Q_g$ in $\mathcal K$, $g\ne e$, and $F(X)=X\otimes_{Q_e}Q$
the free module. By adjunction and the grading,
\[
 \operatorname{End}_Q(F(X))\cong\operatorname{Hom}_{\mathcal K}(X,X\otimes_{Q_e}Q)
 =\operatorname{Hom}_{\mathcal K}(X,X\otimes_{Q_e}Q_e)=\mathbb C,
\]
since $X\otimes_{Q_e}Q_{g'}$ has degree $gg'$, so only $g'=e$ contributes. So $F(X)$ is
simple, and the nonzero map $F(X)\to Q$ adjoint to the inclusion $X\to Q$ is an isomorphism
of $Q$-modules. Consequently $\operatorname{Hom}_{\mathcal K}(X,Q)\cong
\operatorname{Hom}_Q(F(X),Q)\cong\operatorname{End}_Q(Q)=\mathbb C$, so $X$ occurs in $Q_g$
once. If $X'$ is another simple summand of $Q_g$, then $F(X')\cong Q\cong F(X)$, while by
the same degree argument $\operatorname{Hom}_Q(F(X),F(X'))\cong\operatorname{Hom}_{\mathcal
K}(X,X')=0$, a contradiction. So $Q_g=X$ is simple in $\mathcal K$. Taking
$\FPdim_{\mathcal K}$ of $X\otimes_{Q_e}Q\cong Q$ gives $\FPdim_{\mathcal K}(X)=1$. Since
$\FPdim_{\mathcal K}(Y)=\FPdim_{\mathcal E}(Y)/\FPdim Q_e$ for $Q_e$-bimodules $Y$
\cite[\S7.16]{EGNO}, $\FPdim_{\mathcal E}Q_g=\FPdim Q_e$.
\end{proof}

\begin{corollary}\label{c:neutral}
If every non-invertible simple object of a graded pseudo-unitary fusion category $\mathcal
E$ has the same irrational Frobenius--Perron dimension $u$, a connected separable algebra
in $\mathcal E$ whose only invertible summand is the unit lies in $\mathcal E_e$.
\end{corollary}
\begin{proof}
Its neutral component has dimension $1+a_eu$ and a component of degree $g\ne e$ has
dimension $a_gu$, for integers $a_e,a_g\ge0$. If $a_g\ne0$, Lemma~\ref{l:homdim} gives
$1+a_eu=a_gu$, so $u=1/(a_g-a_e)$ would be rational.
\end{proof}

\begin{lemma}\label{l:rownorm}
Let $\mathcal G$ satisfy (H1)--(H4), and let $\mathcal E_h=(\cD_h)_{\rm ad}$. A connected
separable algebra in $\mathcal E_h$ whose pointed part is the unit has underlying object
$\mathbf 1$ or $\mathbf 1\oplus\bigoplus_{i\in\Z_s}\Xi_i$, where
$\Xi_i=\Upsilon_{i,i+\epsilon_h}$.
\end{lemma}

\subsubsection*{Strategy}
In the neutral component the non-invertibles are permuted transitively by the cyclic
group of invertibles, whose associator has exact order $s$. The two-orbit argument
applies again. The associator forces the second orbit to have size exactly $s$, which
reduces the module category to a single parameter $A$. Then the fusion rule for
$\Xi_0\Xi_0^*$, read on the diagonal of the action matrix, gives an identity between sums
of squares of nonnegative integers that leaves no room for $0<A<s$.

\begin{proof}
Put $s'=n/s=sr$ and $\gamma_j=I_{j,j}$, $j\in\Z_{s'}$. By Theorem~\ref{t:dual} and
Corollary~\ref{c:grading},
\begin{gather}
 \gamma_j\Xi_i=\Xi_{i-j},\quad \Xi_i\gamma_j=\Xi_{i+j},\quad
 \Xi:=\bigoplus_{i\in\Z_s}\Xi_i=\Xi^*,\notag\\
 \Xi^2=s\bigoplus_{j\in\Z_{s'}}\gamma_j\oplus n\Xi,\qquad
 \Xi_0\Xi_0^*=\bigoplus_{j\equiv0\,(s)}\gamma_j\oplus r\Xi .\label{e:neutral}
\end{gather}
\emph{The associator.} The pointed part of $\mathcal E_h$ is
$\operatorname{Vec}_{\Z_{s'}}^\omega$, with $\omega$ the restriction of \eqref{e:omega} to
$\langle(1,1)\rangle$. By the proof of Theorem~\ref{t:dual} its class has exact order $s$.
Under $H^3(\Z_{s'},\mathbb C^\times)\cong\Z/s'$, given by $I$ of that proof, it has a
parameter $p$ of order $s$, so $\gcd(p,s')=s'/s=r$. Write $p=rw$ with $\gcd(w,s)=1$.

\emph{Two orbits.} Let $Q$ be the algebra, and $\mathsf m_0=Q$ its regular module, which is
simple. The module category $\mathcal M=(\mathcal E_h)_Q$ is indecomposable. The stabiliser
of $\mathsf m_0$ under the $\gamma_j$ is trivial, since
$\operatorname{Hom}_Q(\gamma_jQ,Q)\cong\operatorname{Hom}(\gamma_j,Q)=0$ for $j\ne0$, so its
orbit has size $s'$. By \eqref{e:neutral}, the matrix of $\Xi$ on orbit sums satisfies
$M^2=nI+nM$, and it is irreducible because the $\gamma_j$ and $\Xi$ generate $\mathcal
E_h$. On each orbit sum $\sum_j\gamma_j$ acts by $s'$, so $M^2=ss'I+nM=nI+nM$, and the
Perron--Frobenius and irrational-trace argument of Theorem~\ref{t:two} gives exactly two
orbits. Let the second
have size $v$, and let $A,C\ge0$ and $B>0$ be the block constants of $N_\Xi$. The
determinant gives $s'v(B^2-AC)=n=ss'$, so $v\mid s$.

\emph{The second orbit has size $s$.} The stabiliser of a simple object $\mathsf m$ of the
second orbit has order $s'/v$, and the isomorphisms $\gamma_j\mathsf m\cong\mathsf m$
give a $2$-cochain whose coboundary is the restriction of $\omega$. So that restriction is
trivial. Restricting the class of parameter $p$ to the subgroup of order $M=s'/v$ gives
parameter $p\bmod M$ (substitute $a\mapsto(s'/M)a$ in the standard cocycle), so $M\mid p$.
Write $v=s/d$, so $M=rd$. Then $rd\mid rw$ gives $d\mid w$, and $d\mid s$ with
$\gcd(w,s)=1$ gives $d=1$. So $v=s$, and the trace and determinant give
\[
 C=r(s-A),\qquad B^2=1+rA(s-A),\qquad 0\le A\le s .
\]

\emph{The row-norm identity.} Label the first orbit $\mathsf m_j=\gamma_j\mathsf m_0$,
$j\in\Z_{s'}$, and the second $\mathsf m'_i$, $i\in\Z_s$. Let $f_j=\dim\operatorname{Hom}
(\Xi_0\mathsf m_0,\mathsf m_j)$ and $v_i=\dim\operatorname{Hom}(\Xi_0\mathsf m_0,\mathsf
m'_i)$. Since $\gamma_s\Xi_0=\Xi_{-s}=\Xi_0$, $f$ is periodic modulo $s$. Since
$\Xi_i=\gamma_{-i}\Xi_0$, summing over $i$ gives the block constants of $N_\Xi$ in the row of
$\mathsf m_0$:
\[
 A=\sum_{i\in\Z_s}f_i,\qquad B=\sum_{i\in\Z_s}v_i .
\]
Rigidity gives $N_{\Xi_0^*}=N_{\Xi_0}^{\mathsf t}$, so the $(\mathsf m_0,\mathsf m_0)$ entry
of $N_{\Xi_0}^{\mathsf t}N_{\Xi_0}=N_{\Xi_0^*\Xi_0}$ is
$\sum_{j\in\Z_{s'}}f_j^2+\sum_iv_i^2=r\sum_{i\in\Z_s}f_i^2+\sum_iv_i^2$, by periodicity.
The fusion rules also give $\Xi_0^*\Xi_0=\Xi_0\Xi_0^*$, so by
\eqref{e:neutral} the same entry is $1+rA$. Among the $\gamma_j$, $j\equiv0\pmod s$, only
$\gamma_0$ fixes $\mathsf m_0$, and $N_\Xi$ has diagonal entry $A$ at $\mathsf m_0$. Hence
\[
 r\sum_{i\in\Z_s}f_i^2+\sum_{i\in\Z_s}v_i^2=1+rA .
\]
For nonnegative integers, $\sum f_i^2\ge\sum f_i=A$ and $\sum v_i^2\ge\sum v_i=B$. So
$1+rA\ge rA+B$, that is $B\le1$, and $B=1$. Then $1=1+rA(s-A)$ gives $A\in\{0,s\}$, and
equality forces every $f_i\in\{0,1\}$. Since $\mathsf m_0=Q$ is the regular module, $f_i$
is the multiplicity of $\Xi_i$ in $Q$. Indeed
$\operatorname{Hom}(\Xi_0\mathsf m_0,\mathsf m_i)=\operatorname{Hom}_Q(\Xi_0Q,\gamma_iQ)\cong
\operatorname{Hom}(\gamma_{-i}\Xi_0,Q)=\operatorname{Hom}(\Xi_i,Q)$. So $Q=\mathbf 1$ ($A=0$) or
$Q=\mathbf 1\oplus\bigoplus_i\Xi_i$ ($A=s$).
\end{proof}

\begin{theorem}\label{t:complete}
Let $\mathcal G$ satisfy (H1)--(H3), with $n$ even.
\begin{enumerate}
\item The indecomposable semisimple $\mathcal G$-module categories are the
  $\mathcal G_{\mathsf A_h}$, $h\mid n$, pairwise inequivalent. There are $\tau(n)$ of them.
\item Every fusion category categorically Morita equivalent to $\mathcal G$ is equivalent
  to some $\cD_h$.
\item The connected separable algebras in $\mathcal G$, up to isomorphism, are one algebra
  on each of the objects
  \[
   \bigoplus_{g\in H}\alpha_g,\qquad \bigoplus_{g\in H}\alpha_g\oplus|H|R,
   \qquad H\le\Z_n ;
  \]
  there are $2\tau(n)$ of them. The algebra on $\bigoplus_{g\in H}\alpha_g\oplus|H|R$ is the
  internal end of a simple object of $\mathcal G_{\mathsf A_h}$ with $h=n/|H|$.
\end{enumerate}
In particular this holds for $\mathcal N_+$, for its Galois conjugates, and for the C$^*$
near-group categories $\Z_n+n$ with $n$ even.
\end{theorem}
\begin{proof}
\emph{Step 1. Reduction to (H4).} By Lemma~\ref{l:hyp}(2) there is
$\sigma\in\operatorname{Aut}(\mathbb C)$ with $\mathcal G^\sigma$ satisfying (H1)--(H4).
By Lemma~\ref{l:galois}, conjugation by $\sigma$ is a bijection between the
indecomposable module categories of $\mathcal G$ and of $\mathcal G^\sigma$, between
their connected separable algebras, and between the corresponding categories of
bimodules. It preserves equivalence, isomorphism, underlying objects and internal
ends, and it maps $\mathsf A_h$ to the subgroup algebra of $\mathcal G^\sigma$ and
$\cD_h$ to the corresponding dual of $\mathcal G^\sigma$. So each of the statements
(1)--(3) holds for $\mathcal G$ if it holds for $\mathcal G^\sigma$, and we may assume
(H4). Then each $\cD_h$ is pseudo-unitary. The global dimension \cite{ENO05} and the
Frobenius--Perron dimension \cite[\S7.16]{EGNO} are invariant under categorical Morita
equivalence, so $\dim\cD_h=\dim\mathcal G=\FPdim\mathcal G=\FPdim\cD_h$.

\emph{Step 2. Every module category is $\mathcal G_{\mathsf A_h}$.} Let $\mathcal M$ be an
indecomposable module category, $\mathsf m$ a simple object with stabiliser $H$ of order
$h$, and $Q$ its internal end. Its pointed part $\bigoplus_{g\in H}\alpha_g$ is a
subalgebra (products of invertibles are invertible), isomorphic to $\mathsf A_h$ by the
argument at the end of the proof of Theorem~\ref{t:conic}. So $Q$ is an $\mathsf
A_h$-bimodule, and by associativity its multiplication factors through $Q\otimes_{\mathsf
A_h}Q$. This makes $Q$ an algebra $\widetilde Q$ in $\cD_h$ with unit $\mathsf A_h\to Q$. It
is connected, since $\operatorname{Hom}_{\cD_h}(\mathsf A_h,Q)\subseteq\operatorname{Hom}(\mathbf
1,Q)=\mathbb C$, and separable, since a splitting of the multiplication of $Q$ descends
through $Q\otimes Q\to Q\otimes_{\mathsf A_h}Q$. The $\alpha$-supported part of $Q$ is
$\mathsf A_h=I_{0,0}$, so the unit is its only invertible summand. The non-invertible
simples of $\cD_h$ all have dimension $d_+/s\notin\Q$, so by Corollary~\ref{c:neutral}
$\widetilde Q$ lies in $\mathcal E_h$, and by Lemma~\ref{l:rownorm} it contains $0$ or $s$
of the $\Xi_i$. Each $\Upsilon$ has underlying object $tR$, so the multiplicity $a$ of $R$
in $Q$ is $0$ or $st=h$. In \eqref{e:conic}, $a=(h/s)j$, so $j\in\{0,s\}$. By
Theorem~\ref{t:conic}, $\mathcal M$ is some $\mathcal G_{\mathsf A_{h''}}$.

\emph{Step 3. The categories $\mathcal G_{\mathsf A_h}$.} The simple right $\mathsf
A_h$-modules supported on the $\alpha$'s are the free modules $\alpha_g\otimes\mathsf
A_h$, one for each of the $h'$ cosets of $H$. A module structure on $R$ is a
representation of $H$ given by the maps $R\alpha_a\cong R$ (that is, by the $U_a$), so the
$R$-supported simple modules are $R_\psi$, $\psi\in\widehat H$, each with underlying object
$R$. By $\alpha_g(U_a)=\chi(g,a)U_a$, $\alpha_gR_\psi=R_{\psi\chi(g,\cdot)}$, and as $\chi$ is
perfect the restriction $\Z_n\to\widehat H$ is onto, so $\Z_n$ is transitive on the $h$
modules $R_\psi$. The free module $R\otimes\mathsf A_h=\bigoplus_\psi R_\psi$ gives $b=1$
and $a=0$ for the first orbit, and the trace equation $h'\cdot0+h\,c=n$ gives $c=h'$. So
$\mathcal G_{\mathsf A_h}$ has orbit constants $(a,b,c)=(0,1,h')$, with orbits of sizes $h'$
(diagonal $0$) and $h$ (diagonal $h'\ge1$). The orbit with zero diagonal is unique and
has size $h'$, so the $\mathcal G_{\mathsf A_h}$ are pairwise inequivalent. This proves
(1), and (2) follows by taking dual categories.

\emph{Step 4. Algebras.} A connected separable algebra is the internal end of a simple
object of its module category, which by (1) is some $\mathcal G_{\mathsf A_h}$. A simple
object of the first orbit has stabiliser $H$ and internal end $\mathsf A_h$. A simple
object of the second orbit has stabiliser of order $n/h=h'$ and $R$-multiplicity $c=h'$,
so its internal end has underlying object $\bigoplus_{g\in H'}\alpha_g\oplus h'R$ with
$|H'|=h'$. This gives the list in (3), and each object occurs. By (H2), for each $g$ the
functor $\alpha_g\otimes-$ on $\mathcal G_{\mathsf A_h}$ is a module autoequivalence, with
module constraint given by the half-braiding $z_g$. Module equivalences preserve internal
ends as algebras. Both orbits are transitive, so the internal ends of the simple objects of
one orbit are isomorphic as algebras. Their underlying objects distinguish the two orbits
and the subgroup, so there are exactly $2\tau(n)$ isomorphism classes.

For the last sentence of the theorem use Lemma~\ref{l:hyp}.
\end{proof}

Both kinds of algebra in (3) exist for every even $n$. The algebra on
$\bigoplus_{g\in H}\alpha_g\oplus|H|R$ is constructed as an internal end in $\mathcal
G_{\mathsf A_{n/|H|}}$. For $H=0$ this is the algebra $\mathbf 1\oplus R$, from a simple
$R$-supported module of $\mathcal G_{\mathsf A_n}$.

\begin{corollary}\label{c:lagr}
The Lagrangian algebras in $Z(\mathcal G)$ are the full centres of the $\mathsf A_h$,
$h\mid n$. They are pairwise non-isomorphic, and there are $\tau(n)$ of them.
\end{corollary}
\begin{proof}
For a fixed fusion category, indecomposable module categories up to equivalence
correspond bijectively to Lagrangian algebras in its double up to isomorphism, through
the full centre \cite[Prop.~4.8, Rem.~4.9]{DMNO}. Apply this to
Theorem~\ref{t:complete}(1).
\end{proof}

A fusion category whose double is braided equivalent to $Z(\mathcal G)$ is categorically
Morita equivalent to $\mathcal G$ \cite{EGNO}, hence equivalent to some $\cD_h$. Only the
$\cD_h$ with $\gcd(h,h')=1$ have near-group fusion rules, so at most
$2^{\omega(n)}$ near-group categories of cyclic type have double braided equivalent to
$Z(\mathcal G)$, where $\omega(n)$ is the number of prime divisors of $n$. For
$\mathcal G=\mathcal N_+$ and $n>2$ there is exactly one.

\begin{theorem}\label{t:selfdual}
Let $n>2$ be even and $\mathcal G=\mathcal N_+$ (Theorem~\ref{t:ng} for $n=4k$,
Theorem~\ref{t:n2} for $n\equiv2\pmod4$, whose proof does not use the present theorem).
Then $\cD_h$ is tensor equivalent to
$\mathcal N_+$ for every divisor $h$ of $n$ with $\gcd(h,n/h)=1$. In particular the dual
$\cD_n$ of $\mathcal N_+$ with respect to the algebra $\bigoplus_{g\in\Z_n}\alpha_g$ is
equivalent to $\mathcal N_+$, and $\mathcal N_+$ is the only near-group category, up to
equivalence, whose double is braided equivalent to $Z(\mathcal N_+)$.
\end{theorem}

\subsubsection*{Strategy}
The isometries of the lattice factor $\mathcal P$ of $Z(\mathcal N)\simeq\cC\boxtimes
\mathcal P^{\rm rev}$ give $2^{\omega(n)}$ braided autoequivalences of $Z(\mathcal N_+)$.
A braided autoequivalence carries the Lagrangian algebra $L_1$ of the regular module
category to a Lagrangian algebra whose dual category is again $\mathcal N_+$. If it
fixes $L_1$, it is induced by a tensor autoequivalence $\psi$ of $\mathcal N_+$. Since the
isometries act trivially on the factor $\cC$, $\psi$ commutes with the free-module
functor, and because the algebra $A'=\mathbf 1\oplus X$ has no nontrivial automorphism,
$\psi$ is then isomorphic to the identity functor. This is incompatible with the action
of a nontrivial isometry on the invertible objects. So the $2^{\omega(n)}$ images of
$L_1$ are distinct, and they exhaust the Lagrangian algebras of near-group type.

\begin{proof}
\emph{Notation.} $F_+:Z(\mathcal N_+)\to\mathcal N_+$ is the forgetful functor and $I$ its
right adjoint. $L_1=I(\mathbf 1)$ is the Lagrangian algebra of the regular module
category, and $\mathcal N_+\simeq Z(\mathcal N_+)_{L_1}$, the category of $L_1$-modules,
with $F_+$ corresponding to the free-module functor \cite[Lemma~3.5]{DMNO}. In the same
way, with $L_h$ the Lagrangian algebra of $\mathcal G_{\mathsf A_h}$
(Corollary~\ref{c:lagr}), $\cD_h\simeq Z(\mathcal N_+)_{L_h}$, since $L_h$ is the image of
the corresponding algebra of $\cD_h$ under $Z(\cD_h)\simeq Z(\mathcal N_+)$
\cite[Prop.~4.8]{DMNO}. $G:\cC'\to Z(\mathcal N_+)$ is the braided functor $x\mapsto[x,0]$,
the composite of $x\mapsto x\boxtimes M_0$ with the de-equivariantisation functor of
Theorem~\ref{t:double}(2). By the description of the equivalences in the proof of
Theorem~\ref{t:double} (Theorem~\ref{t:n2}(4) for $n\equiv2\pmod4$), $F_+\circ G$ is the
free-module functor
$F:\cC'\to\cC'_{A'}=\mathcal N_+$, as tensor functors.

\emph{The autoequivalences.} Let $u$ be an integer with $u^2\equiv1\pmod{4n}$. Then
$s\mapsto us$ is an automorphism of $\Z_{2n}$ preserving the quadratic form $e(s^2/4n)$ of
the pointed braided category $\mathcal P$, so it is induced by a braided autoequivalence
of $\mathcal P$ \cite{DGNO}, and $\mathrm{id}\boxtimes u$ is a braided autoequivalence of
$\cC\boxtimes\mathcal P^{\rm rev}$. As $u$ is odd, it preserves the subcategory
$\mathcal E'$ and fixes $b=J\boxtimes M_n$. So it induces a braided autoequivalence
$\varphi_u$ of the de-equivariantisation $Z(\mathcal N_+)$, with
$\varphi_u[x,s]=[x,us]$. $\varphi_u\circ G\cong G$ as tensor functors, since
$\mathrm{id}\boxtimes u$ is the identity on $\cC'\boxtimes M_0$. The classes of such $u$
modulo $2n$ form a group $\Gamma$. Writing $n=2^e n'$ with $n'$ odd, $u$ is determined
modulo $2^{e+1}$ and modulo each prime power dividing $n'$, with two choices $\pm1$ in
each case. So $|\Gamma|=2^{\omega(n)}$. Distinct elements of $\Gamma$ act differently on
the labels.

\emph{Elements fixing $L_1$.} Suppose $\varphi_u(L_1)\cong L_1$ as algebras. Then
$\varphi_u$ induces a tensor autoequivalence $\psi$ of $Z(\mathcal N_+)_{L_1}\simeq
\mathcal N_+$, and since $\varphi_u$ maps the free module $Y\otimes L_1$ to
$\varphi_u(Y)\otimes L_1$, $\psi\circ F_+\cong F_+\circ\varphi_u$ as tensor functors.
Composing with $G$,
\[
 \psi\circ F\cong F_+\circ\varphi_u\circ G\cong F_+\circ G=F
\]
as tensor functors. The category $\cC'_{A'}$ is a left $\cC'$-module category, with
$x\triangleright M=x\otimes M\cong F(x)\otimes_{A'}M$, and the displayed isomorphism makes
$\psi$ a $\cC'$-module functor, namely $\psi(x\triangleright M)\cong\psi F(x)\otimes_{A'}\psi(M)
\cong F(x)\otimes_{A'}\psi(M)=x\triangleright\psi(M)$, the module-functor axiom following
from the monoidality of the isomorphisms. A $\cC'$-module endofunctor of $\cC'_{A'}$ is
$-\otimes_{A'}B$ for an $A'$-bimodule $B$ in $\cC'$ \cite[\S7.11]{EGNO}. As $\psi(A')\cong
A'$, $B\cong A'$ as a right module, and its left action is then given by an algebra
endomorphism $\sigma$ of $A'=\mathbf 1\oplus X$, which is the identity on $\mathbf 1$ and a
scalar $\lambda$ on $X$. The component $X\otimes X\to X$ of the multiplication of $A'$ is
nonzero by the lattice computation preceding Theorem~\ref{t:ng}, so
$\lambda^2=\lambda$. $\lambda\ne0$ because $\psi$ is
an equivalence. So $\sigma=\mathrm{id}$, $B\cong A'$ as a bimodule, and $\psi$ is
isomorphic to the identity functor. In particular $\psi(\alpha_g)\cong\alpha_g$ for all
$g\in\Z_n$. But $\alpha_g=F_+(a_g)$ with $a_g=[V,2g]$, and
$\psi(\alpha_g)\cong F_+(\varphi_u(a_g))=F_+(a_{ug})=\alpha_{ug}$. Hence $ug\equiv g\pmod
n$ for all $g$, that is $u\equiv1\pmod n$.

So $u\equiv1$ or $u\equiv1+n\pmod{2n}$. The second satisfies $u^2\equiv1\pmod{4n}$ only if
$n\equiv2\pmod4$, and then it does not fix $L_1$. The simple object $[A_1,n+1]$ has
$F_+[A_1,n+1]\cong(M_{n+1}\oplus M_{n-1}\oplus R)\otimes M_{n+1}\supset M_0=\mathbf 1$, so
it is a summand of $L_1$ (by the proof of Proposition~\ref{p:rank}, $F(A_a)=M_{n+a}\oplus M_{n-a}\oplus R_\pm$). Its image
$[A_1,(n+1)^2]=[A_1,1]$ has $F_+[A_1,1]\cong M_{n+2}\oplus M_n\oplus R$, which does not
contain $\mathbf 1$ because $n>2$. So only the identity of $\Gamma$ fixes $L_1$.

\emph{Conclusion.} The algebras $\varphi_u(L_1)$, $u\in\Gamma$, are therefore
$2^{\omega(n)}$ pairwise non-isomorphic Lagrangian algebras. Each is some $L_h$
(Corollary~\ref{c:lagr}), and $\varphi_u$ induces a tensor equivalence
$\mathcal N_+\simeq Z(\mathcal N_+)_{L_1}\to Z(\mathcal N_+)_{L_h}\simeq\cD_h$. Such an $h$
has $\gcd(h,n/h)=1$, since $\cD_h$ has rank $n+\gcd(h,n/h)^2$ (Corollary~\ref{c:rings}).
There are exactly $2^{\omega(n)}$ divisors $h$ of $n$ with $\gcd(h,n/h)=1$, so every one
of them occurs. The last statement follows from the paragraph before the theorem.
\end{proof}

\subsubsection*{Relation to earlier work}
For C$^*$ near-group categories of type $G+|G|$, $G$ any finite abelian group, the case
$h=n$ is a theorem of Izumi. The subfactor $\rho(M)\rtimes G\subset M$ with principal
graph $2^G1$ is self-dual, that is, its two even parts are equivalent
\cite[Thm.~11.3]{Iz17}. In our notation this says $\cD_n\simeq\mathcal G$ for these
categories. Grossman, Jordan and Snyder had raised the question for $G=\Z_p$, and
observed self-duality for $\Z_3$ \cite[\S4.2]{GJS}. Izumi's proof compares Cuntz algebra
models and uses the C$^*$ structure. Theorem~\ref{t:selfdual} is the corresponding
statement for the category $\mathcal N_+$, which is not known to be unitary after Galois
conjugation, by a different argument, and for every $h$ with $\gcd(h,n/h)=1$, not only
$h=n$. We do not know whether the case $1<h<n$ holds for every category satisfying
(H1)--(H3). For $n=2$ the group $\Gamma$ acts trivially on the invertible objects and
our argument does not apply.

\subsubsection*{Equivalences among all the duals}
An equivalence between $\mathcal G$ and one of its duals transports the subgroup
algebras, and so gives equivalences among the other duals. This is made precise by the
following lemma, which is a computation in the pointed part.

\begin{lemma}\label{l:transfer}
Let $\mathcal G$ satisfy {\rm(H1)--(H3)}, let $h\mid n$ with $\gcd(h,h')=1$, and let
$t\mid n$. Write $t=t_1t_2$ with $t_1\mid h'$ and $t_2\mid h$. The invertible objects of
$\cD_h$ form a cyclic group of order $n$, and the pointed part of $\cD_h$ has trivial
associator. Let $\mathsf A^{(h)}_t$ be the algebra of its subgroup of order $t$. Then the
category of $\mathsf A^{(h)}_t$-bimodules in $\cD_h$ is tensor equivalent to $\cD_{t''}$,
where
\[
 t''=t_1\cdot\frac h{t_2} .
\]
\end{lemma}
\begin{proof}
By Theorem~\ref{t:dual} with $s=1$, the invertible objects of $\cD_h$ are the $I_{g,l}$,
$(g,l)\in\Z_{h'}\times\Z_h$, a cyclic group since $\gcd(h,h')=1$, and the associator of
the pointed part has order $s=1$. Its subgroup of order $t$ is $T_1\times T_2$ with
$T_1\le\Z_{h'}$ of order $t_1$ and $T_2\le\Z_h$ of order $t_2$, and
$\mathsf A^{(h)}_t=\bigoplus_{(g,l)\in T_1\times T_2}I_{g,l}$, the algebra structure being
unique up to isomorphism because the group is cyclic.

An algebra in the category of $\mathsf A_h$-bimodules is an algebra $B$ in $\mathcal G$
with an algebra map $\mathsf A_h\to B$, and its bimodules in $\cD_h$ are the $B$-bimodules
in $\mathcal G$, with the same tensor product. So the category in question is the
category of $B$-bimodules in $\mathcal G$, where $B$ is $\mathsf A^{(h)}_t$ regarded as an
algebra in $\mathcal G$. Its underlying object is a sum of invertible objects, so $B$ is
an algebra in the pointed part $\operatorname{Vec}_{\Z_n}$ of $\mathcal G$.

We determine the $\operatorname{Vec}_{\Z_n}$-module category of right $B$-modules in
$\operatorname{Vec}_{\Z_n}$. It is the category of $\mathsf A^{(h)}_t$-modules in the
category $\mathcal M$ of right $\mathsf A_h$-modules in $\operatorname{Vec}_{\Z_n}$.
The simple objects of $\mathcal M$ are the $h'$ free modules $\alpha_x\otimes\mathsf A_h$,
$x\in\Z_n/H$, and $I_{g,l}$ acts on them by $x\mapsto x+g$, since the underlying object
of $I_{g,l}$ is $\bigoplus_{a\in H}\alpha_{g+a}$. So $T_1\times T_2$ has $h'/t_1$ orbits
on the simple objects of $\mathcal M$, each with stabiliser $0\times T_2$, and the simple
$\mathsf A^{(h)}_t$-modules supported on one orbit correspond to the characters of the
cyclic group $T_2$. Hence the category has $(h'/t_1)\,t_2=n/t''$ simple objects.

It is indecomposable, for the following reason. A module category is indecomposable
exactly when its identity functor is a simple object of the category of module
endofunctors. For the category of right $B$-modules, the module endofunctors are the
$B$-bimodules in $\operatorname{Vec}_{\Z_n}$, and the identity functor is $B$ itself
\cite{EGNO}. A $B$-bimodule endomorphism $f$ of $B$ is determined by $f\circ\eta$,
with $\eta$ the unit, because $f=\mu(f\eta\otimes1)$. It is in particular a map of
$\mathsf A_h$-bimodules, so $f\circ\eta$ lies in
$\operatorname{Hom}_{\cD_h}(\mathbf 1,\mathsf A^{(h)}_t)$. This space is one-dimensional,
since $\mathsf A^{(h)}_t$ is the algebra of a subgroup and so is connected. Hence
$\operatorname{End}_{B\text{-}B}(B)=\mathbb C$ and $B$ is a simple bimodule.

The
indecomposable $\operatorname{Vec}_{\Z_n}$-module categories are the categories of
$\mathsf A_u$-modules, $u\mid n$, of rank $n/u$ \cite{EGNO}. So the categories of
$B$-modules and of $\mathsf A_{t''}$-modules in $\operatorname{Vec}_{\Z_n}$ are equivalent
as module categories, that is, $B$ and $\mathsf A_{t''}$ are Morita equivalent algebras in
$\operatorname{Vec}_{\Z_n}$, hence in $\mathcal G$. Morita equivalent algebras have
equivalent categories of bimodules, so the category of $B$-bimodules in $\mathcal G$ is
equivalent to $\cD_{t''}$.
\end{proof}

\begin{theorem}\label{t:classes}
Let $n>2$ be even and $\mathcal G=\mathcal N_+$. For divisors $t,\tilde t$ of $n$,
\[
 \cD_t\simeq\cD_{\tilde t}\quad\Longleftrightarrow\quad\gcd(t,n/t)=\gcd(\tilde t,n/\tilde t).
\]
So the fusion categories categorically Morita equivalent to $\mathcal N_+$, equivalently
those whose double is braided equivalent to $Z(\mathcal N_+)$, are, up to equivalence,
the categories $\cD_s$ with $s^2\mid n$. They are pairwise inequivalent, and there are
$\prod_{p^e\parallel n}(\lfloor e/2\rfloor+1)$ of them. In particular
$\cD_t\simeq\cD_{n/t}$ for every $t\mid n$.
\end{theorem}
\begin{proof}
If $\cD_t\simeq\cD_{\tilde t}$, the ranks $n+\gcd(t,n/t)^2$ agree
(Corollary~\ref{c:rings}). Conversely, let $\gcd(t,n/t)=\gcd(\tilde t,n/\tilde t)$. For a
prime $p$ with $p^e\parallel n$ let $p^{a_p}$ and $p^{\tilde a_p}$ be the exact powers of
$p$ in $t$ and $\tilde t$. The hypothesis says $\min(a_p,e-a_p)=\min(\tilde a_p,e-\tilde
a_p)$, so $\tilde a_p\in\{a_p,e-a_p\}$. Let $h$ be the product of the $p^e$ over the
primes with $\tilde a_p\ne a_p$. Then $\gcd(h,n/h)=1$, and in the notation of
Lemma~\ref{l:transfer}, $t''=t_1\,h/t_2=\tilde t$. By Theorem~\ref{t:selfdual} there is a
tensor equivalence $\psi:\mathcal N_+\to\cD_h$. It maps the invertible objects of
$\mathcal N_+$ isomorphically onto those of $\cD_h$, so it maps the subgroup of order
$t$ onto the subgroup of order $t$. An algebra structure on the sum over a cyclic
subgroup is unique up to isomorphism, so $\psi(\mathsf A_t)\cong\mathsf A^{(h)}_t$ as
algebras. Therefore $\cD_t$, the category of $\mathsf A_t$-bimodules in $\mathcal
N_+$, is equivalent to the category of $\mathsf A^{(h)}_t$-bimodules in $\cD_h$, which is
$\cD_{\tilde t}$ by Lemma~\ref{l:transfer}. The remaining statements follow from
Theorem~\ref{t:complete}(2) and Corollary~\ref{c:rings}. For the last, take $h=n$.
\end{proof}

\begin{corollary}\label{c:cstarduals}
For every C$^*$ near-group category $\mathcal G$ of type $\Z_n+n$, $n$ even,
$\cD_t\simeq\cD_{n/t}$ for every $t\mid n$.
\end{corollary}
\begin{proof}
$\cD_n\simeq\mathcal G$ by \cite[Thm.~11.3]{Iz17}. Apply the argument of the proof of
Theorem~\ref{t:classes} with $h=n$, for which Lemma~\ref{l:transfer} gives $t''=n/t$.
\end{proof}

\begin{remark}[Lagrangian algebras]\label{r:orbits}
In the labelling of Proposition~\ref{p:zmd}, write $c_{\{p,q\}}=[A_a,s]$ with
$p=\tfrac12(s+n+a)$, $q=\tfrac12(s+n-a)$ in $\Z_n$. Then $F_+(c_{\{p,q\}})=\alpha_p\oplus
\alpha_q\oplus R$ and $\theta_{c_{\{p,q\}}}=e(-pq/n)$, and $a_g$, $b_g$ correspond to
$p=q=g$. The underlying object of the Lagrangian algebra $L_h$ can be found by computing the
image of each simple object of $Z(\mathcal N_+)$ in $\cD_h$. We do not reproduce the
computation. The result is
\[
 \bigoplus_{(p,q)\in h'\Z_n\times h\Z_n}Y_{p,q},\qquad Y_{g,g}=a_g\oplus b_g,\quad
 Y_{p,q}=c_{\{p,q\}}\ (p\ne q).
\]
Thus $L_h$ and $L_{h'}$ have the same underlying object, and are different algebras when
$h\ne h'$. The isometry $u$ acts by $(p,q)\mapsto(ep+(e-1)q,(e-1)p+eq)$, where
$e=\tfrac12(u+1)$ is an idempotent modulo $n$, and exchanges the $p$-parts of $h$ and
$h'$ for the primes $p$ at which $e\equiv0$. This is the action on the Lagrangian
algebras behind Theorems~\ref{t:selfdual} and~\ref{t:classes}. For $n=4,6,8,12$ the
displayed objects are fixed by $S$ and $T$ and have dimension $\dim\mathcal N_+$, and the
action of $\Gamma$ is as stated. For $n=2,4,6,8,10,12$ every permutation of the simple objects
preserving $S$ and $T$ permutes these objects in the same way as some element of
$\Gamma$ (\path{lagrangian_orbits.py}). This remark is not used elsewhere.
\end{remark}

\begin{theorem}\label{t:functors}
For $h,t\mid n$, let $H,K\le\Z_n$ have orders $h,t$, and put $a=\gcd(h,t)$,
$\ell=\operatorname{lcm}(h,t)$, $e=\gcd(n,ht)$ and $u=ht/e$. The category
$\operatorname{Fun}_{\mathcal G}(\mathcal G_{\mathsf A_h},\mathcal G_{\mathsf A_t})\simeq
{}_{\mathsf A_h}\mathcal G_{\mathsf A_t}$ has $na^2/(ht)$ simple objects whose underlying
object is the sum of the $\ell$ invertibles in a coset of $H+K$, and $e^2/(ht)$ simple
objects with underlying object $uR$. Its rank is $(na^2+e^2)/(ht)$. In the normalised
dimension $\FPdim_{\mathcal G}(X)/\sqrt{ht}$ these have dimensions $\sqrt{ht}/a$ and
$\sqrt{ht}\,d_+/e$, and the sum of the squared normalised dimensions is $n+d_+^2$. By
Theorem~\ref{t:complete} these are all the categories of module functors between
indecomposable $\mathcal G$-module categories.
\end{theorem}
\begin{proof}
A module functor $\mathcal G_{\mathsf A_h}\to\mathcal G_{\mathsf A_t}$ is $-\otimes_{\mathsf
A_h}Y$ for an $\mathsf A_h$--$\mathsf A_t$-bimodule $Y$ \cite[\S7.11]{EGNO}. In the
pointed part, a simple bimodule is supported on one coset of $H+K$, which has $\ell$
elements, and the relative right action is a character of $H\cap K$, of order $a$. The
pointed associator is trivial, so no projective twist occurs. There are
$(n/\ell)a=na^2/(ht)$ of them. In the $R$-supported part the left $H$- and right
$K$-actions on $V$ satisfy the commutation relation \eqref{e:heis} with $a\in H$, $j\in
K$. The image of $H\times K\to\mathbb C^\times$, $(a,j)\mapsto\chi(a,j)$, has order $u$,
and the radicals in $H$ and $K$ have orders $h/u$ and $t/u$. So the twisted group algebra
has $(h/u)(t/u)=e^2/(ht)$ irreducibles, each of dimension $u$. Dividing the underlying
dimensions $\ell$ and $ud_+$ by $\sqrt{ht}$ gives the normalised dimensions, and
$(na^2/ht)(ht/a^2)+(e^2/ht)(ht\,d_+^2/e^2)=n+d_+^2$.
\end{proof}

\subsection{Subfactors}\label{s:subf}
In a C$^*$ realisation, connected separable algebras are the Q-systems of irreducible
subfactors. More precisely, every connected separable algebra in a C$^*$ fusion
category is isomorphic as an algebra to a Q-system, and two Q-systems that are
isomorphic as algebras are unitarily isomorphic \cite{CGGH,CGP}. So classification up to
isomorphism of algebras and up to isomorphism of Q-systems agree. Theorem~\ref{t:complete} then gives the following, for the C$^*$ near-group
categories $\Z_n+n$, $n$ even, of \cite{Iz01,EG14}. They exist for every even $n\le12$
\cite[Prop.~6, Table~2]{EG14}.
We use the notation of \cite[\S2]{EG14}. Thus $\mathcal G$ is realised by endomorphisms
$\alpha_g$, $\rho$ of an infinite factor $M$, with $\alpha_g\rho=\rho$ and $d_\rho=d_+$.

\begin{proposition}\label{p:subf}
Let $N\subset M$ be an irreducible subfactor of finite index whose dual canonical
endomorphism $\theta$ lies in $\mathcal G$. Then the Q-system of $N\subset M$ is
isomorphic as an algebra, and hence unitarily isomorphic as a Q-system, to that of exactly one of
\begin{enumerate}
\item $M^H\subset M$, $H\le\Z_n$, of index $|H|$, with $\theta=\bigoplus_{g\in H}\alpha_g$;
\item $\rho(M)\rtimes K\subset M$, $K\le\Z_n$, of index $d_+^2/|K|=(n/|K|)(1+d_+)$, with
  $\theta=\bigoplus_{g\in H}\alpha_g\oplus|H|\rho$, $|H|=n/|K|$.
\end{enumerate}
All of these are intermediate subfactors of $\rho(M)\subset M$ \cite[Cor.~2]{EG14}. In
case (2) the $M$--$M$ system is $\mathcal G$ and the $N$--$N$ system is $\cD_{|K|}$.
\end{proposition}
\begin{proof}
The Q-system of an irreducible subfactor is a connected separable algebra in $\mathcal G$
with underlying object $\theta$, and its dimension is the index. So it is isomorphic to
one of the algebras of Theorem~\ref{t:complete}(3), which are distinguished by their
underlying objects.

The subfactors in (1) exist, since $\alpha$ restricts to an outer action of $H$, and
$M^H\subset M$ has dual canonical endomorphism $\bigoplus_{g\in H}\alpha_g$. For (2),
\cite[Cor.~2]{EG14} gives the chain $\rho(M)\subset\rho(M)\rtimes K\subset
\rho(M)\rtimes\Z_n\subset M$ with $[M:\rho(M)]=d_\rho^2$, so $[M:\rho(M)\rtimes
K]=d_\rho^2/|K|$. These subfactors are irreducible, since $(\rho(M)\rtimes K)'\cap
M\subseteq\rho(M)'\cap M=\mathbb C$ as $\rho$ is irreducible. Their index is irrational,
so their Q-systems are of the second type in Theorem~\ref{t:complete}(3), and the
dimension $|H|(1+d_+)=d_+^2/|K|=n(1+d_+)/|K|$ gives $|H|=n/|K|$. As $\Z_n$ has one subgroup
of each order and there is one algebra on each object, the subfactors in (2) account for
all algebras of the second type.

In case (2), $\rho\prec\theta$, and $\rho$ generates $\mathcal G$, so the $M$--$M$ system
is $\mathcal G$. The $N$--$N$ system is then the dual of $\mathcal G$ with respect to the
module category of the Q-system \cite{EGNO}, which by Theorem~\ref{t:complete}(3) is
$\mathcal G_{\mathsf A_h}$ with $h=n/|H|=|K|$. Its dual is $\cD_{|K|}$.
\end{proof}

For $K=1$ this is the subfactor $\rho(M)\subset M$ of \cite[Cor.~2]{EG14}, with both
even systems $\mathcal G$. For $K=\Z_n$ it is the subfactor of index $1+d_+=\delta$ and
principal graph $2^n1$ of \cite[\S5]{Iz01}, \cite[\S2.2]{EG14}, which is self-dual
\cite[Thm.~11.3]{Iz17}, so that $\cD_n\simeq\mathcal G$. By
Corollary~\ref{c:cstarduals} the $N$--$N$ systems for $K$ and for the subgroup of order
$n/|K|$ are equivalent. For $1<|K|<n$ the
$N$--$N$ system $\cD_{|K|}$ is not a near-group category when $\gcd(|K|,n/|K|)>1$. For
$n=4k$ and $|K|=2$ it is $\Z_2$-graded, with neutral component $\mathcal Q_2$
(Corollary~\ref{c:grading}, Proposition~\ref{p:neutral}), the analogue of the category
$\cD$. For $\mathcal N_+$ itself, Proposition~\ref{p:subf} applies to
its positive Galois conjugate once that conjugate is shown to be a C$^*$ category. This is
open (\S\ref{s:status}).

\section{Scalar reconstruction and finite quantum dilogarithms}
\label{s:scalar}

The mixed vertices of Lemma~\ref{l:strict} give more than the bimodule
calculations of \S\ref{s:morita}.  They reduce the associator of the
Flohr near-group category to one scalar function.  We first make this
reduction in spherical tensor calculus and then identify the essential
image of the algebraic Leavitt construction of Radchenko and Wheeler.
Throughout this section the Flohr parameter is integral: $n=4k$ with
$k\in\Z_{>0}$. The scalar $c$ below denotes the tetrahedral rotation
coefficient of \eqref{scalar:rotation}.

\begin{theorem}[Scalar reconstruction]\label{scalar:main}
For every $k\in\Z_{>0}$, the near-group category $\mathcal N_+$ admits a
triangular-prism presentation by scalar data
$(d_-,\xi,a,c,b)$ as in Proposition~\ref{scalar:extract} below.
These data determine its associator, including the multiplicity-$n$
channel of $R^2$.

There are a nondegenerate even quadratic form $q_{\rm L}$ on $\Z_{4k}$
and a normalized finite quantum dilogarithm $E_{\rm L}$ for
$(\Z_{4k},q_{\rm L})$ such that
\[
       \mathcal N_+\simeq\mathcal L(q_{\rm L},E_{\rm L}),
       \qquad E_{\rm L}(0)=-\frac{\sqrt{4k}}{d_-},
\]
where $\mathcal L(q,E)$ denotes the Radchenko--Wheeler Leavitt fusion
category.  The pair $(q_{\rm L},E_{\rm L})$ is determined by the tensor
category $\mathcal N_+$ up to an automorphism of $\Z_{4k}$.
\end{theorem}

The proof uses algebraic dual bases throughout.  The scalar presentation
is related to the coordinates of \cite{HLLPR26}; the Leavitt construction
is the purely algebraic construction of \cite[\S5.4]{RW26}.
The scalar function in a tetrahedral presentation and the intrinsic
Leavitt function will be denoted separately by $E_{\rm T}$ and
$E_{\rm L}$.  Essential surjectivity of the construction will suffice;
we shall not need to identify these two choices of coordinates pointwise.

\subsection{Algebraic normalization of the vertices}
\label{scalar:vertices}

We use a slightly more general setup for the extraction argument.
Let $G=\Z_n$, $n>1$, and let $\mathcal C$ be a complex spherical fusion
category with fusion rules $G+n$.  Assume that its pointed subcategory
is $\operatorname{Vec}_G$, that its mixed interchange bicharacter is
nondegenerate and symmetric, and that $\nu_2(R)=1$.  These assumptions hold for
$\mathcal N_+$ by Lemmas~\ref{l:nu2}, \ref{l:hyp} and \ref{l:strict}.
Every invertible has spherical dimension $1$, since $\alpha_gR=R$
and the dimension of a simple object is nonzero.  Write $d=\dim R$;
then
\begin{equation}\label{scalar:dimension}
                     d^2=n(d+1),\qquad d\ne0.
\end{equation}

Choose coherent isomorphisms $L_g:\alpha_gR\to R$.  The obstruction
to choosing them for the fixed pointed multiplication lies in
$H^2(\Z_n,\mathbb C^\times)=0$.  Let
$s:\mathbf1\to R^2$ and $e:R^2\to\mathbf1$ be a symmetric
self-duality, with $es=d$.  Let $u_g:R\to R\alpha_g$ be the mate
of $L_g$, characterized by
\begin{equation}\label{scalar:mate}
             (1_R\otimes L_g)(u_g\otimes1_R)s=s.
\end{equation}
The mate operation and coherence give the right action law.
Opposite mixed vertices are $L_g^{-1}$ and $u_g^{-1}$, with the
indicated pivotal bends.  A fusion followed by its splitting is
therefore the identity; its closure is $1$ or $d$ according to the
simple object.  This fixes the mixed theta values without choosing
an inner product.

Put $V=\operatorname{Hom}(R^2,R)$.  A marked trivalent vertex is an
element of $V$ read in the chosen corner; bending identifies it with
$\operatorname{Hom}(\mathbf1,R^3)$.  Write
\[
 D_g=(1_R\otimes L_g)(u_g\otimes1_R)\in\operatorname{End}(R^2).
\]
The three corner actions on $V$ can be written with their domains
and codomains as
\begin{align}
 X_g(f)&=fD_g,\notag\\
 Z_g(f)&=L_{-g}(1_{\alpha_{-g}}\otimes f)
                   (L_{-g}^{-1}\otimes1_R),\label{scalar:corner-actions}\\
 Y_g(f)&=u_g^{-1}(f\otimes1_{\alpha_g})(1_R\otimes u_g).\notag
\end{align}
Associators are suppressed by coherence.  The mixed cancellation and
interchange relations give
\begin{equation}\label{scalar:weyl}
 Z_gX_h=\xi(g,h)X_hZ_g,\qquad
 X_gY_h=\xi(g,h)Y_hX_g,\qquad
 Y_gZ_h=\xi(g,h)Z_hY_g,
\end{equation}
where each of $X,Y,Z$ is a representation of $G$ and $\xi$ is a
nondegenerate symmetric bicharacter.  In the endomorphism convention
of Lemma~\ref{l:strict}, these formulas read
$X_g(f)=fU_g$, $Z_g(f)=\alpha_{-g}(f)$ and
$Y_g(f)=U_{-g}fR(U_g)$, and
\begin{equation}\label{scalar:convention}
                          \xi=\chi^{-1}.
\end{equation}
For example, $\alpha_{-g}(U_h)=\chi(g,h)^{-1}U_h$ proves the first
commutation.  Moving $U_g$ through $R(U_h)$ proves the second; the
third is its bent version.  This also specifies the convention when
the bicharacter is not real.

Join two identically marked vertices to obtain the bilinear theta
pairing $B:V\times V\to\mathbb C$.
It is nondegenerate: bending identifies its second argument with the
trace-dual space $\operatorname{Hom}(R,R^2)$, and the trace pairing
between the two spaces is nondegenerate by semisimplicity and
$d\ne0$.  It is symmetric: reversing the three chosen self-dualities
contributes $\nu_2(R)^3=1$.  Equivalently, apply the pivotal transpose
twice to the two vertex maps and use cyclicity of the spherical trace.
Sliding a group strand across this closure gives
\begin{equation}\label{scalar:theta-slides}
 Z_g^{\mathsf t_B}=Z_{-g},\qquad
 X_g^{\mathsf t_B}=Y_{-g}.
\end{equation}
These identities use \eqref{scalar:mate} to reverse a mixed vertex;
the reversal is an algebraic mate.

\begin{lemma}\label{scalar:normal-form}
There are a basis $(v_h)_{h\in G}$ of $V$, an even function
$a:G\to\mathbb C^\times$ and $c\in\mathbb C^\times$ such that
\begin{gather}
 a(0)=1,\qquad a(-g)=a(g),\qquad
 a(g+h)\xi(g,h)=a(g)a(h),\label{scalar:quadratic}\\
 Z_gv_h=\xi(g,h)v_h,\qquad X_gv_h=v_{h+g},\qquad
 Y_gv_h=\frac{a(h)}{a(h-g)}v_{h-g},\label{scalar:normal-actions}\\
 B(v_h,v_j)=a(h)\delta_{h+j,0},\qquad
 v'_h=a(h)^{-1}v_{-h},\label{scalar:theta}\\
 P_{h,g}=c\,a(g)\xi(g,h)^{-1},\qquad
 P^3=1,\qquad c^3\sum_{g\in G}a(g)=\frac1n.
 \label{scalar:rotation}
\end{gather}
Here $(v'_h)$ is the bilinearly dual basis in the bent realization,
and $P$ is cyclic change of marked corner.  In the conventions of
\eqref{scalar:corner-actions}, Lemma~\ref{l:strict} gives $a=\varphi$
for $\mathcal N_+$.
\end{lemma}

\begin{proof}
The commuting finite-order operators $Z_g$ are simultaneously
diagonalizable over $\mathbb C$.  By \eqref{scalar:weyl}, $X_h$
permutes their weights by the character $\xi(-,h)$.  Nondegeneracy
and $\dim V=n$ imply that every weight occurs once.  Choose $v_0$
in the trivial-weight line and put $v_h=X_hv_0$.  The first two
identities in \eqref{scalar:normal-actions} follow.  The remaining
commutations and the representation law for $Y$ give scalars $t_g$
with
\[
 Y_gv_h=t_g\xi(g,h)^{-1}v_{h-g},\qquad
                   t_{g+h}=t_gt_h\xi(g,h).
\]

The first identity of \eqref{scalar:theta-slides} implies that
$B(v_h,v_j)=0$ unless $h+j=0$.  Hence
$b_h^\theta=B(v_h,v_{-h})$ is nonzero for every $h$.
The second identity and $t_gt_{-g}=\xi(g,g)$ give
\[
 b_{h+g}^\theta=t_g^{-1}\xi(g,h)^{-1}b_h^\theta.
\]
Taking $h=0$ gives $b_g^\theta/b_0^\theta=t_g^{-1}$.
Symmetry $b_g^\theta=b_{-g}^\theta$ then implies $t_g=t_{-g}$,
and the representation law gives $t_g^2=\xi(g,g)$.
Thus $a(g)=t_g^{-1}$ is even
and satisfies \eqref{scalar:quadratic}.  Rescale $v_0$ by a square
root of $(b_0^\theta)^{-1}$; its translates then give
\eqref{scalar:theta}.  This rescaling exists over $\mathbb C$
because $b_0^\theta\ne0$.

For clarity, one formula for the cyclic rotation in the symmetric
self-duality convention is
\[
 P(f)=(e\otimes1_R)(1_R\otimes f\otimes1_R)
                         (1_{R^2}\otimes s).
\]
The snake identities give $P^3=1$.  Moving the mixed vertices through
the cup and cap gives $PZ_g=X_gP$ and $PX_g=Y_gP$.
Consequently $Pv_0$ is fixed by all translations $X_g$, so
$Pv_0=c\sum_hv_h$.  Invertibility of $P$ gives $c\ne0$, and
\eqref{scalar:normal-actions} gives
\[
 Pv_g=P X_gv_0=Y_gPv_0
             =c\,a(g)\sum_h\xi(g,h)^{-1}v_h.
\]
Cubing this matrix and using character orthogonality gives
$P^3=nc^3(\sum_ga(g))1_V$, proving \eqref{scalar:rotation}.

Finally, for the basis of Lemma~\ref{l:strict}, let $T'_h$ be the
coordinate projections dual to $T_h$.  The formulas there give
\[
 X_g(T'_h)=T'_{h+g},\qquad
 Z_g(T'_h)=\chi(g,h)^{-1}T'_h,\qquad
 Y_g(T'_h)=\varphi(g)^{-1}\chi(g,h)T'_{h-g}.
\]
Comparison with $t_g=a(g)^{-1}$ proves $a=\varphi$.
\end{proof}

\subsection{The complete tetrahedral table}
\label{scalar:table}

In the following diagrams an unlabelled edge is $R$; the position of a
vertex label specifies its marked corner.  A prime means the
bilinear dual from \eqref{scalar:theta}.  An invertible edge retains
its orientation, and reversing it replaces $g$ by $-g$.
These conventions agree with the marked diagrams of
\cite[\S\S4--5]{HLLPR26}.

\begin{proposition}\label{scalar:extract}
Under the hypotheses of \S\ref{scalar:vertices}, there is a function
$b:G\to\mathbb C^\times$ for which
\begin{gather}
 b(0)=-\frac1d,\qquad
 b(g)b(-g)=\frac{a(g)}n-\frac{\delta_{g,0}}d,
 \label{scalar:product}\\
 c\,a(g)\sum_{h\in G}\xi(g,h)^{-1}b(h)=b(g),
 \label{scalar:fourier}\\
 \frac{a(h-g)}n\sum_{j\in G}\xi(h,j)^{-1}
                \frac{b(g-j)b(j)}{a(j)}
   =b(-h)b(g)b(h-g)+\frac{\delta_{h,0}\delta_{g,0}}d.
 \label{scalar:cubic}
\end{gather}
The all-$R$ tetrahedral coefficients are
\begin{equation}\label{scalar:all-R}
 \ngTetrahedron{u}{v}{w'}{z}
 =\delta_{w,u+z}\,
   \frac{a(z)a(v)}{a(w)a(u+v)}\,
   \xi(w,u+v)^{-1}\frac{b(u+v)}d.
\end{equation}
All remaining tetrahedra are the coherent mixed evaluations specified
below.  Together with \eqref{scalar:rotation} and
\eqref{scalar:theta}, these coefficients determine the associator
of $\mathcal C$.
\end{proposition}

\begin{proof}
\emph{Mixed evaluations.}
The tetrahedra with six invertible edges evaluate to $1$; those
whose invertible edges form a three-edge star evaluate to $d$.
For two opposite invertible edges, with labels $g$ on the bottom
edge and $h$ directed from the top vertex to the interior vertex,
the value is $d\xi(g,h)$.  For one bottom invertible edge $g$, with
the top vertex labelled $v'_j$ in its outside corner and the
interior vertex labelled $v_i$ in its bottom corner, the value is
$\xi(g,i)\delta_{i,j}$.  Indeed, the first two evaluations cancel
coherent group or module multiplication with its inverse.  The
third leaves one mixed interchange and an $R$-loop.  Sliding the
single group edge in the fourth leaves
$\xi(g,i)B(v_i,v'_j)$.  These arguments also fix every nonzero
normalizing factor in the mixed rows.

\emph{One scalar function.}
Use the vertical channel basis
\[
 E_{h,j}=\ngVertical{h'}{j},\qquad P_x\quad(x\in G)
\]
of $\operatorname{End}(R^2)$.  The mixed normalization and
\eqref{scalar:theta} identify its algebra and trace with
\begin{equation}\label{scalar:channel-algebra}
 \operatorname{End}(R^2)=\mathbb C^G\oplus M_n(\mathbb C),\quad
 \operatorname{tr}(z,M)=\sum_xz_x+d\operatorname{Tr}(M),\quad
 P_x=d e_x,\quad E_{h,j}=d^{-1}e_{h,j}.
\end{equation}
In particular
\begin{equation}\label{scalar:vertical-gram}
 \operatorname{tr}(P_xP_y)=d^2\delta_{x,y},\quad
 \operatorname{tr}(E_{h,j}E_{u,v})=d^{-1}\delta_{j,u}\delta_{h,v},\quad
 \operatorname{tr}(P_xE_{h,j})=0.
\end{equation}
The indices here are the stacking indices, so the upper vertex is
the primed one.

Expand the horizontal channel
$H_{0g}=\ngHorizontal{0}{g}$ as
$\sum_{h,j}C^g_{h,j}E_{h,j}+\sum_x f_x^gP_x$.
Closing it against $E_{j,h}$ gives
\begin{equation}\label{scalar:zero-tetrahedron}
 \ngTetrahedron{0}{g}{j'}{h}
           =\frac{C^g_{h,j}}d.
\end{equation}
Insert a dimension-one $l$-loop in the left triangular face and
slide it to the three boundary vertices.  By
\eqref{scalar:normal-actions} and $v'_j=a(j)^{-1}v_{-j}$ the
multiplier is $\xi(l,h-j)$.  Thus $C^g_{h,j}=0$ for $h\ne j$.
More generally, the same insertion proves that a triangular face
whose marked unprimed charges sum to a nonzero element has zero
evaluation.

To compare the diagonal entries, insert a $h$-strand between the
two right external legs of $H_{0g}$, directed downwards.  Sliding
it across the $g$-vertex multiplies the channel by
$\xi(h,g)^{-1}$.  If the channel is expanded first, its
$h$-diagonal term is the unique term carried to the $0$-diagonal
term; the factors at the two paired vertices cancel.  Hence
\[
                C^g_{h,h}=\xi(h,g)^{-1}C^g_{0,0}.
\]
Define $b(g)=C^g_{0,0}$.  Closing against $P_x$ uses the
one-invertible-edge evaluation and gives
$d^2 f_x^g=\delta_{g,0}$.  We have proved the actual channel identity
\begin{equation}\label{scalar:base-channel}
 H_{0g}=b(g)\sum_h\xi(h,g)^{-1}E_{h,h}
                       +d^{-2}\delta_{g,0}\sum_xP_x.
\end{equation}
No coefficient has been introduced by comparing dimensions alone;
each is obtained by the nondegenerate trace pairing
\eqref{scalar:vertical-gram}.

Close \eqref{scalar:base-channel} to obtain
\[
 \ngTetrahedron{0}{k}{h'}{h}
                        =\xi(h,k)^{-1}\frac{b(k)}d.
\]
For a tetrahedron with vertex labels $(g,k-g,h',h-g)$, insert the
three sides of a $g$-labelled invertible triangle at its lower face.
Slide them to the adjacent vertices.  The translations in
\eqref{scalar:normal-actions} change the labels to $(0,k,h',h)$;
the other two corner actions give, respectively,
$a(h-g)/a(h)$ and $a(k-g)/a(k)$.  Consequently
\begin{equation}\label{scalar:translated-tetrahedron}
 \ngTetrahedron{g}{k-g}{h'}{h-g}
 =\frac{a(h-g)a(k-g)}{a(h)a(k)}
   \ngTetrahedron{0}{k}{h'}{h}.
\end{equation}
For general labels $(u,v,w',z)$, the left-face charge is
$u+z-w$, so the value vanishes unless $w=u+z$.
In that case set $g=u$, $h=w$, $k=u+v$ in
\eqref{scalar:translated-tetrahedron}.  This proves
\eqref{scalar:all-R}, including its support and all quadratic factors.

\emph{The rotation equation.}
Let $\ell(v_g)=b(g)$ be $d$ times the tetrahedron with the other
three vertices labelled $v_0$, using $v'_0=v_0$ at the top.
Their three marked corners point into the opposite triangular face.
The order-three rotation fixing the $g$-vertex permutes those
three marked zero vertices without changing their corner.
At the fixed vertex it performs the change of corner $P$.
Spherical isotopy therefore gives $\ell P=\ell$.
Expanding $Pv_g$ by \eqref{scalar:rotation} proves
\eqref{scalar:fourier}.  In particular
\begin{equation}\label{scalar:c-from-b}
                         c\sum_gb(g)=b(0).
\end{equation}

\emph{The scalar equations.}
We give the channel calculations of the three needed prism cuts,
including their dimension factors.  They make explicit why the
argument applies to either root of \eqref{scalar:dimension}.
For $H_{pq}=\ngHorizontal{p}{q}$, closing against the vertical
channels and using \eqref{scalar:all-R} gives
\begin{align}
 H_{pq}&=\sum_{h,j} C^{p,q}_{h,j}E_{h,j}+\sum_x f_x^{p,q}P_x,
 \label{scalar:general-channel}\\
 C^{p,q}_{h,j}
   &=\delta_{j,h+p}\,\xi(-h,q)b(p+q),\notag\\
 f_x^{p,q}&=d^{-2}a(p)\xi(x,q)\delta_{p+q,0}.\notag
\end{align}
Indeed the matrix coefficient before simplifying is
\[
 \delta_{j,h+p}\frac{a(h)a(q)}{a(j)a(p+q)}
                   \xi(j,p+q)^{-1}b(p+q),
\]
which reduces to the displayed expression by
\eqref{scalar:quadratic}.  The group coefficient is the
one-invertible-edge evaluation after the even permutation of the
tetrahedron exchanging the lower-left with the top vertex and the
lower-right with the interior vertex.  Its two remaining labels
are $v_p=a(p)v'_{-p}$ and $v_q$; it is therefore
$a(p)\xi(x,q)\delta_{p+q,0}$ divided by $d^2$.

The horizontal invertible channel $W_g$ has coordinates
\[
 W_g=\big((\xi(g,x))_x,\ a(g)X_gZ_{-g}\big)
             \quad\hbox{in }\mathbb C^G\oplus M_n(\mathbb C).
\]
The mixed rows give these coordinates directly.  Taking the trace
in \eqref{scalar:channel-algebra} gives
\begin{equation}\label{scalar:mixed-trace}
 \operatorname{tr}(W_uH_{pq})
       =na(u)\big(b(0)+d^{-1}\big)\delta_{p,u}\delta_{q,-u}.
\end{equation}
The other prism cut is zero: its intermediate trivalent space has
two invertibles and one $R$.  Therefore $b(0)=-d^{-1}$.

The cut of a prism with one horizontal unit edge gives
\begin{equation}\label{scalar:horizontal-gram}
 \operatorname{tr}(H_{pq}H_{rs})
     =d^{-1}B(v_p,v_r)B(v_q,v_s).
\end{equation}
For $p=r=0$, $q=g$, $s=-g$, its matrix component is
$n b(g)b(-g)/d$, and its group component is
$n\delta_{g,0}/d^2$.  The right side is $a(g)/d$.
This proves the product identity in \eqref{scalar:product}.
In particular every $b(g)$ is nonzero.

Here is the remaining cut, with its corner transports made
explicit.  Let $B$ also denote the matrix of the theta pairing and
put $A=BP$.  Then
\begin{equation}\label{scalar:cut-matrix}
 A_{h,j}=c\,a(h)a(j)\xi(h,j),\qquad
 (A^{-1})_{h,j}=\frac{\xi(h,j)^{-1}}{nc\,a(h)a(j)},\qquad
 A^{\mathsf t}=A.
\end{equation}
Bending a lower vertex to the opposite cut applies $A$; bending
the paired upper vertex applies $A^{-1}$.  Thus its effect on a
matrix channel is
\[
 \Phi(z,M)=(z,AM^{\mathsf t}A^{-1}),\qquad
 \Phi(E_{h,j})_{i,l}=d^{-1}A_{i,j}(A^{-1})_{h,l}.
\]
This is a trace-preserving anti-automorphism.  In the product of
three right-cut coefficients the common matrices $A,A^{-1}$
cancel in the cyclic trace.

It suffices to use the prism
\[
                 \ngPrism{0}{0}{0}{p_1}{p_2}{p_3},
                 \qquad p_1+p_2+p_3=0.
\]
The two tetrahedra on its first cut, with internal dual labels
$v'_s,v_s$, have values
\[
 \frac{b(-s)}{d\,a(s)},\qquad
 \frac{a(p_3)a(s)\xi(p_1,p_2+s)}{d\,a(p_2+s)}b(p_2+s).
\]
Putting $j=p_2+s$ gives the first evaluation
\begin{equation}\label{scalar:prism-left}
 \frac{a(p_3)}{d^2}
       \sum_j\xi(p_1,j)\frac{b(p_2-j)b(j)}{a(j)}.
\end{equation}
For the second cut, \eqref{scalar:general-channel} with $p=0$
makes the $R$-channel matrices diagonal.  Their cyclic trace is
$n\prod_i b(p_i)$, and its dimension factor is $d^{-2}$.
The group channels contribute only when all $p_i=0$; summing
their $n$ scalar components gives $n/d^3$.  Thus the second
evaluation is
\begin{equation}\label{scalar:prism-right}
          \frac{n}{d^2}\prod_{i=1}^3 b(p_i)
                    +\frac{n}{d^3}\prod_{i=1}^3\delta_{p_i,0}.
\end{equation}
The two expressions evaluate the same closed spherical diagram.
Set $(p_1,p_2,p_3)=(-h,g,h-g)$ and cancel $n/d^2$.
This is exactly \eqref{scalar:cubic}.

\emph{Recovery of the associator.}
The invertible edges of an admissible tetrahedron form one of the
following configurations: all six edges, a three-edge star, two
opposite edges, one edge, or no edge.  Indeed, two invertible edges
at a vertex force its third edge to be invertible.  Proper
tetrahedral rotations reduce the first four configurations to the
mixed rows above; the last is \eqref{scalar:all-R}.
The maps $P$ and the bilinear duality prescribe every change of
marked corner.

To recover a matrix of the associator, form its two fusion-tree
bases and close one tree against the trace-dual of a tree from the
other basis.  The result is its tetrahedral coefficient, with the
specified trace-normalization factors.  Nondegeneracy of the
pairings makes this an invertible change of coordinates.
Consequently equality of the marked tetrahedral table gives
equality of all associator matrices in these bases.  This is also
the coefficient identification in \cite[Theorem~5.3]{LPRV26}.
Here all the matrices come from an existing category, so their
invertibility, unit constraints and pentagon are already supplied
by that category.  The table recovers its tensor structure.
\end{proof}

\subsection{The finite quantum dilogarithm equations}
\label{scalar:quantum-dilogarithm}

For a nondegenerate even quadratic form $q$ on $G$ write
\[
 \langle x,y\rangle_q=\frac{q(x+y)}{q(x)q(y)},\qquad
 \widehat E(w)=\frac1{\sqrt n}\sum_{x\in G}
                         \langle w,x\rangle_q^{-1}E(x),
\]
using the positive real square root of $n$ to fix the convention.
The normalization needed for the Leavitt construction consists of
nonzero $E(x)$ and $\lambda$ satisfying
\begin{gather}
 E(0)^2=\sqrt n\,E(0)+1,\qquad
 E(x)E(-x)=q(x)^{-1}\quad(x\ne0),\label{scalar:FQD-product}\\
 \widehat E(x)=\lambda q(x)E(x),\qquad
 \lambda^3=\frac1{\sqrt n}\sum_xq(x)^{-1},\label{scalar:FQD-fourier}\\
 \langle x,y\rangle_q E(x)E(y)
   =-\lambda E(0)+\frac1{\sqrt n}\sum_z
                 E(y-z)E(z)q(z)E(x-z).
 \label{scalar:FQD-pentagon}
\end{gather}
The constant $-\lambda E(0)$ is nonzero.  Equation
\eqref{scalar:FQD-pentagon} is the finite quantum dilogarithm
identity of \cite[Definition~4, equation~(32)]{RW26}.
We retain the normalization explicitly, including when $n=4$;
this is the convention in \cite[Remark~3]{RW26}.

\begin{lemma}\label{scalar:dictionary}
The scalar data extracted in Proposition~\ref{scalar:extract}
give a normalized finite quantum dilogarithm by
\begin{equation}\label{scalar:dictionary-formulas}
 q_{\rm T}=a^{-1},\qquad E_{\rm T}=\sqrt n\,b,\qquad
 \lambda_{\rm T}=(\sqrt n\,c)^{-1},\qquad
 E_{\rm T}(0)=-\frac{\sqrt n}{d}.
\end{equation}
\end{lemma}

\begin{proof}
The polar pairing of $q_{\rm T}$ is $\xi$ by
\eqref{scalar:quadratic}.  Equations
\eqref{scalar:dimension} and \eqref{scalar:product} give
\eqref{scalar:FQD-product}, and
\eqref{scalar:rotation} and \eqref{scalar:fourier} give
\eqref{scalar:FQD-fourier}.  We verify the remaining change of
variables directly, writing $q,E,\lambda$ for the quantities in
\eqref{scalar:dictionary-formulas}.

Substitute $(g,h)=(x,-y)$ in \eqref{scalar:cubic} and rescale.
The result is
\begin{equation}\label{scalar:FQD-quadratic-sum}
 \frac1{\sqrt n}\sum_z E(z)q(z)E(x-z)\xi(z,y)
   =q(x+y)E(-x-y)E(x)E(y)-nE(0)\delta_{x,0}\delta_{y,0}.
\end{equation}
Put $p_x(z)=q(z)E(z)E(x-z)$. Replace $y$ by $-w$, multiply by
$\widehat E(w)$, and use the identity
\[
 q(w)E(w)E(-w)=1+\sqrt n E(0)\delta_{w,0}.
\]
Together with $E(0)^2=1+\sqrt n E(0)$ this gives, also at $x=0$
or $w=0$,
\[
 \widehat E(w)\widehat p_x(w)
      =E(x)\widehat E(w-x)+\sqrt n\,\lambda E(0)\delta_{w,0}.
\]
Apply inverse Fourier transform in $w$.  The product on the left
becomes the normalized convolution of $E$ with $p_x$, and the
shift on the right becomes $\xi(x,y)E(x)E(y)$.
Rearranging gives \eqref{scalar:FQD-pentagon}.
\end{proof}

\subsection{Essential surjectivity of the Leavitt construction}
\label{scalar:leavitt-subsection}

We now identify the tensor category, rather than merely its scalar
equations.  The argument uses two injections between finite sets;
it does not require a gauge identification between the tetrahedral
and Leavitt presentations.

Fix $n=4k$.  Let $\mathcal S_n$ be the pairs $(q,E)$ satisfying
\eqref{scalar:FQD-product}--\eqref{scalar:FQD-pentagon}, modulo
$\operatorname{Aut}(G)$.  The scalar $\lambda$ is determined by
$q,E$, since $\lambda=\widehat E(0)/E(0)$.
Let $\mathcal T_n$ be the tensor-equivalence classes of complex
near-group categories with pointed part $\operatorname{Vec}_G$,
nondegenerate symmetric mixed interchange, and $\nu_2(R)=1$.
Every near-group category admits a spherical structure
\cite[Theorem~1.3]{Thornton11}.  For the fusion rule $G+n$ this
structure is unique: a tensor automorphism of the identity acts
on $R$ by a scalar $r$ satisfying $r^2=r$, because $R$ is a
summand of $R^2$; hence $r=1$, and the summands $\alpha_g$ of
$R^2$ also have scalar $1$.  Thus the conditions defining
$\mathcal T_n$ are conditions on its tensor-equivalence classes.
Ocneanu rigidity makes $\mathcal T_n$ finite
\cite[Theorem~2.28]{ENO05}.

\begin{proposition}\label{scalar:leavitt}
The Radchenko--Wheeler construction induces a bijection
\[
                 \mathcal S_n\longrightarrow\mathcal T_n.
\]
\end{proposition}

\begin{proof}
\emph{Construction and its image.}
For $(q,E)\in\mathcal S_n$ put $d=-\sqrt n/E(0)$.
The algebraic construction of \cite[\S5.4, Theorem~12]{RW26}
gives a fusion category $\mathcal L(q,E)$ of type $G+n$.
Its generators $S_g,S'_g,T_g,T'_g$ satisfy algebraic
inclusion--projection relations
\[
 S'_gS_h=T'_gT_h=\delta_{g,h},\quad
 S'_gT_h=T'_gS_h=0,\quad
           \sum_gS_gS'_g+\sum_gT_gT'_g=1.
\]
Its pointed part is strict, and
$\alpha_h(U_g)=\langle h,g\rangle_qU_g$ makes its mixed pairing
perfect.  The formulas for $\rho(S_0)$ and $\rho(S'_0)$ in that
construction give
\[
 dS'_0\rho(S_0)=d\rho(S'_0)S_0=1,\qquad dS'_0S_0=d.
\]
Thus $S_0$ and $dS'_0$ are a self-duality with loop $d$.
In the unique spherical structure its dimension is
$\nu_2(\rho)d$.  It must satisfy the dimension equation
\eqref{scalar:dimension}; of $d$ and $-d$, only $d$ does.
Consequently $\nu_2(\rho)=1$ and $\dim\rho=d$.
The self-dual invertible has indicator $1$ in the strict pointed
subcategory with dimensions $1$.
The resulting category therefore lies in $\mathcal T_n$.

All identities required by the Leavitt construction have been
included in the definition of $\mathcal S_n$.  In particular its
use at $n=4$ does not apply the $|G|>4$ implication in
\cite[Theorem~5]{RW26} to an unnormalized solution.

\emph{Injectivity of Leavitt reconstruction.}
The following invariant is the inverse of the construction
\cite[\S5.5]{RW26}.  In the category choose $L_g:\alpha_gR\to R$,
and choose $T_0:R\to R^2$ in the common trivial line
\begin{equation}\label{scalar:intrinsic-trivial-line}
 (L_g\otimes1_R)(1_{\alpha_g}\otimes T_0)=T_0L_g
                          \quad(g\in G).
\end{equation}
The perfect mixed pairing makes this line one-dimensional.
Choose $u_g:R\to R\alpha_g$ so that $D_g$ acts identically on
$\operatorname{Hom}(\mathbf1,R^2)$, and put $T_g=D_{-g}T_0$.
The endomorphism $D_g$ is independent of the scale of $L_g$:
the normalization determines the reciprocal scale of $u_g$.
Let $T'_h$ be the coordinate projections with
$T'_hT_g=\delta_{h,g}1_R$.
Then
\begin{equation}\label{scalar:intrinsic-E}
 \frac{E(g)}{\sqrt n}\,1_R
   =T'_0(T'_0\otimes1_R)(1_R\otimes T_g)T_0
\end{equation}
in a Leavitt category.  Substituting the construction's formula
for $\rho(T_g)$ proves this equality: the two $T'_0$ factors and
the final $T_0$ select the $h=j=0$ term, whose coefficient is
$E(g)/\sqrt n$.
The expression is unchanged by simultaneous rescaling of the
$T_g$ and reciprocal rescaling of the $T'_g$.  It is preserved
by tensor equivalences, with the induced relabelling of $G$.
Moreover
\[
 q(g)=\big(E(g)E(-g)\big)^{-1}\quad(g\ne0),\qquad q(0)=1.
\]
Thus two Leavitt categories can be tensor equivalent only if
their data differ by a group automorphism.  This proves the
injection $\mathcal S_n\hookrightarrow\mathcal T_n$, and in
particular proves that $\mathcal S_n$ is finite.

\emph{The reverse inequality.}
For each member of $\mathcal T_n$ choose the algebraic
normalization of Lemma~\ref{scalar:normal-form} and extract its
tuple by Proposition~\ref{scalar:extract}.
Lemma~\ref{scalar:dictionary} gives an element of $\mathcal S_n$.
If two chosen tuples have the same orbit in $\mathcal S_n$, relabel
one of them so that their pairs $(q_{\rm T},E_{\rm T})$ agree.
Then $a=q_{\rm T}^{-1}$ and $b=E_{\rm T}/\sqrt n$ agree, as do
\[
 d=-\frac{\sqrt n}{E_{\rm T}(0)},\qquad
 c=\frac1{\sqrt n\,\lambda_{\rm T}},\qquad
 \xi(x,y)=\frac{q_{\rm T}(x+y)}{q_{\rm T}(x)q_{\rm T}(y)}.
\]
Their full tetrahedral tables and corner transports therefore
agree.  The last part of Proposition~\ref{scalar:extract} identifies
their associators and gives a tensor equivalence.
The chosen extraction is consequently an injection
$\mathcal T_n\hookrightarrow\mathcal S_n$.

The finite sets have equal cardinalities, so the already
constructed injection $\mathcal S_n\hookrightarrow\mathcal T_n$
is surjective.  This proves the proposition.  Notice that the
argument uses tetrahedral tables only for categories already
known to exist; it does not infer reconstruction from a subsystem
of necessary scalar equations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{scalar:main}]
The category $\mathcal N_+$ satisfies the three extraction
hypotheses by Lemmas~\ref{l:nu2}, \ref{l:hyp} and
\ref{l:strict}.  Its spherical dimension is $d_-$.
Proposition~\ref{scalar:extract} gives its scalar presentation,
and Proposition~\ref{scalar:leavitt} gives a Leavitt realization.
The unique spherical structure makes the dimension in that
realization $d_-$, so $E_{\rm L}(0)=-\sqrt n/d_-$.
Its intrinsic datum is exactly \eqref{scalar:intrinsic-E}, followed
by the product formula for $q_{\rm L}$, and is unique up to
$\operatorname{Aut}(G)$.
\end{proof}

All parameters in these scalar presentations are algebraic.
For example, the set of labelled pairs in $\mathcal S_n$ is
finite, because $\operatorname{Aut}(G)$ is finite.  The possible
quadratic forms take root-of-unity values, and the displayed
normalized equations have algebraic coefficients.  If a
coordinate of $E$ were transcendental, its orbit under
$\operatorname{Aut}(\mathbb C/\overline{\mathbb Q})$ would be
infinite, contrary to finiteness.  The same conclusion follows
from \cite[Theorem~8]{RW26}.

Theorem~\ref{scalar:main} is an algebraic identification for every
integral Flohr parameter.  A Hermitian reflection equation and a
positive definite structure are additional conditions.  They are
not used in its proof.

\section{Frobenius--Schur exponents and indicators}\label{s:fs}

This section computes the Frobenius--Schur exponent of $\mathcal N_+$, of its Morita
duals and of its central quotients (Theorem~\ref{t:exp}), and all higher
Frobenius--Schur indicators of $R$ (Theorem~\ref{t:ind}). The fourth indicator shows that
no Galois conjugate of $\mathcal N_+$ is defined over a real field
(Corollary~\ref{c:real}). Here $n=4k$. The corresponding statements for
$n\equiv2\pmod4$ are in Proposition~\ref{p:n2fs}.
For general stretched near-group categories, Schopieray, Wang and Yu give
coprime-index indicator formulas and constraints on the exponent
\cite[Thm.~3.9, Cor.~3.10]{SWY26}.

\subsubsection*{Strategy}
Both quantities are read off the double. The Frobenius--Schur exponent is the order of the
twist of $Z(\mathcal N_+)$ \cite{NS}, which is explicit in Proposition~\ref{p:zmd}. For the
central quotients one first determines which simple objects of the double survive. The
indicators are given by the formula of Ng and Schauenburg as a sum over the simple objects
of the double, weighted by their dimensions and by the multiplicity of $R$ in their image
in $\mathcal N_+$. With the closed modular data, that sum is a combination of quadratic
Gauss sums, which we evaluate. We use the labels $a_g,b_g,c_{a,s},d_{b,s}$ of
Proposition~\ref{p:zmd}.

Let $L=\operatorname{lcm}(n,m)=4k(k+1)$, so $nm=4L$. For $h^2\mid n$ let $H_h\le\Z_n$ have
order $h$. By Remark~\ref{r:pointed}, the central lift of $x\in\Z_n$ has twist
$e(-x^2/n)$, and two lifts braid by $\beta(x,y)^2=e(-2xy/n)$. For $x,y\in H_h=h'\Z_n$ these
are $e(-h'^2i^2/n)=e(-ni^2/h^2)=1$ and $1$, as $h^2\mid n$. So the lifts of $H_h$ form a
Tannakian subcategory $\mathcal T_h\subset Z(\mathcal N_+)$, and we put
$\mathcal Q_h=(\mathcal N_+)_{H_h}$. Then $Z(\mathcal Q_h)$ is the de-equivariantisation of
the centraliser of $\mathcal T_h$ \cite[Thm.~3.20]{DMNO}. Thus $\mathcal Q_1=\mathcal N_+$, $\mathcal Q_2=\cD$
(Theorem~\ref{t:double}(3)) and, for $k=\nu^2$, $\mathcal Q_{2\nu}=\mathcal F_\nu$
(Theorem~\ref{t:square}). In this section $s$ denotes the charge label of
Proposition~\ref{p:zmd}, not $\gcd(h,h')$. On $\cD_h$ we use the spherical structure induced
from $\mathcal N_+$. Twist orders are orders of $\operatorname{diag}(\theta_X)$ with
$\theta_{\mathbf 1}=1$, without the central-charge factor of the vertex operator algebra
$T$-matrix.

\begin{theorem}\label{t:exp}
For every $k$ and every $h\mid n$,
\[
 \operatorname{FSexp}(\mathcal N_+)=\operatorname{FSexp}(\cD_h)=4L=16k(k+1)=n(n+4),
\]
and for $h^2\mid n$
\[
 \operatorname{FSexp}(\mathcal Q_h)=\begin{cases}4L,&h\text{ odd},\\ L,&h\text{ even},
 \end{cases}\qquad\operatorname{ord}\big(\theta_{\operatorname{Rep}\widehat W_k}\big)=L .
\]
The same holds for all Galois conjugates.
\end{theorem}
\begin{proof}
\emph{$\mathcal N_+$ and $\cD_h$.} The Frobenius--Schur exponent of a spherical fusion
category is the order of the twist of its double \cite{NS}. By Proposition~\ref{p:zmd},
$\theta_{[x,s]}=e(h_x-s^2/4n+s/2)$. For $a_g=[W_k,2g]$ and $b_g=[X,2g]$ the lowest weight
$h_x$ is $0$, so $\theta=e(-g^2/n)$, of order dividing $n$. Also
\[
 \theta_{c_{a,s}}=e\Big(\frac{a^2}{4n}-\frac{s^2}{4n}+\frac s2\Big),\qquad
 \theta_{d_{b,s}}=e\Big(\frac{b^2}{4m}-\frac{s^2}{4n}+\frac s2\Big),
\]
with $a\equiv s$ and $b\equiv s\pmod 2$ (the shift $-n/4=-k$ in $h_x$ is an integer). All
these orders divide $\operatorname{lcm}(4n,4m)=4L$. For $d_{1,1}$,
\[
 \theta_{d_{1,1}}=e\Big(\frac1{4m}-\frac1{4n}+\frac12\Big)=e\Big(\frac12-\frac{1}{nm}\Big)
 =e\Big(\frac{2L-1}{4L}\Big),
\]
of order exactly $4L$, as $2L-1$ is odd. So $\operatorname{FSexp}(\mathcal N_+)=4L$, and
$\cD_h$ has the same double (Theorem~\ref{t:dual}).

\emph{Which labels survive in $Z(\mathcal Q_h)$.} By Proposition~\ref{p:zmd},
$S_{a_g,[y,s]}=e(gs/n)S_{\mathbf 1,[y,s]}$ for the $c$- and $d$-types, so the monodromy
$S_{a_g,Y}S_{\mathbf 1,\mathbf 1}/(S_{\mathbf 1,a_g}S_{\mathbf 1,Y})$ of the lift $a_{h'}$ of
the generator of $H_h$ with $Y=c_{a,s}$ or $d_{b,s}$ is $e(h's/n)=e(s/h)$. So the labels in the centraliser are those with $h\mid s$. Passing to the
de-equivariantisation identifies free orbits and splits fixed points, and every resulting
simple object has the twist of the label it comes from. In particular $c_{2,0}$ and
$d_{2,0}$ always survive, with twists $e(1/n)$ and $e(1/m)$, of orders $n$ and $m$. So $L$
divides the twist order of $Z(\mathcal Q_h)$.

\emph{$h$ even.} Put $r=n/h^2$ and $s=hv$. Then $s$ is even, so the theta index is even, say
$2u$, and the twists are $e(u^2/n-v^2/4r)$ and $e(u^2/m-v^2/4r)$ (the term $s/2=hv/2$ is an
integer). As $4r\mid n$, their orders divide $L$, and so the order is $L$.

\emph{$h$ odd.} Then $4\mid r=n/h^2$, and $d_{1,h}$ survives, with twist
\[
 e\Big(\frac1{4m}-\frac{h^2}{4n}+\frac h2\Big)=e\Big(\frac1{4m}-\frac1{4r}+\frac h2\Big)
 =e\Big(\frac{r-m+2hmr}{4mr}\Big).
\]
Here $m-r=(h^2-1)r+4$ with $v_2((h^2-1)r)\ge3+2=5$, so $v_2(r-m)=2$. $v_2(2hmr)\ge5$, so the numerator has $2$-adic valuation exactly $2$. The denominator has
valuation $2+v_2(m)+v_2(r)$, so the $2$-part of the order of this twist is
$2^{v_2(m)+v_2(r)}$. As $h$ is odd, $v_2(r)=v_2(n)$, so this is the $2$-part of $nm=4L$.
The odd part of $4L$ divides $\operatorname{lcm}(n,m)$, the order of the labels $c_{2,0}$,
$d_{2,0}$. So the order is $4L$.

\emph{$\operatorname{Rep}\widehat W_k$.} By Theorem~\ref{t:double}(4),
$Z(\mathcal Q_2)\simeq\operatorname{Rep}\widehat W_k\boxtimes\mathcal
C(\Z_{2k},q)^{\rm rev}$. The images of $c_{2,0}$ and $d_{2,0}$ have charge $s=0$, so they
centralise the pointed factor and lie in $\operatorname{Rep}\widehat W_k$. So $L$ divides
its twist order. Conversely its twist order divides that of $Z(\mathcal Q_2)$, which is
$L$ by the case $h=2$.

\emph{Galois conjugates.} A Galois automorphism raises each twist to a power prime to its
order, so all orders are unchanged.
\end{proof}

Tucker expresses near-group indicators through Gauss sums of the double
\cite{Tuc19}. Here the parity sectors must be kept. For $4\mid N$, $\iota\in\{0,1\}$ and
$\ell\ge1$ put
\[
 H_N^\iota(\ell)=\sum_{\substack{x\in\Z_{2N}\\ x\equiv\iota\,(2)}}e\Big(\frac{\ell
 x^2}{4N}\Big),\qquad g_N^\iota(\ell)=N^{-1/2}H_N^\iota(\ell),
\]
with positive square roots.

\begin{theorem}\label{t:ind}
For $\mathcal N_+$ with its spherical structure, $d(R)=d_-$,
\begin{equation}\label{e:ind}
 \nu_\ell(R)=\frac14\sum_{\iota=0}^1(-1)^{\ell\iota}\Big(|g_n^\iota(\ell)|^2-
 g_m^\iota(\ell)\,\overline{g_n^\iota(\ell)}\Big).
\end{equation}
In particular $\nu_{2u}(R)=\gcd(u,n)$ for odd $u$, and $\nu_4(R)=1+i$. The indicators of
a Galois conjugate are the images of \eqref{e:ind} under the corresponding embedding.
Its fourth indicator is $1\pm i$.
\end{theorem}
\begin{proof}
\emph{The trace formula.} By \cite[Thm.~4.1]{NS},
$\nu_\ell(R)=\dim(\mathcal N_+)^{-1}\sum_Y\theta_Y^\ell\,d(Y)\,[I(Y):R]$, summed over the
simple objects $Y$ of $Z(\mathcal N_+)$, where $[I(Y):R]$ is the multiplicity of $R$ in the
image of $Y$ in $\mathcal N_+$. The Frobenius--Perron dimensions of the four types are
$1,1+d_+,2+d_+,d_+$ (Proposition~\ref{p:zmd}), and those of their images in $\mathcal N_+$
are the same. An image of dimension $1$ is invertible, and an image of dimension
$\lambda+\mu d_+$ with $\lambda,\mu\in\Z_{\ge0}$ contains $R$ exactly $\mu$ times, since
$d_+$ is irrational. So $[I(Y):R]=0$ for the $a$-type and $1$ for the $b$-, $c$- and
$d$-types. Their spherical dimensions are $1+d$, $2+d$ and $d$, with $d=d_-$.

\emph{The three sums.} Summing $\theta_Y^\ell$ over each type gives, with
$H_N^\iota=H_N^\iota(\ell)$,
\[
 B=\overline{H_n^0},\qquad
 C=\tfrac14\big((H_n^0-2)\overline{H_n^0}+(-1)^\ell H_n^1\overline{H_n^1}\big),\qquad
 D=\tfrac14\big((H_m^0-2)\overline{H_n^0}+(-1)^\ell H_m^1\overline{H_n^1}\big).
\]
For $B$, $\theta_{b_g}^\ell=e(-\ell(2g)^2/4n)$ up to an integer, summed over $g\in\Z_n$.
This is $\overline{H^0_n}$. For $C$ and $D$, the labels $c_{a,s}$ are pairs (theta index,
charge) of the same parity with $1\le a\le n-1$, modulo $(a,s)\sim(n-a,s+n)$. Summing
over all $a\in\Z_{2n}$ instead counts each label four times ($\pm a$ and the
identification), and adds the endpoints $a\in\{0,n\}$ with twist $1$. This is the factor
$\tfrac14$ and the $-2$. The factor $e(\ell s/2)$ is $(-1)^\ell$ for odd $s$ and $1$ for
even $s$, which gives the sign on the odd sector. The same holds for $D$ with theta index
modulo $2m$.

\emph{The formula.} The numerator is $(d+1)B+(d+2)C+dD$. The endpoint terms $-2\overline
{H_n^0}/4$ in $C$ and $D$ cancel against $B$, since $(d+1)-\tfrac12(d+2)-\tfrac12d=0$. Dividing
by $\dim\mathcal N_+=n+d^2=n(d+2)$ and using $d/(d+2)=-\sqrt{n/m}$ (from $d^2=nd+n$ and
$d<0$) gives \eqref{e:ind}.

\emph{$\ell=2u$, $u$ odd.} If $v_2(N)=2$, then $H_N^0(2u)=\sum_{x\in\Z_N}e(2ux^2/N)$ vanishes
(a quadratic Gauss sum modulo $N$ with $v_2(N)=2$ and odd multiplier), and
$H^1_N(2u)$ is the full sum over $\Z_{2N}$, of modulus $2\sqrt{N\gcd(u,N)}$. If
$v_2(N)>2$, the shift $x\mapsto x+N/2$ multiplies the terms of $H_N^1(2u)$ by $-1$, so it
vanishes, and $H_N^0(2u)$ has modulus $2\sqrt{N\gcd(u,N)}$. So
$(g_N^0,g_N^1)$ is $(0,z_N)$ or $(z_N,0)$ with $|z_N|^2=4\gcd(u,N)$. Exactly one of $n$
and $m=n+4$ has $v_2=2$, so the mixed term in \eqref{e:ind} vanishes, and
$\nu_{2u}(R)=\tfrac14\cdot4\gcd(u,n)=\gcd(u,n)$.

\emph{$\ell=4$.} Let $A_v=v^{-1/2}\sum_{x\in\Z_v}e(x^2/v)$, with $A_1=1$. Classically
$A_v=1+i,1,0,i$ for $v\equiv0,1,2,3\pmod4$. Splitting $x\in\Z_{8v}$ by parity gives
$(g_{4v}^0(4),g_{4v}^1(4))=2(A_v,1+i-A_v)$. For $v\equiv0,1,2,3\pmod4$ these are twice
$(1+i,0),(1,i),(0,1+i),(i,1)$. Each has squared norm $8$, and the Hermitian pairing
$g^0_{4v'}\overline{g^0_{4v}}+(-1)^{4}g^1_{4v'}\overline{g^1_{4v}}$ of each with its
predecessor ($v'=v+1$) is $4(1-i)$. With $n=4k$, $m=4(k+1)$, \eqref{e:ind} gives
$\nu_4(R)=\tfrac14(8-4(1-i))=1+i$.

\emph{Galois conjugates.} Indicators are traces of the pivotal rotation on
$\operatorname{Hom}(\mathbf 1,R^{\otimes\ell})$, so transporting the category and its
pivotal structure by an automorphism of $\mathbb C$ transports them by the same
automorphism.
\end{proof}

For $k\le3$, \eqref{e:ind} agrees with direct evaluation of the sum of \cite[Thm.~4.1]{NS}
from Proposition~\ref{p:zmd}, for all $\ell\le 4L$ (\path{fs_indicator_check.py}).

\begin{corollary}\label{c:real}
No Galois conjugate of $\mathcal N_+$ is equivalent to a fusion category defined over a
subfield of $\mathbb R$, or to its tensor-opposite category. The field of moduli of
$\mathcal N_+$ contains $\Q(i)$.
\end{corollary}
\begin{proof}
The pivotal structure is unique (\S\ref{s:hyp}), so tensor equivalences preserve
indicators. A category defined over a real field is equivalent to its complex conjugate,
which has $\nu_4(R)=\overline{1\pm i}=1\mp i$. This is impossible. Passing to the opposite
tensor product inverts the pivotal rotation, which conjugates its trace, so the same
argument applies. Every automorphism of $\mathbb C$ fixing the equivalence class fixes
$\nu_4(R)=1\pm i$, hence fixes $i$.
\end{proof}

\section{The fermionic members of Flohr's family}\label{s:n2}

We now complete the construction for
$k\in\tfrac12+\Z_{\ge0}$, or equivalently $n=4k\equiv2\pmod4$.
The order-two module $J$ then has half-integral conformal weight, so the
extension $V_{n+2}\oplus J$ is a vertex operator superalgebra. Its even
subalgebra $V_{n+2}$ remains strongly rational. The near-group category
$\mathcal N_+$, its Drinfeld centre and the lattice VOA realising that
centre are constructed from the even subalgebra and its even-lattice
extension, and survive this change of parity.

There are two parts to the representation theory. Theorem~\ref{t:n2}
extends the simple-module classification, near-group construction and
Morita theory to these parameters. Proposition~\ref{p:n2NS} treats the
superalgebra itself: it determines the Neveu--Schwarz simples, their
characters and fusion rules, and lists the Ramond modules. The fourth
Frobenius--Schur indicator is computed in Proposition~\ref{p:n2fs}.
Together with the odd-$n\ge3$ construction of \cite{ERt}, this gives
near-group categories of type $\Z_n+n$ and VOA realisations of their
centres for every $n\ge2$.

The distinction between the two parity cases concerns the extension by
$J$. For $4\mid n$ it is bosonic and leads to $\widehat W_k$ and the
central quotient $\cD$; here $J$ generates super vector spaces, and that
order-two de-equivariantisation is unavailable
(Remark~\ref{r:n2no}). Proposition~\ref{p:shiftedcentres} also gives the shifted ribbon
realisation of $Z(\mathcal N_+)$ in this parity. The scalar reconstruction of
\S\ref{s:scalar} and the square-parameter results are stated for
integral $k$; no extension of those statements is asserted in this section.

\subsection{The even subalgebra and its near-group category}

Throughout this section $n\equiv2\pmod4$, $n\ge2$, $m=n+4$, $c=1-6n$,
$k=n/4$ and $V=V_{n+2}$. Put
\[
 t=\delta=\frac{n+2+\sqrt{nm}}2,
 \qquad t+t^{-1}=n+2,
 \qquad (t-1)^2=nt,
 \qquad (t+1)^2=mt.
\]
Since $nm=(n+2)^2-4$ is not a square, $t$ is irrational. We use the
objects and notation of \S\S\ref{s:lattice}--\ref{s:voa}, with $V$ in
place of $W_k$; in particular $U=V\oplus X$, $M_n=J\oplus Y$,
$\cC=\operatorname{Rep}V$, $A'=\mathbf 1\oplus X$ and
$\mathcal N=\cC_{A'}$.

Three changes must be checked in the earlier arguments. The object $J$
has twist $-1$; the lattice $\Z\beta$ with $(\beta,\beta)=n/2$ is odd;
and the two $J$-fixed simples $A_{n/2}$ and $B_{m/2}$ have monodromy
$-1$ with $J$. The even lattice and the algebra $A'$ are unchanged.
Moreover $J\boxtimes M_n$ is still a boson because both factors have
twist $-1$. The first step is to prove invertibility of $J$ without the
bosonic orbifold argument.

\begin{lemma}\label{l:JJ}
Let $n\ge1$ be such that $V_{n+2}$ is strongly rational and $Y$ is its unique simple
module of least lowest weight $-n/4$. Then $J$ is invertible in
$\operatorname{Rep}V_{n+2}$, and $J\otimes J\cong V_{n+2}$.
\end{lemma}
\begin{proof}
Step (a) of the proof of Theorem~\ref{t:class} uses only these two hypotheses and the
character $\chi_{V}=\tfrac12(\Lambda_{n,n}-\Lambda_{m,m})$, which is known for every $n$
(\S\ref{s:lattice}). It shows that the dimension lemma \cite[Lemma~6.3]{ERt} applies, and gives
for every simple module $M$,
\[
 \FPdim M=\lim_{\epsilon\downarrow0}\frac{\chi_M(i\epsilon)}{\chi_{V}(i\epsilon)} .
\]
By the transformation formula
$\Lambda_{a,N}(-1/\tau)=(2N)^{-1/2}\sum_{b\bmod2N}e(-ab/2N)\Lambda_{b,N}(\tau)$, whose
leading term as $\tau\to i\infty$ is the term $b=0$, one has
$\Lambda_{a,N}(i\epsilon)\sim(2N)^{-1/2}e^{\pi/12\epsilon}$ for every $a$. Hence
$\chi_J=\tfrac12(\Lambda_{0,n}-\Lambda_{0,m})$ and $\chi_V$ have the same leading term
$\tfrac12\big((2n)^{-1/2}-(2m)^{-1/2}\big)e^{\pi/12\epsilon}$, and $\FPdim J=1$. A simple
object of Frobenius--Perron dimension $1$ in a fusion category is invertible. Finally $J$
is self-contragredient. Indeed $A(V_{n+2})$ is generated by $[T]$ and $[\Psi]$, and $\Psi$ has
even weight $2n$, so a simple module and its contragredient have the same character of
$A(V_{n+2})$ on their lowest weight spaces. Therefore $J\otimes J\cong J\otimes J^*\cong
V_{n+2}$.
\end{proof}

The lemma applies to $n=4k$ as well (Proposition~\ref{p:zhu}), and there it gives a
proof of $J\otimes J\cong W_k$ that does not use the orbifold theorem.

\begin{theorem}\label{t:n2}
Let $n\equiv2\pmod4$, $n\ge2$.
\begin{enumerate}
\item $V_{n+2}$ is strongly rational. It has exactly $2n+6$ simple modules $V,X,J,Y$,
  $A_a$ $(1\le a<n)$, $B_b$ $(1\le b<m)$, with the characters and lowest weights of
  Theorem~\ref{t:class}. All are self-dual, and the modular data of $\cC$ is the theta
  modular data.
\item $J\otimes J\cong V$, $\theta_J=-1$ and $d(J)=1$, so $J$ generates a copy of the
  category of super vector spaces. Moreover $J\otimes X\cong Y$, $J\otimes A_a\cong
  A_{n-a}$ and $J\otimes B_b\cong B_{m-b}$. The monodromy of $J$ with $A_a$ is $(-1)^a$
  and with $B_b$ is $(-1)^b$. So $\cC'$ has the $n+4$ simple objects $V,X,J,Y$, $A_a$
  and $B_b$ with $a,b$ even, on which $J$ acts freely, and the two $J$-fixed simple
  objects $A_{n/2}$, $B_{m/2}$ lie in $\cC''$.
\item $\mathcal N_+=\cC'_{A'}$ is a near-group category of type $\Z_n+n$, with
  $\FPdim R=\delta-1$ and $d(R)=\tfrac12(n-\sqrt{nm})$. It satisfies {\rm(H1)--(H3)} of
  \S\ref{s:hyp}, with $\beta(x,y)=e(-xy/n)$.
\item $Z(\mathcal N)\simeq\cC\boxtimes\mathcal P^{\rm rev}$, and $Z(\mathcal N_+)$ is the
  de-equivariantisation of $\cC'\boxtimes\mathcal P_{\rm even}\oplus\cC''\boxtimes\mathcal
  P_{\rm odd}$ by the boson $b=J\boxtimes M_n$. It has rank $n(n+3)$, and its modular data
  is given by the formulas of Proposition~\ref{p:zmd}.
\item $\widetilde U_n=(V\otimes V_{K_n})\oplus(J\otimes V_{K_n+\mu})$ is a simple,
  self-contragredient, $C_2$-cofinite, rational vertex operator algebra of CFT type and
  central charge $8-6n$, and its module category is braided equivalent to
  $Z(\mathcal N_+)$.
\item Theorems~\ref{t:dual}, \ref{t:complete} and~\ref{t:functors} and
  Corollaries~\ref{c:grading}, \ref{c:rings} and~\ref{c:lagr} hold for $\mathcal N_+$,
  with $\epsilon_h=0$ for every $h\mid n$. There are $\tau(n)$ indecomposable module
  categories, every categorically Morita equivalent fusion category is one of the
  $\cD_h$, and there are $2\tau(n)$ connected separable algebras. The same holds for the
  C$^*$ near-group categories $\Z_n+n$, to which Proposition~\ref{p:subf} applies. They
  exist for $n=2,6,10$ \cite[Prop.~6]{EG14}.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) \emph{Lattice data.} The statements of \S\S\ref{s:setting}--\ref{s:lattice} on
$V_{n+2}$, on $U=V\oplus X$ and $M_n=J\oplus Y$, on the lowest weights $0$, $3n/4$,
$-n/4$ of $X$, $J$, $Y$, and on the four characters are quoted from \cite{Ev26,ERt} for
every $n\ge1$. They concern the even lattice $\Z\beta'$, $(\beta',\beta')=2n$, and do not
involve $\Z\beta$.

\emph{Strong rationality.} $V$ is $C_2$-cofinite by Corollary~\ref{c:uniformc2}. In the
proof of Proposition~\ref{p:zhu}, items (2)--(6) use only that $t$ and $\sqrt{nm}$ are
irrational, $t+t^{-1}=n+2$, $(t-1)^2=nt$ and $(t+1)^2=mt$. Item (1) uses $t>4$, which
fails for $n=2$, where $t=2+\sqrt3$. But its purpose is that the $t$-factors of $K(t)$
and of the two exceptional minors in \cite[Prop.~B.2]{ERt} do not vanish. These
factors are $t$, $t\pm1$, $t\pm2$, $2t\pm1$, $2t-3$, $3t-2$, $3t-4$ and $4t-3$, and none
of them vanishes at an irrational $t$. So Proposition~\ref{p:zhu} holds for $V$. It is
strongly rational, its lowest weights lie in the two grids, each nonzero value occurs at
most once, and $Y$ is the unique simple module of least lowest weight.

\emph{$J$ and the near-group category.} By Lemma~\ref{l:JJ}, $J\otimes J\cong V$. The
proof of Corollary~\ref{c:M} then gives $J\otimes X\cong Y$, and the proof of
Theorem~\ref{t:ng} applies without change. Part (1) of that proof does not involve $J$.
Part (2) uses $J\otimes J\cong V$ and the monodromy $(-1)^a$ of $J$ with $M_a$, not the
twist of $J$. Part (3) uses the bimodule bound of Lemma~\ref{l:bimod}, proved for
every $n\ge1$. This gives the first statement of (3), with $\FPdim R=\delta-1$.

\emph{Classification.} In the proof of Proposition~\ref{p:rank}, monodromy with the
invertible object $J$ of order two is a $\Z_2$-grading of $\cC$, faithful because
$A_1\in\cC''$. That $J$ is a boson is not used. The known simple objects of $\cC'$ are
$V,J,X,Y$ and the $A_a$ with $a$ even, of which there are $n/2-1$, and those of $\cC''$
are the $n/2$ modules $A_a$ with $a$ odd. These are the counts used there, so there are
$m/2-1$ further simple objects in $\cC'$ and $m/2$ in $\cC''$, each inducing to $R_\pm$.
(The last sentence of that proposition, that $J$ fixes some $Q'_i$, is not used later,
and it fails here, since $m/2-1$ is even.) The proof of Theorem~\ref{t:class} uses three
further facts. Step (a) uses $c-24h_Y=1$. Step (b) uses that $J$ is a simple current
with $J\otimes X\cong Y$. Steps (d) and (e) use that the lowest weights $1/4m-n/4$ and
$1/m-n/4$ of $\Lambda_{1,m}$ and $\Lambda_{2,m}$ are negative, and that there are $m/2-1$
even and $m/2$ odd chains. The additional coefficient comparison in step (e)
uses $h_{m-2}=1/m$ and $h_{m-1}=\tfrac12+1/4m$, which lie outside $0,-n/4$ modulo
$\Z$ also when $n\equiv2\pmod4$. All these facts hold for every even $n\ge2$.
This proves (1), and
$d(R)=\tfrac12(n-\sqrt{nm})$ by step (c).

(2) $J\otimes J\cong V$ is Lemma~\ref{l:JJ}. $\theta_J=e(3n/4)=-1$. $d(J)=S_{JV}/S_{VV}=1$ in the theta matrix. The proof of Corollary~\ref{c:Jact} uses only
that $m$ is even. The monodromies are read from $S_{JM}=\varepsilon_MS_{VM}$ in the theta
matrix, as in Theorem~\ref{t:class}(2). Since $n/2$ and $m/2$ are odd, the fixed points
$A_{n/2}$ and $B_{m/2}$ lie in $\cC''$.

(4) The proof of Theorem~\ref{t:double}(1) applies as it stands. In (2) of that theorem,
$b=J\boxtimes M_n$ has twist $\theta_J\theta_{M_n}^{-1}$ in $\cC\boxtimes\mathcal P^{\rm
rev}$, and $\theta_{M_n}=e(n/4-n/2)=e(-n/4)=-1$. So $\theta_b=(-1)(-1)=1$. Its dimension
is $d(J)\,d(M_n)=(-1)^n=1$, and $b\otimes b=\mathbf 1$. So $b$ again generates a Tannakian
subcategory, it is the grading character by the argument given there, and it acts
freely since $s+n\ne s$. The count is $\tfrac12\big((n+4)n+(n+2)n\big)=n(n+3)$ by (2).
The proof of Proposition~\ref{p:zmd} uses only this description and the theta matrix.

(3), \emph{hypotheses.} By (4), the argument of Remark~\ref{r:pointed} applies. The
central lifts $a_x=[V,2x]$ of the invertible objects have twists $e(-x^2/n)$, which gives
(H1) and (H2) with $\beta(x,y)=e(-xy/n)$. The proof of Lemma~\ref{l:nu2} does not involve
$n$. It gives (H3).

(5) In the proof of Theorem~\ref{t:voa}, the lattice lemma holds for every index, and
$\mathcal P\simeq\mathcal C(\Z_{2n},s^2/4n)$ as braided categories. The module
$V_{K_n+\mu}$ has twist $e(-n^2/4n)=e(-n/4)=-1$ and dimension $1$, so
$b'=J\otimes V_{K_n+\mu}$ has twist $(-1)(-1)=1$ and dimension $1$. By the spin--statistics
relation \cite[Thm.~4.1]{CKM} its self-braiding is trivial. Its conformal weights lie in
$(\tfrac{3n}4+\Z)+(\tfrac12+\Z)=\Z$ and are at least $\tfrac{3n}4+\tfrac12\ge2$. So
$\mathbf 1\oplus b'$ is a commutative algebra, $\widetilde U_n$ is a vertex operator
algebra of CFT type whose weight-one space is that of $V\otimes V_{K_n}$, and the rest
of the proof of Theorem~\ref{t:voa}(2) applies. The central charge is $(1-6n)+7$.

(6) The hypotheses and proofs of \S\ref{s:morita} require only that $n$ be even
(\S\ref{s:hyp}). Since $n=rs^2$ with $n\equiv2\pmod4$, $s$ is odd and $r$ is even for
every $h$, so $\epsilon_h=0$. Lemma~\ref{l:hyp}(3) covers the C$^*$ categories.
\end{proof}

For $n\equiv2\pmod4$ the sign $\varphi(k_0)=(-1)^r$ of \S\ref{s:dual} is always $1$, so
every $\Upsilon_{x,y}$ has dual $\Upsilon_{y,x}$ and the neutral simple objects
$\Upsilon_{a,a}$ of $\cD_h$ are self-dual. The fusion rings of the $\cD_h$ are again
classified by the divisors $s$ of $n$ with $s^2\mid n$, all of which are odd.
Proposition~\ref{p:neutral} applies to the odd $h$ with $h^2\mid n$, and
Theorem~\ref{t:selfdual} applies for $n>2$. Every $\cD_h$ with $\gcd(h,n/h)=1$ is
equivalent to $\mathcal N_+$, and Theorem~\ref{t:classes} gives all equivalences among
the $\cD_h$. For $n=2$ we do not know whether $\cD_2\simeq\mathcal N_+$. For the C$^*$
categories $\Z_2+2$ this is Izumi's theorem \cite[Thm.~11.3]{Iz17}.

\begin{remark}\label{r:n2no}
The central lift of the element of order two of $\Z_n$ is $a_{n/2}$, with twist
$e(-n/4)=-1$. So the subgroup of order two of $\Z_n$ has no Tannakian lift to
$Z(\mathcal N_+)$, and $\mathcal N_+$ has no de-equivariantisation by it. There is no
analogue of $\cD$, of Theorems~\ref{t:fixed} and~\ref{t:double}(3)--(5), or of
Theorem~\ref{t:voa}(3). There is no square case either, as $n\equiv2\pmod4$ is not a
square. The central quotients $\mathcal Q_h$ of \S\ref{s:fs} exist for the odd $h$ with
$h^2\mid n$.
\end{remark}

\subsection{Frobenius--Schur exponents and indicators}
For $n=4k$ the Frobenius--Schur exponent and the indicators of $R$ were computed in
\S\ref{s:fs} from the modular data of the double. The same method applies here, because
the double has the same closed modular data (Theorem~\ref{t:n2}(4)). Two things change
in the computation. The lowest weights of the modules $A_a$ and $B_b$ now contribute a
sign $(-1)^\ell$ to the $\ell$-th powers of the twists, and certain Gauss sums vanish
for odd $\ell$. The outcome is that the exponent is again $n(n+4)$, that the formula for
the indicators loses a sign, and that the fourth indicator is again $1+i$, so that the
category has no real form. We use the notation $H_N^\iota(\ell)$, $g_N^\iota(\ell)$ of
\S\ref{s:fs}.

\begin{proposition}\label{p:n2fs}
Let $n\equiv2\pmod4$.
\begin{enumerate}
\item $\operatorname{FSexp}(\mathcal N_+)=\operatorname{FSexp}(\cD_h)=n(n+4)$ for every
  $h\mid n$.
\item For every $\ell\ge1$,
  \[
   \nu_\ell(R)=\frac14\sum_{\iota=0}^1\Big(|g_n^\iota(\ell)|^2-
   g_m^\iota(\ell)\,\overline{g_n^\iota(\ell)}\Big).
  \]
\item $\nu_4(R)=1+i$, and Corollary~\ref{c:real} holds. No Galois conjugate of
  $\mathcal N_+$ is defined over a subfield of $\mathbb R$.
\end{enumerate}
\end{proposition}
For $n=4k$ the exponent $16k(k+1)$ of Theorem~\ref{t:exp} is also $n(n+4)$, and
\eqref{e:ind} differs from (2) by the sign $(-1)^{\ell\iota}$.
\begin{proof}
(1) By Proposition~\ref{p:zmd}, $\theta_{a_g}=\theta_{b_g}=e(-g^2/n)$, and, since
$e(-n/4)=-1$,
\[
 \theta_{c_{a,s}}=e\Big(\frac{a^2-s^2}{4n}+\frac{s+1}2\Big),\qquad
 \theta_{d_{b,s}}=e\Big(\frac{b^2n-s^2m}{4nm}+\frac{s+1}2\Big),
\]
with $a\equiv s$ and $b\equiv s\pmod2$. Then $4\mid a^2-s^2$, and
$b^2n-s^2m=n(b^2-s^2)-4s^2$ is divisible by $4$, so all twists have order dividing $nm$.
For $d_{1,1}$ the twist is $e\big((n-m)/4nm\big)=e(-1/nm)$, of order $nm$. The
Frobenius--Schur exponent is the order of the twist of the double \cite{NS}, and the
$\cD_h$ have the same double.

(2) We follow the proof of Theorem~\ref{t:ind}. The trace formula, the multiplicities
$[I(Y):R]$ and the dimensions are unchanged, and $B=\overline{H^0_n}$. In the sums over
the $c$- and $d$-types the lowest weights $a^2/4n-n/4$ and $b^2/4m-n/4$ now contribute
the factor $e(-\ell n/4)=(-1)^\ell$. With the factor $e(\ell s/2)$, the even sector has
sign $(-1)^\ell$ and the odd sector has sign $(-1)^\ell(-1)^\ell=1$. The two endpoints
$a\in\{0,n\}$ that are added to complete the sum have $\theta^\ell$ equal to
$(-1)^\ell e(-\ell s^2/4n)$ and $e(-\ell s^2/4n)$ respectively, with $s$ even. So they
contribute $(1+(-1)^\ell)\overline{H_n^0}$ in place of $2\overline{H_n^0}$, and the same
holds for $b\in\{0,m\}$. Hence
\[
\begin{aligned}
 C&=\tfrac14\Big((-1)^\ell H_n^0\overline{H_n^0}-(1+(-1)^\ell)\overline{H_n^0}
      +H_n^1\overline{H_n^1}\Big),\\
 D&=\tfrac14\Big((-1)^\ell H_m^0\overline{H_n^0}-(1+(-1)^\ell)\overline{H_n^0}
      +H_m^1\overline{H_n^1}\Big).
\end{aligned}
\]
If $\ell$ is even these are the expressions in the proof of Theorem~\ref{t:ind} with
$(-1)^\ell=1$, and the rest of that proof gives (2). If $\ell$ is odd, then
$H_N^0(\ell)=0$ for $N\equiv2\pmod4$. The substitution $x\mapsto x+N$ multiplies the term
of an even $x$ by $e(\ell N/4)=-1$. So $B=0$, $C=\tfrac14|H_n^1|^2$ and
$D=\tfrac14H_m^1\overline{H_n^1}$, and dividing $(d+2)C+dD$ by $n(d+2)$ with
$d/(d+2)=-\sqrt{n/m}$, as there, gives (2), in which the terms with $\iota=0$ vanish.

(3) Write $N=2M$ with $M$ odd. Then
\[
 g_N^0(4)=N^{-1/2}\sum_{y\in\Z_N}e\Big(\frac{4y^2}N\Big)=
 2N^{-1/2}\sum_{y\in\Z_M}e\Big(\frac{2y^2}M\Big)=\sqrt2\,\Big(\frac2M\Big)\varepsilon_M,
\]
by the classical value $\big(\tfrac2M\big)\varepsilon_M\sqrt M$ of the quadratic Gauss sum,
where $\varepsilon_M=1$ or $i$ according as $M\equiv1$ or $3\pmod4$. Also
$g_N^0(4)+g_N^1(4)=N^{-1/2}\sum_{x\in\Z_{2N}}e(x^2/N)=0$, since $x\mapsto x+M$ multiplies
each term by $e(M/2)=-1$. So $g_N^1(4)=-g_N^0(4)$ and $|g_N^\iota(4)|^2=2$. With
$n=2M$ and $m=2(M+2)$, (2) gives
\[
 \nu_4(R)=1-\Big(\frac2M\Big)\Big(\frac2{M+2}\Big)\varepsilon_{M+2}\,
 \overline{\varepsilon_M}.
\]
For $M\equiv1,3,5,7\pmod8$ the pair of Jacobi symbols is $(1,-1)$, $(-1,-1)$, $(-1,1)$,
$(1,1)$ and $\varepsilon_{M+2}\overline{\varepsilon_M}$ is $i,-i,i,-i$. The product is
$-i$ in each case, so $\nu_4(R)=1+i$. The proof of Corollary~\ref{c:real} then applies.
\end{proof}

\subsection{The superalgebra and its modules}
For $n\equiv2\pmod4$ the module $J$ has conformal weights in $\tfrac12+\Z$, so
$V\oplus J$ cannot be a vertex operator algebra. It is a vertex operator superalgebra
with odd part $J$, and this is the natural meaning of Flohr's fermionic $\cW(2,3k)$.
The representation theory of such a superalgebra has two sectors. The Neveu--Schwarz
sector consists of the ordinary modules, and it corresponds to the $V$-modules with
trivial monodromy with $J$. The Ramond sector consists of the modules twisted by the
parity automorphism, and it corresponds to the $V$-modules with monodromy $-1$.
Proposition~\ref{p:n2NS} first realises the superalgebra inside a lattice vertex
superalgebra. It then describes both sectors by induction from $V$, using the theory of
superalgebra extensions of Creutzig, Kanade and McRae \cite{CKM}. For the
Neveu--Schwarz sector this gives the simple modules, their characters, the modular
$S$-matrix and the fusion rules. For the Ramond sector it gives the list of modules
only.

Let $L=\Z\beta$ with $(\beta,\beta)=2k=n/2$, now an odd lattice, with the conformal
vector $\omega_\lambda$ of Proposition~\ref{p:lattice}. Then $V_L$ is a vertex operator
superalgebra with even part $V_{L'}=U$, $L'=2L$, and odd part $M_n$, and
$\widehat W_k=V\oplus J\subset V_L$. For $j\in\tfrac12\Z$, splitting the theta sum by
parity gives $\Lambda_{j,k}=\Lambda_{2j,n}+\Lambda_{n-2j,n}$ and
$\Lambda_{j,k+1}=\Lambda_{2j,m}+\Lambda_{m-2j,m}$, as in \S\ref{s:lattice}.

\begin{proposition}\label{p:n2NS}
Let $n\equiv2\pmod4$ and $k=n/4$.
\begin{enumerate}
\item $\widehat W_k=V\oplus J$ is a simple vertex operator superalgebra of central charge
  $1-24k$, with even part $V$ and odd part $J$. It is strongly generated by $T$ and an
  odd Virasoro primary of weight $3k\in\N+\tfrac12$ whose operator product with itself
  has singular part in the Virasoro vacuum module. As a $\widehat W_k$-module,
  $V_L=\widehat W_k\oplus M$ with $M$ simple and $M|_V=X\oplus Y$.
\item \emph{Neveu--Schwarz sector.} The simple $\widehat W_k$-modules with restriction in
  $\cC$ are, up to parity, the induced modules $F_J(x)=x\oplus(J\otimes x)$, $x$ simple in
  $\cC'$, and $F_J(x)\cong F_J(x')$ up to parity exactly when $x'\in\{x,J\otimes x\}$.
  There are $2k+2$ of them, with characters
  \[
   \begin{gathered}
   \tfrac12(\Lambda_{0,k}-\Lambda_{0,k+1}),\quad \tfrac12(\Lambda_{0,k}+\Lambda_{0,k+1}),\\
   \Lambda_{j,k}\ (1\le j\le k-\tfrac12),\quad \Lambda_{j,k+1}\ (1\le j\le k+\tfrac12),
   \qquad j\in\Z .
   \end{gathered}
  \]
\item On these characters $\tau\mapsto-1/\tau$ acts by the symmetric unitary matrix
  $\widehat S_{[x],[y]}=2S_{x,y}$, and $\tau\mapsto\tau+2$ by
  $\operatorname{diag}\big(\theta_x^2e(-c/12)\big)$. The fusion rules are
  \[
   \begin{gathered}
   F_J(x)\otimes F_J(y)\cong\bigoplus_{[z]}\Big(N_{xy}^{\,z}\,F_J(z)\oplus
   N_{xy}^{\,J\otimes z}\,\Pi F_J(z)\Big),\\
   N_{xy}^{\,z}+N_{xy}^{\,J\otimes z}=\sum_{[w]}\frac{\widehat S_{[x][w]}\widehat S_{[y][w]}
   \overline{\widehat S_{[z][w]}}}{\widehat S_{[V][w]}},
   \end{gathered}
  \]
  where $\Pi$ reverses parity, $N$ are the fusion coefficients of $\cC$, and the sums are
  over $J$-orbits in $\cC'$.
\item \emph{Ramond sector.} The parity-twisted modules are the $F_J(x)$ with $x$ simple in
  $\cC''$, namely for the $J$-orbits of $A_a$ and $B_b$ with $a,b$ odd, with characters
  $\Lambda_{\lambda,k}$ $(\tfrac12\le\lambda\le k)$ and $\Lambda_{\lambda,k+1}$
  $(\tfrac12\le\lambda\le k+1)$, $\lambda\in\Z+\tfrac12$. For the two fixed points
  $x=A_{n/2},B_{m/2}$, that is $\lambda=k$ and $\lambda=k+1$, $F_J(x)\cong x\oplus x$ and
  $\operatorname{End}F_J(x)$ is spanned by the identity and an odd involution. This is
  a list of the twisted modules only. No tensor structure or fusion rules for the
  Ramond sector are determined here.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) By \cite[\S4.4]{ERt}, quoted in \S\ref{s:latreal} for every $n$, $V\oplus J$ is a
closed simple subalgebra of the lattice abelian intertwining algebra $U\oplus M_n$,
which for $n\equiv2\pmod4$ is the vertex operator superalgebra $V_L$. $J$ has weights in
$3k+\Z=\tfrac12+\Z$ and lies in the odd part $M_n$. The proof of Proposition~\ref{p:gen}
applies verbatim. Indeed $Y(e^{-\beta},z)e^{-\beta}=z^{2k}(\pm e^{-2\beta}+O(z))$ with $2k$ an odd
integer, the vector $j_{(-2k-1)}j$ has weight $8k=2n$ and charge $-2$ component
$\pm e^{-2\beta}$, and $j_{(m)}j$ has weight $6k-1-m<8k$ for $m\ge0$. For the last
statement, $V_L=V\oplus X\oplus J\oplus Y$ as a $V$-module, and $J\otimes X\cong Y$,
$J\otimes Y\cong X$ (Theorem~\ref{t:n2}(2)). The action of $J$ on $X$ is an intertwining
operator of type $\binom{V_L}{J\ X}$, so it maps into the $Y$-isotypic part $Y$, and
likewise $J$ maps $Y$ into $X$. So $M=X\oplus Y$ is a $\widehat W_k$-submodule and
$V_L=\widehat W_k\oplus M$. The $V$-submodules of $M$ are $0$, $X$, $Y$ and $M$, since
$X\not\cong Y$. If $X$ were a $\widehat W_k$-submodule, $J$ would act on it by zero. Then
$J\cdot J$, which contains a nonzero element of $V$, would act by zero on $X$, and the
annihilator of $X$ would be a nonzero ideal of the simple algebra $V$. The same holds
for $Y$. So $M$ is simple.

(2) By Theorem~\ref{t:n2}(2), $J$ is a simple current with $J\otimes J\cong V$,
$\theta_J=-1$ and $d(J)=1$. This is the case of \cite[Thm.~4.2(3)]{CKM}, in which
$\mathbf 1\oplus J$ is a superalgebra $\mathsf S$ in $\cC$ and $\widehat W_k$ the
corresponding $\tfrac12\Z$-graded vertex operator superalgebra. By
\cite[Thm.~3.65]{CKM} the $\widehat W_k$-modules with restriction in $\cC$ form the
braided monoidal supercategory $\operatorname{Rep}^0\mathsf S$ of local
$\mathsf S$-modules, and by \cite[Thm.~4.3(1)]{CKM} the induced module
$F_J(x)=\mathsf S\otimes x$ is local exactly when $h_{J\otimes x}-h_J-h_x\in\Z$, that is
when $x\in\cC'$. The category of $\mathsf S$-modules is semisimple, because $\cC$ is and
the multiplication of $\mathsf S$ splits as a map of bimodules, $J$ being invertible. So
every simple $\mathsf S$-module is induced from a simple object of $\cC$, and simple
objects induce to simple modules \cite[Cor.~4.23, 4.24]{CKM}. By Frobenius reciprocity
\cite[Lemma~2.61]{CKM},
\[
 \operatorname{Hom}_{\mathsf S}(F_J(x),F_J(y))\cong\operatorname{Hom}_\cC(x,y)\oplus
 \operatorname{Hom}_\cC(x,J\otimes y),
\]
the first summand even and the second odd, which gives the statement on isomorphisms.
By Theorem~\ref{t:n2}(2) the $J$-orbits in $\cC'$ are $\{V,J\}$, $\{X,Y\}$,
$\{A_a,A_{n-a}\}$ with $a$ even, and $\{B_b,B_{m-b}\}$ with $b$ even. There are no fixed
points, so the last two families have $\tfrac12(\tfrac n2-1)=k-\tfrac12$ and
$\tfrac12(\tfrac m2-1)=k+\tfrac12$ orbits, and the total is $2k+2$. The characters are
$\chi_x+\chi_{J\otimes x}$, which are the functions listed, by \S\ref{s:lattice} and the
theta identity above with $j=a/2$ or $b/2$.

(3) For $x\in\cC'$ and $y$ simple in $\cC$, $S_{J\otimes x,y}=\varepsilon_yS_{x,y}$ and
$S_{x,J\otimes y}=S_{x,y}$. Hence
\[
 \chi_{F_J(x)}(-1/\tau)=\sum_{y}(1+\varepsilon_y)S_{x,y}\chi_y(\tau)=
 2\sum_{y\in\cC'}S_{x,y}\chi_y(\tau)=\sum_{[y]}2S_{x,y}\,\chi_{F_J(y)}(\tau),
\]
and $\widehat S$ is well defined on orbits and symmetric. It is unitary, since
\[
\begin{aligned}
 \sum_{[y]}\widehat S_{[x][y]}\overline{\widehat S_{[z][y]}}
 &=2\sum_{y\in\cC'}S_{x,y}\overline{S_{z,y}}\\
 &=\sum_{y\in\cC}(1+\varepsilon_y)S_{x,y}\overline{S_{z,y}}\\
 &=\delta_{x,z}+\delta_{J\otimes x,z}.
\end{aligned}
\]
By the balancing equation
$\theta_{J\otimes x}=\theta_J\theta_x=-\theta_x$ for $x\in\cC'$, so the two summands of
$F_J(x)$ have conformal weights differing by a half-integer, and $\tau\mapsto\tau+2$
acts on $\chi_{F_J(x)}$ by $\theta_x^2e(-c/12)$. Induction is a braided tensor functor
on $\cC'$ \cite[Thms.~2.67, 3.68]{CKM}, so
\[
 F_J(x)\otimes F_J(y)\cong F_J(x\otimes y)
 =\bigoplus_{z\in\cC'}N_{xy}^zF_J(z),
\]
and $F_J(J\otimes z)\cong\Pi F_J(z)$. This is the first formula. For the second, Verlinde's formula in $\cC$ gives
\[
 N_{xy}^{\,z}+N_{xy}^{\,J\otimes z}=\sum_{w\in\cC}(1+\varepsilon_w)\frac{S_{x,w}S_{y,w}
 \overline{S_{z,w}}}{S_{V,w}}=4\sum_{[w]}\frac{S_{x,w}S_{y,w}\overline{S_{z,w}}}{S_{V,w}},
\]
which is the stated expression.

(4) For $x\in\cC''$ the induced module is not local, and is a module twisted by the
parity automorphism of $\widehat W_k$ \cite[\S\S1.4, 4.2.4]{CKM}. The orbits and
characters are found as in (2), with $\lambda=a/2$ or $b/2$. For a fixed point,
$F_J(x)=x\oplus(J\otimes x)\cong x\oplus x$ and the formula for
$\operatorname{Hom}_{\mathsf S}$ in (2) gives a two-dimensional endomorphism algebra with
one-dimensional odd part. Compare \cite[Lemma~4.32(2), Remark~4.33]{CKM}.
\end{proof}

This agrees with Flohr's description of the fermionic case \cite[\S4, App.~A]{Fl93}. The
Neveu--Schwarz sector is invariant under $S$ and $T^2$. Its $S$-matrix is the bosonic
one, with $k$ half-integral and the degenerate representations removed. The
degenerate representations $\Lambda_{k,k}$, $\Lambda_{k+1,k+1}$ occur only in the Ramond
sector \cite[p.~194]{Fl93}. Flohr gives the $S$-matrix of the Neveu--Schwarz sector but
states no fusion rules in the fermionic case, and for the Ramond sector he leaves open
whether a Verlinde formula applies. Part (3) gives the fusion rules of the Neveu--Schwarz
sector, with the parity of each summand. The Ramond sector is described in (4) only as a
list of modules.

\begin{remark}[$n=2$ and $E_6$]\label{r:E6}
For $n=2$, $c=-11$ and $V_4$ has $10$ simple modules. $\mathcal N_+$ has the fusion
rules $\Z_2+2$ of the even part of the $E_6$ subfactor, with $\FPdim R=1+\sqrt3$ and
$d(R)=1-\sqrt3$, and $\widetilde U_2$ has central charge $-4$. The $S$- and $T$-matrices
of the double of the even part of the $E_6$ subfactor are given by Hong, Rowell and Wang
\cite[\S2.1.1]{HRW}, with simple objects $1,Y,X_1,\dots,X_5,U,V,W$. Apply to them the Galois automorphism $\zeta_{12}\mapsto\zeta_{12}^7$, which sends
$\sqrt3$ to $-\sqrt3$ and $i$ to $-i$. The result is, entry by entry, the matrices of
Proposition~\ref{p:zmd} at $n=2$, under the bijection
\begin{gather*}
 [V,0]\mapsto1,\quad [V,2]\mapsto Y,\quad [X,0]\mapsto U,\quad [X,2]\mapsto V,\quad
 [A_1,1]\mapsto W,\\
 [B_3,1]\mapsto X_1,\quad [B_1,1],[B_1,3]\mapsto X_2,X_3,\quad [B_2,2]\mapsto X_4,\quad
 [B_2,0]\mapsto X_5
\end{gather*}
(\path{e6_compare.py}). The automorphism $\zeta_{12}\mapsto\zeta_{12}^5$ does not match
the twists. Theorem~\ref{t:n2}(6) gives two indecomposable module categories and four
connected separable algebras, on $\mathbf 1$, $\mathbf 1\oplus\alpha$, $\mathbf 1\oplus R$
and $\mathbf 1\oplus\alpha\oplus2R$. For the two C$^*$ categories $\Z_2+2$
\cite[Prop.~6]{EG14}, the subfactors of Proposition~\ref{p:subf} have indices $2$,
$2+\sqrt3$ and $4+2\sqrt3$. The second is the index of the $E_6$ subfactor.
\end{remark}

{For $n=2,6,10$ the statements of Theorem~\ref{t:n2}(1)--(5) that concern modular data,
Proposition~\ref{p:n2fs}(2) for all $\ell\le n(n+4)$, and the unitarity of $\widehat S$
and the Verlinde formula of Proposition~\ref{p:n2NS}(3) have been checked numerically
(\path{theta_all_n.py}, \path{zclosed_all_n.py}, \path{voa_zng_all_n.py},
\path{checks_n2mod4.py}).\par}

\section{Concluding remarks}\label{s:status}

The scalar reconstruction gives a precise point of contact with the arithmetic
construction of Radchenko and Wheeler. Put
$\varepsilon=\delta=(\sqrt k+\sqrt{k+1})^2$, so that
$\varepsilon+\varepsilon^{-1}=n+2$. The intrinsic Leavitt function attached
to the Flohr category satisfies
\[
 E_{\rm L}(0)=\sqrt\varepsilon,\qquad
 d_-=-\frac{\sqrt n}{E_{\rm L}(0)}
     =-\frac{\varepsilon-1}{\varepsilon}.
\]
Thus the real quadratic field and dimension normalization agree with those
in the Stark-unit construction of \cite{RW26}. Theorem~\ref{scalar:main}
identifies the Flohr category with a Leavitt category for every integral
parameter; identifying its intrinsic function with a particular arithmetic
solution requires comparison of the full datum, not just the quadratic field
or modular data.

For the arithmetic solutions, every Galois automorphism inducing the
nontrivial automorphism of $\Q(\sqrt{n(n+4)})$ gives values of absolute
value one away from zero \cite[Prop.~7]{RW26b}. In the conventions of
\eqref{e:c2}, this is the Hermitian relation after passing to the positive
dimension. For the Flohr categories, the next question is therefore to
compare the intrinsic scalar function with the arithmetic solutions and
to identify the corresponding Hermitian structures. The algebraic
reconstruction in Theorem~\ref{scalar:main} supplies the categorical
starting point for that comparison. Appendix~\ref{s:app} records the
existing candidate calculations and the precise range of their exact
and numerical conclusions.

\appendix
\section[Consistency checks and comparison with \texorpdfstring{C$^*$}{C*} near-group categories]{Consistency checks and comparison with\\
\texorpdfstring{C$^*$}{C*} near-group categories}\label{s:app}

Sections~\ref{s:D}--\ref{s:evenng} record computations from modular data, for small $k$,
of results proved above for every $k$. Nothing in the body of the paper depends on them.
Section~\ref{s:galois} concerns a question left open, namely whether the positive Galois
conjugate of $\mathcal N_+$ is one of the C$^*$ near-group categories $\Z_{4k}+4k$ of
Izumi and of Evans and Gannon. It gives necessary conditions, verified numerically, and
exact algebraic identities for candidate solutions. No result of the paper depends on it
either. In \S\S\ref{s:D}--\ref{s:ng}, $\cC$ denotes a category with the modular data of
$\cW(2,3k)$ \cite{Fl93}.

\subsection{The category \texorpdfstring{$\cD$}{D}}\label{s:D}
This subsection checks, from Flohr's modular data alone and for $k\le7$, the fusion
rules of the category $\cD$ that are proved for every $k$ in
Theorem~\ref{t:double}(3) and Corollary~\ref{c:grading}.

\begin{proposition}[modular data, $k\le7$]\label{p:D}
For $1\le k\le7$ the matrix $(\delta_{XY}+N_{XM}^{\,Y})_{X,Y}$ factorises as
$BB^{\mathsf T}$ with $B$ a non-negative integer restriction matrix \cite{KO02}, and the
resulting fusion ring has
\begin{enumerate}
\item rank $2k+2$, invertibles $g_\lambda$, $\lambda\in\Z_{2k}$, and two simples $x,y$ of
  dimension $\tfrac12(\delta-1)$;
\item local modules $g_\lambda$, with the modular data of $\cC(\Z_{2k},q)$;
\item $g_\lambda x=x$ or $y$ as $\lambda$ is even or odd, $x^*=g_kx$, and
  $x\otimes x^*=\bigoplus_{\lambda\text{ even}}g_\lambda\oplus k\,x\oplus k\,y$.
\end{enumerate}
These fusion rules agree with Theorem~\ref{t:double}(3)--(4) and
Lemma~\ref{l:xdual}, as well as the case $h=2$ of Corollary~\ref{c:grading}.
The computation is implemented in \path{ca_analysis.py}.
\end{proposition}

\subsection{Near-group fusion rules}\label{s:ng}
This subsection shows, at the level of fusion rings, that the fusion ring of $\cD$
found in \S\ref{s:D} is that of a de-equivariantisation of a near-group category
$G+4k$ by a subgroup of order two.

\begin{lemma}\label{l:ng}
Let $G$ be a finite abelian group of order $4k$, $z\in G$ an element of order $2$, and
$\bar G=G/\langle z\rangle$. In the near-group fusion ring $G+4k$, with
$\rho^2=\sum_{g\in G}g+4k\rho$, replace $g$ by $\bar g$ and $\rho$ by $x+y$.
Then
\[
(x+y)^2=2\sum_{\bar g\in\bar G}\bar g+4k(x+y),
\]
and $\FPdim(G+4k)=4k+(\delta-1)^2=4k(\delta+1)=2\FPdim\cD$.
\end{lemma}

\begin{proof}
The displayed identity is immediate. For the dimension, use
$(\delta-1)^2=4k\delta$, which is equivalent to $\delta+\delta^{-1}=4k+2$.
\end{proof}

With $\bar G=\Z_{2k}$, the fusion rules of Proposition~\ref{p:D}(3) give, using
$y=g_1x$,
\[
x\otimes x=y\otimes y=\bigoplus_{\lambda\equiv k\,(2)}g_\lambda\oplus k\,x\oplus k\,y,\qquad
x\otimes y=y\otimes x=\bigoplus_{\lambda\equiv k+1\,(2)}g_\lambda\oplus k\,x\oplus k\,y,
\]
and summing the four products gives exactly the identity of Lemma~\ref{l:ng}.
Thus the fusion ring of $\cD$ is that of a
de-equivariantisation along $\langle z\rangle$ of a near-group category $G+4k$
with $G/\langle z\rangle\cong\Z_{2k}$. Conversely, a $\Z_2$-action on $\cD$
fixing every $g_\lambda$ and exchanging $x$ and $y$ has an equivariantisation
with $4k$ invertible objects and one simple of dimension $\delta-1$. That is, it
has near-group fusion rules $G+4k$.

The fusion rules of $\cD$ do not determine whether $G=\Z_{4k}$ or
$G=\Z_{2k}\times\Z_2$, nor whether such an action exists. Theorems~\ref{t:ng} and
\ref{t:double}(3) construct the action, with $G=\Z_{4k}$.

\begin{remark}
For C$^*$ near-group categories of type $G+|G|$ the de-equivariantisation is
computed by Izumi \cite[Thm.~12.5]{Iz17}. Let $H\subset G$ with $H\subset H^\perp$. Then
the invertibles are $G/H$, the non-invertibles are $\sigma_\chi$, $\chi\in\hat H$, and
\[
\sigma\sigma=\bigoplus_{k'\in H^\perp/H}\tilde\alpha_{k'-g_a}\oplus|H^\perp/H|
\bigoplus_{g\in G/H^\perp}\tilde\alpha_g\sigma,
\]
where $a(h)=\langle h,g_a\rangle$ for $h\in H$. Take $G=\Z_{4k}$,
$\langle g,h\rangle=e(mgh/4k)$ and $H=\{0,2k\}$. Then $\langle 2k,2k\rangle=e(mk)=1$,
$H^\perp=2\Z_{4k}$, $|H^\perp/H|=k$, $|G/H^\perp|=2$, and $a(2k)=e(-mk/2)=(-1)^k$. So
$\sigma$ is self-dual exactly when $k$ is even, and the fusion rules are those of
Proposition~\ref{p:D}(3). Once the positive Galois conjugate of $\mathcal N_+$
(\S\ref{s:ng4k}) is identified with a C$^*$ near-group category, this theorem gives
the corresponding conjugate of $\cD$ as a category. Gannon, Schopieray and Yadav
give an algebraic form, without unitarity, of the related construction
\cite[Thm.~12.9]{Iz17} from Haagerup--Izumi to near-group categories
\cite[\S6]{GSY26}. No such form of \cite[Thm.~12.5]{Iz17} is used here.
\end{remark}

\subsection{Near-group fusion rules at \texorpdfstring{$n=4k$}{n = 4k}}\label{s:evenng}
This subsection checks, from the theta modular data and for $k\le6$, the near-group
fusion rules proved for every $k$ in Theorem~\ref{t:ng}.

\begin{proposition}[modular data, $k\le6$]\label{p:evenng}
For $1\le k\le6$ the modular data of \S\ref{s:md} gives, for the modules over
$A'=\mathbf 1\oplus X$ in $\cC'$, the near-group fusion rules $\Z_{4k}+4k$ of
Theorem~\ref{t:ng}, with local modules matching $\Z_n$ with $q(x)=x^2/n$
(\path{neargroup_check.py}).
\end{proposition}

\subsection{Galois conjugates and the Evans--Gannon parameters}\label{s:galois}
This subsection compares the positive Galois conjugates of $\mathcal N_+$ with the
C$^*$ near-group categories of Izumi and of Evans and Gannon, through invariants that
can be computed on both sides.

The categories $\cC$ and $\mathcal N_+$ of \S\ref{s:ng4k} are non-unitary, since
$\FPdim R=\tfrac12(n+\sqrt{n(n+4)})$, while at the level of modular data the
categorical dimension is $\tfrac12(n-\sqrt{n(n+4)})<0$. Positive dimensions occur
after a cyclotomic automorphism $\sigma_\ell$ with
$\sigma_\ell(\sqrt{k(k+1)})=-\sqrt{k(k+1)}$. For each such $\ell$ we record two
quantities that constrain which C$^*$ near-group category is a Galois conjugate of
$\mathcal N_+$.

\begin{itemize}
\item \emph{The bicharacter.} The central lift of $M_{2x}$ has twist $e(-x^2/n)$,
  from the reversed lattice factor in $Z(\mathcal N)\simeq\cC\boxtimes(\operatorname{Rep}U)^{\rm rev}$.
  By \cite[(4.49)]{EG14} this twist is $\langle x,x\rangle$, so after $\sigma_\ell$
  the Evans--Gannon pairing is $\langle g,h\rangle=e(m_{EG}gh/n)$ with
  $m_{EG}\equiv-\ell\pmod n$.
\item \emph{The D-type twists.} In the centraliser of the pointed central
  subcategory, the objects whose underlying object is $R$ come from
  $\Lambda_{2y,m}$, $1\le y\le m/2-1$, with twists $e(y^2/m)$. After $\sigma_\ell$
  these become $e(\ell y^2/m)$.
\end{itemize}

For example, at $k=3$, $\ell=17$ gives $m_{EG}=7$ and the D-twist multiset
\[
 \{1,\zeta_{16},\zeta_{16},i,i,\zeta_{16}^9,\zeta_{16}^9\}.
\]

\par
\begin{table}[!ht]
\centering\small
\caption{Positive Galois conjugates and their bicharacters.}\label{tab:galois-classes}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cccl@{}}

\toprule
$k$ & $n$ & classes of $\ell$ & $m_{EG}\bmod n$ (each with its D-twist multiset)\\
\midrule
1 & 4 & 2 & 1, 3\\
2 & 8 & 4 & 1, 3, 5, 7\\
3 & 12 & 4 & 5, 5, 7, 7\\
4 & 16 & 4 & 1, 3, 5, 7\\
5 & 20 & 8 & 1, 1, 3, 3, 11, 11, 13, 13\\
6 & 24 & 8 & 1, 5, 7, 11, 13, 17, 19, 23\\
\bottomrule
\end{tabular}
\end{table}
\par

\noindent Here $\ell$ ranges over units modulo $\operatorname{lcm}(n,m,4r)$, where $r$
is the squarefree part of $k(k+1)$, and two values of $\ell$ are in the same class
when they give the same $m_{EG}$ up to unit squares and the same D-twists. The
classes come in complex-conjugate pairs $\ell\leftrightarrow-\ell$.

\emph{Comparison with \cite[Table 2]{EG14}.} For $\Z_4$ the table has two rows,
$m=\pm1$, matching the two classes at $k=1$. For $\Z_8$ it has eight rows,
$m\in\{\pm1,\pm3\}$ each with $a=\pm1$. The rows with the same $m$ are related by
the automorphism $g\mapsto3g$ (\S\ref{s:branches}), so there are four classes of
categories, one for each $m$, matching the four classes at $k=2$. For
$\Z_{12}$ the four rows have, in the convention of
\S\ref{s:branches} with $u=e(1/24)$, the parameters
\[
(m,s,c)=(7,-1,u^7),\quad(7,+1,u^{-5}),\quad(5,+1,u^{-7}),\quad(5,-1,u^5).
\]
The printed parameters of the first row, $(m,s)=(1,+1)$, do not satisfy the Gauss
identity $\sum_ga(g)=\sqrt{12}\,c^{-3}$, while these do. The phases printed in that row
are those of a solution with $(m,s,c)=(7,-1,u^7)$. So the four rows have $m=7,7,5,5$,
matching the four classes at $k=3$. In the second class with $m=7$ ($\ell=5$), the
D-twists include $\zeta_{16}^5$, which occurs in the $T_0$-spectrum of
\S\ref{s:branches} only on the branch $(s,c)=(+1,u^{19})$, not on the branch
$(-1,u^7)$ matched to $\ell=17$. Thus, at the level of these necessary conditions,
the Galois conjugates of the single VOA category account for all four $\Z_{12}$ rows.

\subsubsection{The scalar equations and the eigenvalue test, \texorpdfstring{$k\le6$}{k <= 6}}\label{s:branches}

We use Izumi's equations \cite[(5.1)--(5.4), (5.11)--(5.13)]{Iz01}, written in the
convention of \cite[Cor.~5]{EG14}. The pairing is $\chi(g,h)=e(mgh/n)$ with $m$ a unit
mod $n$, and $a(g)=s^g e(-mg^2/2n)$ with $s=\pm1$. The relation
$\sum_g a(g)=\sqrt n\,c^{-3}$ allows three choices of $c$. Finally
$X_0=-\sqrt n/d$ with $d=\tfrac12(n+\sqrt{n(n+4)})=\delta-1=\FPdim R$, and
\begin{align}
\textstyle\sum_h\chi(g,h)^{-1}X_h&=\sqrt n\,c\,a(g)X_{-g},\label{e:c1}\\
X_gX_{-g}&=a(g)^{-1}\quad(g\ne0).\label{e:c2}
\end{align}
The first system is linear. We parametrise its solution space and solve the second
by Newton iteration, from $400$ random starting points per branch $(m,s,c)$. Each
solution is then tested against the Hermitian relation $\overline{X_g}=a(g)X_{-g}$
and the identities
\begin{align}
\textstyle\sum_gX_{g+y}\overline{X_g}&=n\delta_{y,0}-n/d,\label{e:c5}\\
\textstyle\sum_gX_{g+y}X_{g+z}\overline{X_g}&=\sqrt n\,\chi(y,z)^{-1}X_yX_z-nc/d.\label{e:c6}
\end{align}
For the eigenvalue test put $b(g)=X_g/\sqrt n$. A D-type half-braiding with $\tau=0$
and twist $\omega$, in the parametrisation of \cite[(4.52)--(4.54)]{EG14}, gives
$\xi\in\mathbb C^n$ with
\[
\textstyle\sum_k\xi_k=\sqrt n\,\omega^2c^3-n/d,\qquad
\omega\xi_j=\sum_ka(j)^2b(k-j)\xi_k+\frac{c\sqrt n}{d}\,a(j)^2 ,
\]
the second obtained by combining the last two of those equations. With
$L_{jk}=a(j)^2b(k-j)$, $v_j=c\sqrt n\,a(j)^2/d$ and $e$ the column of ones, put
\[
T_0=\begin{pmatrix}L&0&v\\(\sqrt n\,c^3)^{-1}e^T&0&\sqrt n/(c^3d)\\0^T&1&0\end{pmatrix}.
\]
Then $T_0(\xi,\omega,1)^T=\omega(\xi,\omega,1)^T$, so every such twist $\omega$ is an
eigenvalue of $T_0$. The test is that the unit eigenvalues of $T_0$ contain, as a
multiset, the D-type twists $e(\ell y^2/(n+4))$ of \S\ref{s:galois}.

At $n=12$, $m=7$ the surviving branches are $(s,c)=(+1,u^{19})$ and $(-1,u^7)$, each
with four solutions. The $T_0$-spectrum contains $\zeta_{16}$ only on the second and
$\zeta_{16}^5$ only on the first.

\emph{Relabelling.} Put $\tilde m=m+\tfrac n2(1-s)\bmod 2n$. Then
$a(g)=e(-\tilde mg^2/2n)$, so a branch is determined by $\tilde m$ together with $c$.
For a unit $u$ mod $2n$, the automorphism $g\mapsto ug$ of $\Z_n$ sends $\tilde m$
to $u^2\tilde m$. It sends the pairing $\chi_m$ to $\chi_{u^2m}$ and fixes $c$.
It preserves a specified pairing exactly when $u^2\equiv1\pmod n$; this congruence
does not hold for every unit $u$. Branches are compared modulo unit squares
modulo $2n$, allowing the corresponding relabelling of the pairing.

If $k$ is even, then $8\mid n$. Taking $u=1+n/2$ gives $u^2\equiv1+n\pmod{2n}$, so the
branches $(m,+1)$ and $(m,-1)$ are related by an automorphism. If $k$ is odd, they
are not.

\emph{Equivalence.} By \cite[Cor.~5]{EG14} and \cite[Thm.~9.1]{Iz17}, two solutions
define equivalent C$^*$ near-group categories exactly when they have the same $c$
and are related by an automorphism of $G$. The classes are therefore the orbits of
the stabiliser of $\tilde m$ in $\operatorname{Aut}(\Z_n)$ on the solutions of one
branch in each orbit.

\begin{proposition}[numerical]\label{p:branches}
Let $1\le k\le6$ and $n=4k$.
\begin{enumerate}
\item For each unit $m$ and each sign $s$, solutions were found for at most one
  value of $c$; none were found for the other two values. When the linear system
  has a unique solution, its failure to satisfy the remaining polynomial
  equations gives an exact exclusion of that branch.
\item Every solution found satisfies the Hermitian relation and \eqref{e:c5}, \eqref{e:c6}, to within
  $3\cdot10^{-12}$. Each surviving branch produced two candidates for $n=4,8,16$
  and four for $n=12,20,24$; the candidates found form a single orbit of the stabiliser. The number of
  equivalence classes represented among the candidates found is
  \[
  2,\ 4,\ 4,\ 4,\ 8,\ 8\qquad(n=4,8,12,16,20,24).
  \]
\item Fix a positive Galois conjugate $\sigma_\ell$ (\S\ref{s:galois}). Among the
  surviving branches with $m\equiv m_{EG}$ up to unit squares, the D-twists of
  $\sigma_\ell$ lie in the $T_0$-spectrum for exactly one class.
\item The map from Galois classes of $\ell$ to equivalence classes in (3) is a
  bijection.
\end{enumerate}
\end{proposition}

For $n=4,12$ the counts in (2) agree with \cite[Prop.~6]{EG14}. For $n=4$ this is
already in \cite[Ex.~A.2]{Iz01}. There, for the pairing $\langle k,l\rangle=i^{kl}$,
only $a(k)=e(-k^2/8)$ (our $s=+1$) admits solutions. There are two, and they are
related by an automorphism. For $n=8$, \cite[Prop.~6]{EG14} counts eight. Its
Table~2 lists $(m,a)$ with $m\in\{\pm1,\pm3\}$ and $a=\pm1$, and $a$ is the sign $s$
here. We checked on the tabulated values $j_g$ that the row $(m,+1)$, transported by
$g\mapsto3g$, is the row $(m,-1)$. By \cite[Cor.~5]{EG14} the two rows therefore
define equivalent categories, and the count is four.

Table~\ref{tab:galois-branches} gives the correspondence in (3), with
$\tilde m$ taken modulo unit squares modulo $2n$.
\par
\begin{table}[!ht]
\centering\small
\caption{Galois classes and the corresponding near-group branches.}\label{tab:galois-branches}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cll@{}}

\toprule
$k$ & $\ell$ & $\tilde m$\\
\midrule
1 & 3, 5 & 1, 7\\
2 & 7, 11, 13, 17 & 1, 5, 3, 7\\
3 & 5, 7, 17, 19 & 7, 5, 19, 17\\
4 & 3, 7, 13, 17 & 5, 1, 3, 7\\
5 & 11, 23, 31, 41, 43, 53, 61, 73 & 1, 13, 21, 11, 17, 7, 31, 3\\
6 & 5, 23, 31, 37, 43, 59, 65, 73 & 19, 1, 17, 11, 5, 13, 7, 23\\
\bottomrule
\end{tabular}
\end{table}
\par

At $k=3$, $\ell=17$ gives $\tilde m=19$, the branch $(m,s)=(7,-1)$.

For odd $k$ the D-twists alone determine the class. For even $k$, Galois classes
whose bicharacters differ can have the same D-twists. There the bicharacter is
needed as well.

\emph{The D-type half-braidings with $\tau=0$.} The eigenvalue test uses only the
necessary conditions above. We now solve all of the half-braiding
equations \cite[(4.52)--(4.55)]{EG14} (cf.\ \cite[Thm.~6.6]{Iz01}) at $\tau=0$,
together with $|\xi_g|=1$. The solution set of (4.52)--(4.53) and the relation
\[
\xi_{-g}=\omega c^4a(g)^2\,\overline{\xi_g}
\]
is an affine real subspace, and we find its points with $|\xi_g|=1$ by least
squares. The printed text of (4.54)--(4.55) does not show where the complex
conjugations go. We use the forms for which solutions exist, namely the conjugate on
$\xi_g$ above, and
\[
\textstyle\sum_k\xi_k\,b(k-g)\,b(k-h)=c^{-2}\,b(g+h)\,\xi_g\xi_h\,\overline{a(g-h)}-c^2/d .
\]

\begin{proposition}[numerical]\label{p:tau0}
For each Galois class $\ell$ with $k\le6$, and the class matched to it in
Proposition~\ref{p:branches}, the twists $\omega$ of the solutions found match,
within numerical precision, the multiset
$\{e(\ell y^2/(n+4)):1\le y\le n/2+1\}$ of \S\ref{s:galois}. Every candidate found
satisfies (4.55) to within $4\cdot10^{-13}$.
\end{proposition}

Every D-type half-braiding with $\tau=0$ must solve the correctly specified
half-braiding equations. Among the solutions found numerically, the twist multiset
agrees with the VOA prediction, including multiplicities. This search does not
certify that every solution has been found or establish an equivalence with the
VOA category. At $k=3$, $\ell=17$ this is the multiset
$\{1,\zeta_{16},\zeta_{16},i,i,\zeta_{16}^9,\zeta_{16}^9\}$. The comparison of the $S$-matrix block on these objects
\cite[Thm.~6.8]{Iz01}, \cite[(4.58)]{EG14} with the VOA has not been made.

\emph{Algebraic certificates and numerical completeness.} The finite-parameter
evidence below separates exact algebraic polynomial identities from the numerical
tests of the Hermitian condition and completeness.

\begin{proposition}\label{p:exact}
\begin{enumerate}
\item (Exact algebraic identities for the selected candidates, $k\le5$.)
For each representative branch listed in the certificates, the numerical candidates
have reconstructed coordinates in a field $F=K(\alpha)$, $K=\Q(\zeta_N)$,
of relative degree $r=2$ or $4$. Exact arithmetic in $F$ verifies that these
coordinates satisfy \eqref{e:c1}, \eqref{e:c2}, the specified value of $X_0$,
and \eqref{e:c5}, \eqref{e:c6}. Their characteristic polynomials satisfy the exact
conjugate-reciprocal identity described below. The supplied relative-field
verifier tests the required Hermitian relation using numerical root separation.
A fully exact conjugation/embedding certificate remains to be supplied in a
reproducible form.
\item (Numerical completeness, $k\le5$.) On every branch with $n\le20$,
total-degree homotopy numerically tracks all $2^d$ paths of a square subsystem
of $d$ quadratic equations to well-separated finite endpoints. The resulting
counts agree with Proposition~\ref{p:branches}. Rigorous completeness would
require certification of $2^d$ disjoint exact roots (or an equivalent exact
elimination computation), not merely numerical endpoint tracking.
\end{enumerate}
\end{proposition}

\begin{proof}[Method]
(1) The branch is defined over $K$, so its set of solutions is stable under
$\operatorname{Gal}(\bar{\mathbb Q}/K)$. We take $\alpha=X_{g_0}$ for an entry that
separates the solutions. The coefficients of $\prod_j(t-\alpha^{(j)})$, and the
coordinates $\beta_{g,i}$ in $X_g=\sum_i\beta_{g,i}\alpha^i$, are recognised in $K$ by
integer relations at $900$ digits, subject to a height bound. All identities are then
verified in exact arithmetic in $F=K[t]/(P)$, using PARI/GP, after checking that $P$
is irreducible over $K$. Recognition only proposes the candidate. The verification
is exact.

The Hermitian condition for $g\ne0$ is equivalent, using (2), to $|X_g|=1$.
The relative-field script verifies exactly that the conjugate characteristic
polynomial of each $X_g$ is reciprocal. It then identifies $\overline{X_g}$
with $X_g^{-1}$ by comparing approximate roots in floating-point arithmetic.
This comparison is strong numerical evidence but not an exact root-isolation
certificate. An exact repair is to construct the conjugation involution on an
absolute field containing the candidates, check its action on the cyclotomic
generator and all $X_g$ algebraically, and certify the selected embedding by
rigorous complex-ball root isolation.

(2) The paths are tracked by predictor--corrector continuation from $y_i^2=1$, and
collisions are detected and the tracking repeated. This is numerical in the sense of
\cite[\S3]{EG14}. The count $2^d$ is Bezout's bound, and the endpoints are well
separated.
\end{proof}

For $k=6$ the same count holds on every branch, with one exception. On the two
branches $(m,s,c)=(1,+1,e(1/24))$ and $(23,-1,e(23/24))$, one or two of the $256$ paths
leave every bounded region ($|y|\approx2\cdot10^3$ at $t=1$, with nonzero residual), and
these are counted as roots at infinity. The exact certificate for $k=6$ has not been
obtained. Integer relations in $\Q(\zeta_N)$, $N=336$, are not recognised at
$1800$ digits.

\emph{Consequences and limits.}
\begin{enumerate}
\item The algebraic candidates satisfy the polynomial relations of
  \cite[Cor.~5]{EG14} and \cite[(9.1)--(9.5)]{Iz17}, with $d>0$. The supplied
  numerical tests support the Hermitian relation, which is required to obtain
  C$^*$ near-group categories. An exact complex-conjugation certificate would
  upgrade each candidate to a C$^*$ near-group category and, by
  \cite[\S5]{Iz01}, a subfactor of index $d+1=\delta$ with principal graph
  $2^{4k}1$ (index $\delta_{\rm EG}+1$ in the notation of \cite{EG14}, where
  $\delta_{\rm EG}=d_\rho=\delta-1$), and the subfactors of Proposition~\ref{p:subf}. The cases $k\le3$ also occur in \cite[Table~2]{EG14}.
\item Within the numerical search, every near-group candidate found of type
  $\Z_{4k}+4k$ with $k\le6$ passes the bicharacter and D-twist tests for exactly one
  positive Galois conjugate of the category of Theorem~\ref{t:ng}. These are
  necessary conditions. For $k\le5$, the supplied homotopy computations give numerical completeness
  of the branches and the algebraic candidates are exact solutions of the
  polynomial equations. Certified Hermitian embeddings and a rigorous root count
  are not yet established by the packaged scripts. The half-braiding comparison
  (Proposition~\ref{p:tau0}) is numerical.
\item Theorem~\ref{scalar:main} supplies the algebraic reconstruction of
  $\mathcal N_+$ for every positive integral $k$. Its positive Galois
  conjugates satisfy the same categorical hypotheses and also lie in the
  Leavitt classification of Proposition~\ref{scalar:leavitt}. This closes
  the category-to-scalar passage that was previously missing here.
  Identifying a conjugate with a particular candidate in
  Proposition~\ref{p:branches}(3) still requires comparison of the full
  intrinsic scalar datum \eqref{scalar:intrinsic-E}, up to a group
  automorphism. The bicharacter and D-twist tests alone do not give that
  comparison. A C$^*$ identification further requires the certified
  Hermitian structure discussed above.
\end{enumerate}


\subsection{Computational methods}\label{s:computations}

The exact calculations in the proof of $C_2$-cofiniteness are documented in the
\emph{Computational Supplement}, version of 16 November 2026 at 22:46:21 EST.
The supplement, source code, pinned dependencies and recorded output are in
the accompanying \href{https://github.com/Doctorfm98/evans-riesen-research/blob/20ebdefe630d2e2cac68a8867332f92e8a71428d/projects/second-flohr-family/revisions/2026-11-16_22-46-21_EST/Flohr_Second_Family_Complete_Packet_2026-11-16_22-46-21_EST.zip}{versioned archive}.
With Python 3 and SymPy 1.14.0, run from the archive's \texttt{computations} directory
\begin{verbatim}
python3 gauge_symbolic_certificate.py
python3 certificates/w23k_certificates/scripts/er_appB_check.py
\end{verbatim}
The first program builds the gauge from the printed formulas and verifies
the operator identity over $\Q[t^{\pm1},w^{\pm1}]$. It checks the determinant
of Lemma~\ref{l:gauge} by verifying the Abel identity and evaluating the
determinant at $w=1$ over $\Q(t)$.
The second reconstructs the recurrence polynomials from the level-nine
singular-vector table \cite[Table~A.1, App.~B.1]{ERt}. Its five ratios with the
printed polynomials are all $1$. The programs generate all symbolic inputs
from these formulas and the included transcription.

The modular-data, fusion-rule and indicator computations provide finite
checks of the formulas proved in the body of the paper. The comparison
with particular C$^*$ near-group candidates is separate: the algebraic
relations in Proposition~\ref{p:exact} are exact in the stated range,
whereas the half-braiding comparisons, Hermitian tests and homotopy root
counts retain the numerical scope specified in that proposition and
Proposition~\ref{p:tau0}. They do not establish the outstanding unitary
identifications or a rigorous completeness theorem. Program names,
commands and the recorded output are given with the supplementary
computational material.

\section{The recurrence and gauge coefficients}\label{s:gauge-data}

This appendix records the coefficients used in the proof of
Proposition~\ref{p:c2}. They are rational functions of the displayed
parameters, and the identities in Lemma~\ref{l:gauge} are exact.

\subsection{The recurrence polynomials}\label{s:recurrence-data}
Use the notation of \eqref{e:brec}. Thus
$Q_q(a,h)=P_q(2h+8-2a,h)$ and
$P_q(s,h)=(-2)^q\sum_jp_{q,j}(h)s^j$ for $q=1,2,3$.
The nonzero coefficients are listed individually below; all other $p_{q,j}$ vanish.
\begin{align*}
p_{1,0}&=-12(h-1)(h+8)(3h^5+52h^4+217h^3-760h^2-6352h-6320),\\
p_{1,1}&=2\bigl(6h^7+150h^6+823h^5-5848h^4-69573h^3-160142h^2\\
&\qquad+203592h+449032\bigr),\\
p_{1,2}&=-12h^6+63h^5+4974h^4+39861h^3+47690h^2-348788h-573224,\\
p_{1,3}&=-21h^5-654h^4-4521h^3+7992h^2+132500h+203936,\\
p_{1,4}&=24h^4+132h^3-3208h^2-26765h-43572,\\
p_{1,5}&=3(2h^3+114h^2+979h+1860),\\
p_{1,6}&=-3(4h^2+53h+132),\\
p_{1,7}&=3(h+4).
\end{align*}

\begin{align*}
p_{2,0}&=-24(h-1)(h+8)(h^3-7h^2-128h-32),\\
p_{2,1}&=-2(12h^5+237h^4+1725h^3+3324h^2-12400h-6256),\\
p_{2,2}&=6h^5+111h^4+525h^3-1314h^2-13448h-9320,\\
p_{2,3}&=-3(h^4-9h^3-263h^2-1216h-1092),\\
p_{2,4}&=-6(h^3+17h^2+80h+92),\\
p_{2,5}&=3(h+2)(h+6).
\end{align*}

\begin{align*}
p_{3,0}&=8h(h-1)(h+8)^2,\\
p_{3,1}&=-2(13h^3+52h^2-424h-32),\\
p_{3,2}&=-3h^3-68h^2-376h-96,\\
p_{3,3}&=(h+4)(h^2+8h+8).
\end{align*}

The factored expressions for $P_0$ and $P_4$ are given in
\S\ref{s:check}.

\subsection{The gauge transformation}\label{s:gauge-coefficients}
Put
\[
\begin{gathered}
 \ell_1=t-2,\quad \ell_2=t-1,\quad \ell_3=2t-3,\quad \ell_4=2t-1,\\
 \ell_5=3t-4,\quad \ell_6=3t-2,\quad \ell_7=4t-3.
\end{gathered}
\]
The coefficients of $\Phi=w^\gamma\sum_{i,j=0}^2r_{ij}\theta^if\theta^jg$
in Lemma~\ref{l:gauge} are
\begin{align*}
r_{00}&=\frac{3\ell_1\ell_4\ell_5\ell_7}{4t^2}+\frac{\ell_1\ell_4}{t}\,w,\\
r_{01}&=-\frac{3\ell_1\ell_3\ell_4\ell_5\ell_7}{8t^2}\,w^{-1}+\frac{\ell_4(16t-17)}{4}+\ell_4\,w,\\
r_{02}&=-\frac{3\ell_3\ell_4\ell_5\ell_7}{4t}\,w^{-1}-\frac{\ell_4(8t-9)}{2},\\
r_{10}&=\frac{3\ell_1\ell_4\ell_5\ell_6\ell_7}{8t^3}\,w^{-1}+\frac{\ell_1(17t-16)}{4t^2}-\frac{\ell_1}{t}\,w,\\
r_{11}&=-\frac{3\ell_1\ell_3\ell_4\ell_5\ell_6\ell_7}{16t^3}\,w^{-2}+\frac{15\ell_2^2(t^2-t+1)}{t^2}\,w^{-1}+\frac{8t^2-11t+8}{4t}-w,\\
r_{12}&=-\frac{3\ell_3\ell_4\ell_5\ell_6\ell_7}{8t^2}\,w^{-2}-\frac{3\ell_2(4t^2+2t-7)}{2t}\,w^{-1}+\frac{4t-7}{2},\\
r_{20}&=-\frac{3\ell_1\ell_5\ell_6\ell_7}{4t^3}\,w^{-1}-\frac{\ell_1(9t-8)}{2t^2},\\
r_{21}&=\frac{3\ell_1\ell_3\ell_5\ell_6\ell_7}{8t^3}\,w^{-2}-\frac{3\ell_2(7t^2-2t-4)}{2t^2}\,w^{-1}-\frac{7t-4}{2t},\\
r_{22}&=\frac{3\ell_3\ell_5\ell_6\ell_7}{4t^2}\,w^{-2}+\frac{15\ell_2^2}{t}\,w^{-1}+1.
\end{align*}

\bigskip
\Needspace{7\baselineskip}
\begingroup\small
\noindent\textsc{School of Computational and Mathematical Sciences, Cardiff University, Cardiff CF24 4AG, Wales, UK}\par
\noindent\textit{Email address:} \href{mailto:EvansDE@cardiff.ac.uk}{\texttt{EvansDE@cardiff.ac.uk}}\par
\medskip
\noindent\textsc{Department of Mathematics, Massachusetts Institute of Technology, Cambridge, MA 02139, USA}\par
\noindent\textit{Email address:} \href{mailto:a_riesen@mit.edu}{\texttt{a\_riesen@mit.edu}}\par
\endgroup
\end{document}